\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,longtable,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={Uniform limits and finite tests for prime-power differences of binomial sums},
  pdfauthor={Santiago Pineda Montoya},pdfkeywords={Binomial sums, normalized differences, prime powers, Cartier operators, finite criteria}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\CT}{\operatorname{CT}}

\newcommand{\ind}{\mathbf{1}}

\theoremstyle{definition}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\begin{document}

\title[Prime-power differences of binomial sums]{Uniform limits and finite tests for\\ prime-power differences of binomial sums}
\author{Santiago Pineda Montoya}
\address{Independent Researcher, Medell\'in, Colombia}
\date{December 27, 2026}
\subjclass[2020]{Primary 11A07, 11B65. Secondary 11S80, 11B85}
\keywords{Binomial sums, normalized differences, prime powers, Cartier operators, finite criteria}
\begin{abstract}
We study differences between consecutive prime-power heights
of three-parameter binomial sums with exponents $A\ge2$ and
$B,C\ge0$. After division by $p^{3r-2}$ the difference has a
$p$-adic limit at every prime. At precision $p^h$, $h\ge2$,
height $6h+8$ suffices uniformly in the exponents and multiplier.
This gives a finite criterion for all heights and all multipliers.
We prove the four small-prime supercongruences proposed by Osburn,
Sahu and Straub and identify an arithmetic factor in the limit.
For $A\ge4$ and $p\ge5$ the two multipliers one and two detect the
least valuation. At fixed precision the count of surviving multipliers
eventually has an exact polynomial times geometric form.
An expansion for balanced factorial sums on rational polytopes
recovers higher $p$-adic values from finite binomial data.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
{\small\tableofcontents}

\section{Introduction}\label{sec:introDef19}

For integers $A\ge2$ and $B,C\ge0$, put
\[
 S(n;A,B,C)=\sum_{k=0}^n\binom nk^A
                \binom{n+k}k^B\binom{2k}n^C.
\]
We omit a factor with exponent zero. At a prime $p$ the
difference $D_r(m)=S(p^rm)-S(p^{r-1}m)$ depends on the
height $r\ge1$ and the multiplier $m\ge1$. For $p\ge5$ the
divisibility by $p^{3r}$ is due to Osburn, Sahu and
Straub~\cite[Theorem~1.2]{OSS}. We ask how the leading
digits change with $r$, whether one can decide a prescribed
gain simultaneously for every $m$ and $r$, and how many
multipliers attain that gain.

\subsection{Uniform stabilization and the finite test}

Write $Z_r(m)=p^{2-3r}D_r(m)$.
The limit and the decision problem involve different quantifiers.
The convergence estimate must hold uniformly in the multiplier
before the range of heights can be shortened.
\begin{introtheorem}[Finite detection]\label{intro:finite19}
Let $p$ be prime and $A\ge2$, $B,C\ge0$, $h\ge2$ be integers.
Set $R=6h+8$. With the normalization above,
\[
 Z_{r}(m)-Z_R(m)\in p^h\mathbb Z_p
                         \quad (m\ge1,\ r\ge R).
\]
The following two assertions are equivalent.
\begin{enumerate}
\item $Z_r(m)\in p^h\mathbb Z_p$ for all $m,r\ge1$.
\item $Z_r(m)\in p^h\mathbb Z_p$ for
      $1\le r\le R$ and $1\le m<p^{2r-2+h}$.
\end{enumerate}
\end{introtheorem}
Theorems~\ref{th:primeLimit} and~\ref{th:limitUniform} prove the
two assertions in this order. The restriction on $m$ uses the
prefix expansion at a fixed height, whereas the restriction on
$r$ uses convergence with an explicit modulus.

\subsection{Local gains and limiting arithmetic}

The four congruences \eqref{fourO} in Section~\ref{sec:oss} answer
the prime-power questions of Osburn, Sahu and Straub \cite{OSS}
at two and three. For the complete sum $S(n;A,B,C)$ with $A\ge2$
and $B,C\ge0$, Theorem~\ref{th:S3} determines exactly when the
modulus $3^{3r}$ holds at every height. The test at all heights
is equivalent to the test at height one for eight indices.
The key identity is \eqref{transfer3}. It propagates the
obstruction even when the extra power of three fails.
At level eighteen the analogous ternary transfer in
Theorem~\ref{th:18three} starts at height two.

A further argument in Section~\ref{sec:limitAll} works at every
prime. Theorem~\ref{th:primeLimit} gives a quantitative limit of
the normalized differences of $S$. Combining it with the
finite-prefix formula gives Theorem~\ref{th:limitUniform}, which
bounds the heights, multipliers and exponent ranges needed for
a prescribed congruence. The general bound need not be practical
at the precision where the local arguments are sharp.

Section~\ref{sec:arithlimit} separates an arithmetic factor
from the contribution of the individual binomials. For odd $p$
the former is $p^2L_p(3,\omega^{-2})$. A moving endpoint must
be retained for $A=2$. We deduce a criterion for Wolstenholme
primes, and determine the binary valuations for generalized
Franel numbers at consecutive powers of two.
Section~\ref{sec:limdensity} distinguishes exact vanishing from
divisibility at each fixed precision as the multiplier varies.

More precisely, at each fixed precision the count of surviving
multipliers below $p^t$ is eventually a polynomial in $t$ times
a geometric factor. Section~\ref{sec:ae} identifies a rational
leading coefficient from the first height onward. For $A\ge4$
and $p\ge5$, Theorem~\ref{th:fmminimum} reduces the minimum
valuation of the \emph{limiting} differences over all multipliers
to the tests at $1$ and $2$. Corollary~\ref{cor:fmheight} specifies
when the same minimum principle applies at a finite height.
In particular, an extra digit
for all multipliers and heights is equivalent to $p$ being a
Wolstenholme prime or to the simultaneous conditions
$p\mid A+3B$ and $p\mid B+C$. In the mixed case $B,C>0$ the
rational factor never contributes a uniform extra digit when
$A=3$ and $p\ge5$. At $A=2$ the one-digit criterion of
Theorem~\ref{th:aerows} reduces the rational part to a finite
list of rows at each prime. We classify both coordinate axes
and isolate necessary conditions in the positive quadrant.
The uniform mixed classification over all primes is a separate
question.

Section~\ref{sec:factorialcone}
extends the method to balanced factorial sums in any fixed number
of variables. We separate the orders $3,5,7$, explain the first
mixed term at order $9$, and recover higher $p$-adic values
by finite combinations of binomial coefficients.

\subsection{Notation and initial data}

We use $\CT$ for the constant term in all variables and
$\ind_E$ for the indicator of $E$. The valuation is normalized
by $v_p(p)=1$ and $v_p(0)=+\infty$. Write $a_n=s_7(n)=S(n;2,1,1)$.
The other scalar sequence begins with $s_{18}(0)=1$ and
$s_{18}(1)=6$ and satisfies
\begin{multline*}
(n+1)^3s_{18}(n+1)=(2n+1)(14n^2+14n+6)s_{18}(n)\\
       -n(192n^2-12)s_{18}(n-1)\qquad(n\ge1).
\end{multline*}
These are the sequences of Cooper~\cite[Conjecture~5.1]{Cooper12}.
The first-height data in Theorem~B.1\,\cite{P05} take the explicit form
\begin{align*}
 s_7(2m)-s_7(m)&\equiv12\ind_{\{m=1\}}\pmod{32},\\
 s_{18}(2m)-s_{18}(m)&\equiv16\ind_{\{m=1\}}\pmod{32},\\
 s_{18}(3m)-s_{18}(m)&\equiv18\ind_{\{m=1\}}+9\ind_{\{m=2\}}\pmod{27}.
\end{align*}
We use these as base cases, keeping the restrictions on $m$
when passing to higher heights.

\subsection{The digit expansion used in the reduction}

We recall the specific consequence of the decomposition of Mellit
and Vlasenko~\cite{MV} needed below. Let $b_n=\CT g^n$, where
$g$ is an integral Laurent polynomial whose Newton polytope $\Delta$
satisfies $(\lambda\Delta)\cap\Z^d\subseteq\{0\}$ for
$0\le\lambda<1$. Write digits starting with the units digit.
If $w=(d_0,\dots,d_{j-1})$, put $\ell(w)=j$ and
$[w]=\sum_i d_i p^i$. By Lemma~6.1\,\cite{P05} and the extension
in Theorem~8.2\,\cite{P05}, the weights $c(w)$ satisfy
\[
 b_{[w]}=\sum_{w=w_1\cdots w_k}\prod_i c(w_i),\qquad
 p^{\ell(w)-1}\mid c(w).
\]
The sum runs over cuts into consecutive nonempty blocks. Single
digits have weight $b_d$, and a longer block ending in zero has
weight zero. Thus grouping by the first block gives a triangular
recursion for $c_j$, the weight of the canonical word for $j$,
with $c_0=1$. For $n>0$ the digits of $pn$ start with zero.
The singleton at the beginning contributes $b_0b_n=b_n$.
A block of length $i+1$ contributes only if
$u_i=n\bmod p^i\ge p^{i-1}$, and in that case has weight
$c_{pu_i}$. Discarding lengths greater than $h$ gives
\[
 b_{pn}-b_n\equiv\sum_{i=1}^{h-1}
 \ind_{\{u_i\ge p^{i-1}\}}c_{pu_i} b_{\lfloor n/p^i\rfloor}
 \pmod{p^h}.
\]
To see the cutoff, a block of length $i+1$ has weight in
$p^i\Z_p$. If $i\ge h$ the entire contribution therefore vanishes
modulo $p^h$. If $i<h$ and the last digit of the block is nonzero,
the suffix represents $\lfloor n/p^i\rfloor$, including the empty
suffix of value zero and weight one. This proves the displayed
prefix formula. We use it only after fixing the precision and height.

\subsection*{Proof strategy and dependencies}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[n/.style={draw=black!60,align=center,font=\small,inner sep=3pt,text width=4.05cm,minimum height=1.17cm},e/.style={n,draw=citeblue,dashed},m/.style={n,fill=black!7},arr/.style={-{Stealth[length=1.7mm]},thin}]
\node[e] (x00) at (0.00,0.00) {Binomial sums \cite{OSS}};
\node[n] (x01) at (4.92,0.00) {Reciprocal sums and paired terms};
\draw[arr] (x00) -- (x01);
\node[m] (x02) at (9.84,0.00) {Stabilization, Thm.~\ref{th:primeLimit}};
\draw[arr] (x01) -- (x02);
\node[e] (x10) at (0.00,-1.65) {Digit blocks \cite{MV}};
\node[n] (x11) at (4.92,-1.65) {Prefix expansion at fixed height};
\draw[arr] (x10) -- (x11);
\node[m] (x12) at (9.84,-1.65) {Finite test, Thm.~\ref{th:limitUniform}};
\draw[arr] (x11) -- (x12);
\end{tikzpicture}
\caption{The height bound and the multiplier bound combine in the finite test. Dashed boxes give the inputs and shaded boxes give the conclusions.}
\end{figure}

\section{Lifting from one or two heights at the primes two and three}\label{sec:oss}

Write $s_7(n)=a_n$ as in Section~9.4\,\cite{P05} and use $s_{18}$
of Appendix~B\,\cite{P05}. For $A\ge2$ and $B,C\ge0$ integers put
\[
 S(n)=S(n;A,B,C)=\sum_{k=0}^n W(n,k),\qquad
 W(n,k)=\binom nk^A\binom{n+k}k^B\binom{2k}n^C .
\]
A zeroth power is always one. In particular $s_7(n)=S(n;2,1,1)$.
Osburn, Sahu and Straub \cite[Theorem~1.2]{OSS} established the
modulus $p^{3r}$ for this family at primes $p\ge5$. At $p=3$ the
first missing digit in the unit sum will cancel the corresponding
digit in the Jacobsthal comparison. At $p=2$ a parity sign
in that comparison has to be retained. This leads to the following
four conclusions, with $m,r\ge1$:
\begin{equation}\label{fourO}
\begin{aligned}
 s_7(2^rm)&\equiv s_7(2^{r-1}m)\pmod{2^{3r+2}} &&(m\ge4),\\
 s_7(3^rm)&\equiv s_7(3^{r-1}m)\pmod{3^{3r}} &&(m\ge1),\\
 s_{18}(2^rm)&\equiv s_{18}(2^{r-1}m)\pmod{2^{2r+3}} &&(m\ge2),\\
 s_{18}(3^rm)&\equiv s_{18}(3^{r-1}m)\pmod{3^{3r-1}} &&(m\ge3).
\end{aligned}
\end{equation}
These are the four proposals of \cite{OSS}, numbered
(15)--(18) in \arxiv{1312.2195}. For comparison, the
logarithmic-column law in \cite[Theorem~1.1 and Tables~3 and~5]{PMGL15}
uses base exponents $3r-2,3r-1,2r,2r-1$, respectively, before
its multiplier loss. That law concerns the logarithmic response.
Here \eqref{fourO} concerns the original scalar sequences.
We prove stronger statements including exact small-index
exceptions in the first and last lines.
We use $v_p(0)=+\infty$ and $\Z_p$ for the $p$-adic integers.

\subsection{Two local computations}
On any block $[qp^a,(q+1)p^a)$ of length $p^a$, $a\ge1$, we sum
only over units. For $p=2,3$,
\begin{equation}\label{halfrec}
 \sum_{p\nmid j} j^{-2}\equiv(p-1)p^{a-1}\pmod{p^a}.
\end{equation}
Indeed inversion permutes the units. The sum of their squares is
$S_2(p^a-1)-p^2S_2(p^{a-1}-1)$, where
$S_2(x)=x(x+1)(2x+1)/6$. Expanding gives
$p^a(1-p)/6+p^{3a-1}(p-1)/3$, congruent to the stated values.
For $p=3$, reflection about the midpoint makes the sums on the
two halves equal modulo $3^a$, so each is $3^{a-1}$ modulo $3^a$.
For $p=2$ and $a\ge2$, each half is itself a complete block of
length $2^{a-1}$ and has sum divisible by $2^{a-2}$.

\begin{lemma}\label{lem:jacS}
Let $H=K+L$ with $K,L$ nonnegative multiples of $p$, and put
$J_p(H,K)=\binom HK/\binom{H/p}{K/p}$. For positive $K,L$ and
$e=v_p(HKL)$,
\[
 J_2(H,K)\equiv(-1)^{(K/2)(L/2)}\pmod{2^{e-2}},
 \qquad
 J_3(H,K)\equiv 1-HKL/3\pmod{3^e},
\]
where each congruence uses its own prime. A quotient at either
endpoint is one.
\end{lemma}

\begin{proof}
By symmetry take $b=v_p(K)\le c=v_p(L)$ and write $a=v_p(H)\ge b$.
After removing factors indexed by multiples of $p$ the quotient is
$\prod_{j<K,\ p\nmid j}(1+L/j)$ over positive $j$. Pair $j$ with
$K-j$. The product of the two factors is $1+HL/(j(K-j))$.
When all pairs are distinct put $P=\sum_{0<j<K/2,\ p\nmid j}1/(j(K-j))$.
Terms of degree at least two in $HL$ vanish modulo $p^e$ since
$2(a+c)\ge e$. Thus $J_p\equiv1+HLP\pmod{p^e}$.
The identity
\[
 2P\equiv-\sum_{0<j<K,\ p\nmid j}j^{-2}
 \equiv-(K/p^b)(p-1)p^{b-1}\pmod{p^b}
\]
uses \eqref{halfrec} on consecutive blocks. Hence $P\equiv-K/3$
modulo $3^b$ for $p=3$, and $v_2(P)\ge b-2$ for $p=2$, $b\ge2$.
The latter sign is positive. If $p=2$ and $b=1$, only $j=K/2$
remains unpaired. Its factor $M=1+2L/K$ has $v_2(M-1)=c$ when
$c\ge2$, in which case $a=1$. If $c=1$, then $a\ge2$ and
$v_2(M+1)=v_2(2H/K)=a$. The other factors give one modulo
$2^{a+c}$. These precisions and signs prove the asserted formula.
\end{proof}

\subsection{The ternary transfer and its exact parameter range}

\begin{theorem}\label{th:S3}
For every $m,r\ge1$ write $D_r=S(3^rm)-S(3^{r-1}m)$. Then
\begin{equation}\label{transfer3}
 D_r\equiv3^{3r-3}D_1\pmod{3^{3r}}.
\end{equation}
The congruence $D_r\equiv0\pmod{3^{3r}}$ holds for all $m,r$
precisely in the following cases:
\[
\begin{array}{c|l}
 A=2 & C>0,\quad B+C\equiv1,2\pmod6\\
 A\ge3,\ B>0 & B+C\equiv0\pmod3\\
 A\ge3,\ B=0 & A\equiv C\equiv0\pmod3 .
\end{array}
\]
In particular the second line of \eqref{fourO} follows.
\end{theorem}

\begin{proof}
Put $n=3^rm$. For $3\mid k$, compare $W(n,k)$ to
$W(n/3,k/3)$, omitting simultaneous zero terms. The quotient is
\[
 J_3(n,k)^A J_3(n+k,k)^B J_3(2k,n)^C .
\]
A factor of exponent zero is omitted even if its arguments would
be out of range. Write $s=\min(r,v_3(k))$. By Lemma~\ref{lem:jacS}
the quotient is congruent to
\begin{equation}\label{jbal}
 1-\frac{nk}3\bigl((A+B-2C)n+Xk\bigr)\pmod{3^{r+2s}},
 \qquad X=-A+B+4C.
\end{equation}
To check both coefficients, expand the weighted cubic products
before reduction.
\begin{align*}
 &A nk(n-k)+B nk(n+k)+2C nk(2k-n)\\
 &\quad=nk\big(An-Ak+Bn+Bk+4Ck-2Cn\big)\\
 &\quad=nk\big((A+B-2C)n+(-A+B+4C)k\big).
\end{align*}
For instance $n=k=3$, $(A,B,C)=(2,1,0)$ gives
$\binom63/\binom21=10$ and the displayed approximation gives
$1-3(9-3)=-17\equiv10\bmod27$. Products of two error terms have valuation at least $2(r+2s-1)\ge r+2s$.
The endpoint convention also gives this formula at $k=0,n$ and
$2k=n$ whenever the summand is nonzero.

If $s=r$, set $k=3^r u$. The subtracted term in \eqref{jbal}
is exactly $3^{3r-3}$ times the term at $(3m,3u)$. The multiplier
$W(n/3,k/3)$ agrees with $W(m,u)$ modulo three by successive unit
quotients. Thus these terms give $3^{3r-3}$ times the divisible-index
part of $D_1$ modulo $3^{3r}$. For $s<r$ we have
$v_3(W(n,k))\ge A(r-s)$ by the factor $n/k$ in $\binom nk$.
Since the comparison has precision $r+2s-1$, all these terms vanish
when $A\ge3$. Terms at unit indices then vanish modulo $3^{3r}$
directly and \eqref{transfer3} follows for $A\ge3$.

It remains to take $A=2$. Define
\[
 M(q,\delta)=\binom{m-1}q^2\binom{m+q}q^B
             \binom{2q+\delta}{m}^C,\qquad
 L=\sum_{q=0}^{m-1}\sum_{\delta=0}^1 M(q,\delta).
\]
For $k=3^su$, $1\le s<r$, $3\nmid u$, the normalized difference
of the two summands modulo three is
\begin{equation}\label{jfirst}
 \frac{W(n,k)-W(n/3,k/3)}{3^{3r-1}}
   \equiv -Xm^3 M(q,\delta)\pmod3 ,
\end{equation}
where $q=\lfloor k/3^r\rfloor$ and $\delta=\lfloor2k/3^r\rfloor-2q$.
Indeed, after multiplication by the smaller weight the term
$n^2k/3$ has valuation at least $2r+s-1+2(r-s)=4r-s-1$.
This is at least $3r$ since $s<r$. The other term $-Xnk^2/3$
is the only possible contribution to the indicated digit.
In $W(n/3,k/3)$ extract $(n/k)^2$. Lucas factorization of
$\binom{n/3-1}{k/3-1}$ leaves $\binom{m-1}q$ up to a sign, since
the lower $r-1$ digits of the upper index are all two.
The next binomial leaves $\binom{m+q}q$ and the last leaves
$\binom{2q+\delta}m$. This proves \eqref{jfirst} after squaring away
the sign. Each such half contains $3^{r-s-1}$ possible unit parts
$u$. Thus for $r\ge2$ only $s=r-1$ contributes and the total
normalized correction is $-Xm^3 L$ modulo three.

We compute the compensating term. For $3\nmid k$ write
$W(n,k)=n^2 k^{-2}F_0(k)$, with
\[
 F_0(k)=\prod_{j=1}^{k-1}(1-n/j)^2
       \prod_{j=1}^{k}(1+n/j)^B
       \prod_{j=1}^{2k-n}(1+n/j)^C.
\]
When $C>0$ and $2k<n$ we put the entire product equal to zero
at every scale. When $C=0$ the last product is absent.
Let $F_a$ keep only factors with $3^a\mid j$, $1\le a\le r$.
On a half of a block of length $3^a$, with
$q_a=\lfloor k/3^a\rfloor$, $\delta_a=\lfloor2k/3^a\rfloor-2q_a$,
the cutoffs after division are
$q_a,q_a,2q_a+\delta_a-n/3^a$. Thus $F_a$ is constant on the
half and $F_r=M(q,\delta)$. Every removed factor is a unit
congruent to one modulo three, so these products are integral
in $\Z_3$. By \eqref{halfrec},
\[
 \sum_{3\nmid k} k^{-2}F_r(k)\equiv3^{r-1}L\pmod{3^r},
\]
where here and below the sum ranges over $0<k<n$.

To go down one scale, $F_0-F_1$ vanishes modulo $3^r$ directly.
For $2\le a\le r$ write the residue of $k$ modulo $3^a$ as
$d3^{a-1}+v$, $0<v<3^{a-1}$, and put
$e=\lfloor2v/3^{a-1}\rfloor$. With $H_i=\sum_{j=1}^i1/j$ for
$i=0,1,2$, omission of complete unit triples gives
\[
 F_{a-1}-F_a\equiv 3^{r-a+1}m F_a
 \left[(B-2)H_d+C H_{(2d+e)\bmod3}\right]\pmod{3^{r-a+2}} .
\]
The two contributions $-2,B$ come from the first two products.
For the last one $3\mid n/3^{a-1}$, so doubling the digit and
adding the carry $e$ gives the displayed subscript. Quadratic
terms vanish at this precision. Every error is constant on a
finer half, whose reciprocal-square sum has valuation exactly $a-2$,
so the summed error vanishes modulo $3^r$.
The three cells of the lower half are $(d,e)=(0,0),(0,1),(1,0)$,
and those of the upper half are $(1,1),(2,0),(2,1)$.
On either triple the two lists of harmonic numbers each sum
to one modulo three since $(H_0,H_1,H_2)\equiv(0,1,0)$.
Hence each coarser half contributes
$3^{r-1}m(B-2+C) F_a$ modulo $3^r$.
In this expression $F_a$ can be replaced by $F_r$.
There are $3^{r-a}$ coarser halves inside each final half,
so only $a=r$ contributes. As $B-2+C\equiv X\pmod3$, the
unit-index part for $r\ge2$ is
\[
 n^2\sum_{3\nmid k}k^{-2}F_0(k)
  \equiv 3^{3r-1}m^2(L+mXL)\pmod{3^{3r}} .
\]
At $r=1$ the corresponding expression is $9m^2L$ modulo $27$.
The second term for $r\ge2$ cancels \eqref{jfirst}, completing
the proof of \eqref{transfer3}.

Finally, for independent variables $u,x_i,y_j,z_l$ let
\[
 g=\frac{(1+u)\prod_{i=1}^{A-2}(1+x_i)\prod_{j=1}^B(1+y_j)}
           {\prod_{l=1}^C z_l}
 \left(1+\frac{\prod_{j=1}^B(1+y_j^{-1})\prod_{l=1}^C(1+z_l)^2}
                   {u\prod_{i=1}^{A-2}x_i}\right).
\]
The binomial choice and $u$-extraction give two factors
$\binom nk$. Each $x_i$ gives one more. The $y_j$ extraction gives
$\binom{n+k}k$ by convolution, and each $z_l$ gives $\binom{2k}n$.
Thus $S(n)=\CT g^n$. The support lies in the unit cube
$[-1,1]^{A+B+C-1}$, so Theorem~8.2\,\cite{P05} reduces $D_1$
to $1\le m\le8$. For every integer base $x$, the value of $x^e$
modulo $27$ is periodic in $e\ge3$ with period $18$, by Euler's
theorem for units and vanishing for nonunits. We may therefore take
$2\le A\le20$, $0\le B,C\le20$. The following finite enumeration
is also implemented in \texttt{verify\_towers.py}. Compute the
binomials by Pascal addition modulo $27$ through row $48$.
\begin{verbatim}
for A in 2,...,20 and B,C in 0,...,20:
    for n in 1,...,8 and 3,6,...,24:
        S[n] = sum(bin(n,k)^A * bin(n+k,k)^B * bin(2*k,n)^C
                   for k in 0,...,n) mod 27
    keep the triple if S[3*m] = S[m] for m in 1,...,8
\end{verbatim}
The three rows of the classification contain respectively
$141$, $2520$, $42$ retained triples, with zero disagreements
in either direction among the $8379$ tests. The residue tests
are unchanged by the exponent reductions. This proves the classification.
\end{proof}

\subsection{The binary obstruction at every height}

For odd $m$ set $I=\ind_{\{m=1\}}$. Recall that $S$ depends on
$(A,B,C)$.
\begin{theorem}\label{th:S2}
For $r\ge2$ the quotient
\[
 Q_r=\frac{S(2^rm)-S(2^{r-1}m)}{2^{3r-2}}
\]
is integral. For even $m$ it is even. For odd $m$ its residue is
\[
\begin{array}{c|ccc}
 & r=2 &r=3 & r\ge4\\ \hline
 A=2,\ C>0 &(1+B)I &(1+C)I &(1+C)I\\
 A=2,\ C=0 & B & B & B\\
 A=3,\ C>0 & I & I &0\\
 A=3,\ C=0,\ B>0&1&0&0\\
 A=3,\ B=C=0&I&0&0\\
 A\ge4&0&0&0
\end{array}\pmod2 .
\]
In particular $2^{3r-1}\mid s_7(2^rm)-s_7(2^{r-1}m)$ for $r\ge2$.
\end{theorem}

\begin{proof}
By absorbing all powers of two from $m$ into the height, it is
enough to treat odd $m$. Set $n=2^rm$ and put
\[
 M_\delta=\sum_{q=0}^{m-1}\binom{m-1}q^A\binom{m+q}q^B
                          \binom{2q+\delta}m^C,\qquad L=M_0+M_1 .
\]
First consider odd $k$ and $A=2$. Use the products
$F_a$ of the preceding proof with $2$ in place of $3$.
For $a\ge2$ the same cutoff description holds because $k$ cannot
lie at the midpoint. The initial $F_r$ contributes
$2^{r-2}L$ modulo $2^{r-1}$ to $\sum k^{-2}F_0(k)$ over these
indices, since the reciprocal-square sum on a half of length
$2^{r-1}$ is $2^{r-2}$ modulo $2^{r-1}$. The differences
$F_{a-1}-F_a$ at $a=1,2$ vanish modulo $2^{r-1}$ term by term.
For $3\le a\le r$ put $k\bmod2^a=d2^{a-1}+v$ with
$d=0,1$, $0<v<2^{a-1}$, and $e=\lfloor2v/2^{a-1}\rfloor$.
Retaining the terms linear in the new factors gives
\[
 F_{a-1}-F_a\equiv
 2^{r-a+1}m F_a\bigl((B-2)(q+d)+C(d+e-n/2^a)\bigr)\pmod{2^{r-a+2}} .
\]
Here $q=\lfloor k/2^a\rfloor$. A reciprocal sum over odd integers up to $j$ has parity
$\lceil j/2\rceil\bmod2$, which also depends on the preceding
digits. Indeed the first two reciprocal sums end at
$2q+d$ and hence have parity $q+d$. The last ends at
$4q+2d+e-n/2^{a-1}$ and has parity $d+e-n/2^a$.
Summing over the two finer halves $e=0,1$
for each fixed $d$ therefore leaves exactly $C$ modulo two.
Each finer half supplies $2^{a-3}$ modulo $2^{a-2}$ by
\eqref{halfrec}, so the summed remainder vanishes modulo $2^{r-1}$.
Replacing $F_a$ by $F_r$ modulo two, the multiplicity $2^{r-a}$
within a final half eliminates all $a<r$. After multiplication
by $n^2$ the contribution to $Q_r$ from odd $k$ is consequently
\[
  \big(1+\ind_{\{r\ge3\}}C\big)L\pmod2 .
\]
For $A\ge3$ this contribution is zero since each summand contains
$2^{Ar}$.

We next need the leading digit in the binary part of
Lemma~\ref{lem:jacS}. When $v_2(K)=v_2(H)=s$ and $v_2(L')=r>s$,
where $H=K+L'$, one has
\[
 J_2(H,K)\equiv1+2^{r+2s-2}\pmod{2^{r+2s-1}}.
\]
For $s=1$ this follows from the central factor of that proof.
For $s\ge2$, $2P\equiv-(K/2^s)2^{s-1}$ modulo $2^s$, so
$v_2(P)=s-2$. The quadratic remainder has higher valuation.

For $k$ even set $s=\min(r,v_2(k))$. The sign of the ratio
of the two summands is $(-1)^{A\ind_{\{s=1\}}}$. Indeed
$J_2(n+k,k)$ and $J_2(2k,n)$ have positive sign since $n/2$ is
even, whereas $J_2(n,k)$ contributes $(-1)^{(k/2)((n-k)/2)}$.
If $s=r$, all three arguments in any Jacobsthal triple are
divisible by $2^r$, with one divisible by $2^{r+1}$, so the
precision is at least $3r-1$. For $s<r$ the error after removing
the sign has valuation at least
\[
 r+2s-2+A(r-s)=3r-2+(A-2)(r-s).
\]
For $A=2$, squaring $J_2(n,k)$ gains an extra digit relative to
$r+2s-2$, and $J_2(2k,n)$ already has higher precision because
$2^{s+1}\mid 2k,2k-n$. Hence only $J_2(n+k,k)^B$ contributes,
with digit $B$ by the preceding calculation.
For $A\ge3$ the error vanishes at the indicated digit, leaving
only a possible sign difference $-2W(n/2,k/2)$ when $A$ is odd
and $s=1$. Its valuation is at least $1+A(r-1)$, which can
equal $3r-2$ only when $A=3$.

For clarity let $k=2^su$, $u$ odd, $1\le s<r$, and
$q=\lfloor k/2^r\rfloor$, $\delta=\lfloor2k/2^r\rfloor-2q$.
Removing $(n/k)^A$ from the smaller summand and applying Lucas
as in \eqref{jfirst} gives
\[
 2^{-A(r-s)} W(n/2,k/2)\equiv
 \binom{m-1}q^A\binom{m+q}q^B\binom{2q+\delta}m^C\pmod2 .
\]
At $s=r-1$ we are exactly at the midpoint and the sum is $M_1$.
At $s\le r-2$ each half contains $2^{r-s-2}$ odd parts, giving
$L$ for $s=r-2$ and zero below it. Altogether the even-index
contribution to $Q_r$ is
\[
 \begin{cases}
 B(M_1+\ind_{\{r\ge3\}}L)& A=2,\\
 \ind_{\{r=2\}}M_1+\ind_{\{r=3\}}L & A=3,\\
 0&A\ge4 .
 \end{cases}
\]
If $C>0$, Lucas gives $M_0\equiv0$. In $M_1$ the one-bits
of $q$ must be among those of $m-1$, while those of
$\lfloor m/2\rfloor$ must be among those of $q$. For $m>1$,
the lowest one-bit of $m-1$ moves down one position in
$\lfloor m/2\rfloor$, an impossibility. Thus $M_1\equiv I$.
If $C=0$, then $L\equiv0$ and $M_1\equiv1$ when $B>0$,
because $q$ must be disjoint from $m$ and contained in $m-1$,
forcing $q=0$. When $B=C=0$ every subset of the one-bits of
$m-1$ contributes, giving $M_1\equiv I$. Substitution yields
the table.
\end{proof}

We first record an estimate at a fixed offset from $2r$. Its first
height supplies the initial value of the sharp result. At heights
$r>1$ the target in the first line of \eqref{fourO} requires a
further $r-1$ digits beyond this estimate.

\begin{corollary}\label{cor:s72}
Modulo $2^{2r+3}$ one has
\[
 s_7(2^rm)-s_7(2^{r-1}m)\equiv
 \begin{cases}
 12\ind_{\{m=1\}} & r=1,\\
 96\ind_{\{m=1\}} & r=2,\\
 256\ind_{\{m=1\}} & r=3,\\
 0 & r\ge4 .
 \end{cases}
\]
\end{corollary}

\begin{proof}
For $r\ge4$, $3r-1\ge2r+3$. At lower heights
(8.2)\,\cite{P05}, with $p=2$, $n=2^{r-1}m$ and $h=2r+3$,
involves only $c_{2^r j}$ for $1\le j<2^{h-r}$.
The entire nonzero list modulo $2^h$ is
\[
\begin{array}{c|c|c}
 r& 2^{h-r}-1 &(j,c_{2^rj})\\ \hline
 1&15 &(1,12),(3,16)\\
 2&31 &(1,96)\\
 3&63 &(1,256)
\end{array}
\]
The formal square identity of Section~9\,\cite{P05}
specialized to $\lambda=1/3$ gives
\[
 (i+1)^3a_{i+1}=(2i+1)(13i^2+13i+4)a_i
               +3i(9i^2-1)a_{i-1}.
\]
Start with $a_0=1,a_1=4$ and perform exact division before
reduction, computing through $a_{511}$. At each $r$ start $c_{2^r j}$
at $a_{2^r j}-a_{2^{r-1}j}$. In increasing order of $j$ subtract
$c_{2^r(j\bmod 2^i)}a_{\lfloor j/2^i\rfloor}$ for each $i\ge1$
with $2^i\le j$ and $j\bmod2^i\ge2^{i-1}$. These are precisely
the shorter contributing words of (6.6)\,\cite{P05}.
The program \texttt{verify\_towers.py} reproduces all three rows.
The first case is evaluated in Appendix~B\,\cite{P05}.
For $r=2,3$ the surviving term is the displayed scalar
times $\ind_{\{m\ {\rm odd}\}}a_{\lfloor m/2\rfloor}$.
Every positive-index $a_j$ is divisible by four, since in
$W(j,k)$ either $\binom jk$ is even or the one-bits of $k$
are among those of $j$. In the latter case, when $k>0$,
$j+k$ has a carry and the least one-bit of $j$ is absent
from $2k$, so both remaining binomials are even. The term
$k=0$ vanishes. The asserted residues follow.
\end{proof}

\subsection{Three extra binary digits by pairing the exceptional cells}
\label{sec:oss15cells}

The uniform estimate in Theorem~\ref{th:S2} leaves three more
binary digits to determine for the first line of \eqref{fourO}.
We group the summands according to the two halves of an interval
of length $2^r$. Each half has a common factor depending only on
the upper digits. Calculating the residual coefficient modulo four
will account for all the possible cancellations.

\begin{theorem}\label{th:binary-strong}
For every $r\ge1$ and $m\ge2$, except $m=3$ when $r\ge2$, one has
\[
 s_7(2^rm)-s_7(2^{r-1}m)\equiv0\pmod{2^{3r+2}} .
\]
At $r\ge2$ the differences for $m=1$ and $m=3$ have exact valuations
$3r-1$ and $3r+1$, respectively.
\end{theorem}
\begin{proof}
The case $r=1$ is Appendix~B\,\cite{P05}. For even $m$ absorb its
powers of two into the height and apply Theorem~\ref{th:S2}, since
$3(r+1)-1=3r+2$. Hence let $m=2u+1\ge1$ be odd, $r\ge2$ and
$n=2^rm$. Use $A=2,B=C=1$. We work with the difference divided
by $2^{3r-2}$ and seek divisibility by $16$ for $m\ge5$.

\smallskip\noindent\emph{Step 1. The cells and their common factors.}
For $n/2\le k\le n$ with $2^r\nmid k$, let
$q=\lfloor k/2^r\rfloor$, $\delta=\lfloor2k/2^r\rfloor-2q$.
The common factor on this half-block is
\[
 M(q,\delta)=\binom{m-1}q^2\binom{m+q}q\binom{2q+\delta}m .
\]
For odd $k$, remove $n^2/k^2$ from $W(n,k)$ and retain only
factors with $2^r\mid j$ in the product $F_0$ of the proof of
Theorem~\ref{th:S3}. This gives $M(q,\delta)$.
For even $k$ the same calculation with $n/2,k/2$ and $2^{r-1}\mid j$
gives the identical factor, since $2^{r-1}\nmid k/2$.
Every removed factor is a binary unit. More explicitly, on the nonzero range
we use the products
\[
 F_a(k)=
 \prod_{\substack{1\le j<k\\2^a\mid j}}(1-n/j)^2
 \prod_{\substack{1\le j\le k\\2^a\mid j}}(1+n/j)
 \prod_{\substack{1\le j\le2k-n\\2^a\mid j}}(1+n/j).
\]
The three product lengths at $a=r$ are $q,q,2q+\delta-m$.
At $a=0$ we have $W(n,k)=(n/k)^2F_0(k)$.

For $m\ge5$ the precise divisibilities needed are
\[
 16\mid M(q,0),\qquad 4\mid M(q,1).
\]
In the second assertion the valuation is at least three unless
$u=2^h$ and $q=u$ or $2u$, in which case it is two.
Indeed write $v_2(M(q,1))=2a+b+c$ for the nonzero cells, with
$a$ the borrow count in $2u-q$, $b$ the carry count in $2u+1+q$
and $c$ the borrow count in $q-u$. If $a\ge1$ and $2a+b+c\le2$,
then $a=1$ and $b=c=0$. The bits of $q$ are disjoint from those
of $m$ and contain all the bits of $u$. Each bit of $q$ forces
a borrow from $2u$, so $q$ has just one bit and $q=u=2^h$.
If $a=0$, the bits of $q$ are contained in those of $2u$.
Thus $b$ is at least the number of bits of $q$, and $c\ge1$
since the lowest bit of $u$ is absent from $2u$.
For a total at most two, $q$ must have a single bit and $c=1$.
Since $u\le q\le2u$, this forces $q=2^{h+1}$,
$h=\lfloor\log_2u\rfloor$, and $c=h+1-v_2(u)=1$ forces $u=2^h$.
Both possibilities give the asserted valuation by direct substitution.
Finally $M(q,0)=M(q,1)2(q-u)/(2q+1)$, and in the exceptional
cases $q-u$ is even because $u\ge2$.

For $m\ge3$ and $k=2^rq$ in the nonzero range the ratio of the two summands is one modulo
$2^{3r-1}$ by Lemma~\ref{lem:jacS}, allowing the endpoint $k=n$.
Indeed, in each nontrivial quotient all three arguments $H,K,H-K$
are multiples of $2^r$ and at least one is a multiple of
$2^{r+1}$. The sign is positive because $r\ge2$.
The smaller summand has the valuation of $W(m,q)$ and is divisible
by eight. Indeed $\binom{2q}m$ is even. If $\binom mq$ is odd,
the bits of $q$ are contained in those of $m$, so $\binom{m+q}q$
contributes at least one power of two per bit of $q$. If $q$ has
only one bit, $v_2\binom{2q}m=v_2(2q)\ge2$ since $m$ is odd.
This disposes of all the multiples of $2^r$.

\smallskip\noindent\emph{Step 2. The parity after removing $M$.}
Let $C(q,\delta)$ denote the sum in the cell of the normalized
difference after removing its common factor $M(q,\delta)$. With
$I_{q,\delta}=[(2q+\delta)2^{r-1},(2q+\delta+1)2^{r-1})$ this means
\[
 C(q,\delta)=
 \frac{\displaystyle\sum_{\substack{k\in I_{q,\delta}\\2^r\nmid k}}
 \left(W(n,k)-\ind_{\{2\mid k\}} W(n/2,k/2)\right)}
 {2^{3r-2}M(q,\delta)} .
\]
The second summand is understood to be zero for odd $k$.
Only nonzero cells need be considered. The calculation of
Theorem~\ref{th:S2} applies cell by cell before the final Lucas
reduction. For precision we detail why it still applies after division.
For odd indices let $R_a=F_a/M(q,\delta)$, $0\le a\le r$, so
$R_r=1$. The odd contribution is
\[
 2^{2-r}m^2\sum_{k\ {\rm odd\ in\ cell}}k^{-2}R_0(k).
\]
To separate the scales, write
\[
 R_0=R_r+\sum_{a=1}^r (R_{a-1}-R_a).
\]
The initial $R_r$ contributes an odd integer in $\Z_2$ by
\eqref{halfrec}. In $R_{a-1}-R_a$ the new factors are one modulo
$2^{r-a+1}$. The cases $a=1,2$ thus vanish at the parity digit, since
$(2-r)+(r-a+1)=3-a\ge1$.
For $3\le a\le r$ the product difference is constant on subintervals
of length $2^{a-2}$ and their reciprocal-square sums have valuation
$a-3$. This proves integrality. After division by $2^{r-a+1}$
the linear term has opposite parity on consecutive such subintervals
within each half of length $2^{a-1}$. Indeed only the last cutoff
$\lfloor(2k-n)/2^{a-1}\rfloor$ changes, from even to odd.
There are $2^{r-a}$ such halves in the cell, so only $a=r$
can change the parity. The odd contribution is consequently
$1+[r\ge3]$ modulo two.

For even indices set $s=v_2(k)<r$, $l=r-s$ and $t=k/2^s$.
Write $R=r+2s-2$ and
\[
 J=J_2(n,k)^2J_2(n+k,k)J_2(2k,n).
\]
The contribution of $k$ to the numerator defining $C(q,\delta)$
is $W(n/2,k/2)(J-1)$. The smaller summand divided by $M$ equals
$2^{2l}$ times a unit. As in Theorem~\ref{th:S2}, the Jacobsthal
product minus one has valuation $R$ with the initial digit coming
from $J_2(n+k,k)$ alone. Since $2l+R=3r-2$, each normalized
term is an odd integer in $\Z_2$. For $\delta=1$ the number at
$s=r-1$ is one, and for $1\le s\le r-2$ it is $2^{r-s-2}$.
Their combined parity is $1+[r\ge3]$. Therefore $C(q,1)$ is even
and $C(q,0)$ is integral. For $m\ge5$ only the two exceptional cells in Step 1 can still contribute.

\smallskip\noindent\emph{Step 3. The odd indices to one more digit.}
We calculate $C(q,1)$ modulo four for every admissible $q$ and
every odd $m$, including $m=1,3$. Denote its odd-index part by
$A$. On any aligned interval of length $2^b$ with $b\ge1$,
\begin{equation}\label{eq:strongrec2}
 \sum_{j\ {\rm odd}}j^{-2}\equiv 2^{b-1}\pmod{2^{b+1}} .
\end{equation}
At $b=1,2$ this follows since every odd square is one modulo eight.
To double the length from $2^b$ with $b\ge2$, expand
$(j+2^b)^{-2}\equiv j^{-2}-2^{b+1}j^{-3}\bmod 2^{b+2}$.
The sum of the inverse cubes is even, since the number of odd terms is even. Doubling the previous sum
therefore gives the assertion. In particular the term $R_r=1$
contributes $m^2\equiv1\bmod4$ to $A$.

At $a=1$ the increment vanishes even at this precision. At $a=2$
the increment after normalization contributes twice the sum of
the following parities. Write $k=4v+2d+1$, $d=0,1$. In the
second and last products the new odd denominators end at
$2v+d$ and $4v+2d+1-n/2$, so the sum of their counts is
\[
 (v+d)+(2v+d+1-n/4)\equiv v+1-n/4\pmod2 .
\]
The first product is squared and drops out. For $r\ge3$ the two
values of $d$ pair off. For $r=2$ only $v=q,d=1$ occurs and
the contribution is $2q\bmod4$.

For $3\le a\le r$ put $v=\lfloor k/2^a\rfloor$ and let $d,e$
be the next two digits, so
$\lfloor k/2^{a-2}\rfloor=4v+2d+e$. On each such subinterval
the contribution to $A$ is exactly
\[
 (R_{a-1}-R_a)/2^{r-a+1}\pmod4,
\]
by \eqref{eq:strongrec2} and $m^2\equiv1\bmod4$.
First suppose $a<r$. The new factors have the form
$1\pm2^{r-a+1}m/j$ for odd $j$. After removing the constant and
dividing by $2^{r-a+1}$ only the linear term is needed modulo four.
Writing $H(b)=\sum_{1\le j\le b,\ j\ {\rm odd}}1/j$, the contribution
is therefore
\[
 mR_a\big(-H(2v+d)+H(4v+2d+e-n/2^{a-1})\big).
\]
The term $-H$ combines the first two products. The values of
$H(b)$ modulo four at $b\equiv0,1,2,3\bmod4$ are $0,1,1,0$
respectively. As $e$ varies the two last cutoffs are consecutive,
starting at an even number. The corresponding two values of $H$
add to one modulo four. Also $2H(2v+d)\equiv2(v+d)\pmod4$.
Summing over $e$ leaves $mR_a(1-2(v+d))$.
Here $R_a$ modulo four is determined only by the factors with
$v_2(j)=r-1$. Write $e_*=\lfloor k/2^{r-2}\rfloor\bmod2$.
In the second and last products these factors occur $q+1$ and
$2q+1+e_*-m$ times. Each is $-1$ modulo four, so
\[
 R_a\equiv(-1)^{q+1+e_*}\pmod4 .
\]
For $a\le r-2$, $e_*$ is fixed as $d$ varies and the two $d$ terms
cancel modulo four. For $a=r-1\ge3$, the cell consists of a single
such pair with $e_*=d$. The two signs now change together, giving
a contribution of two modulo four.

At $a=r\ge3$ the current cell has $v=q,d=1$. Let $V$ denote
$R_{r-1}$ at $e=0$. The only change at $e=1$ is an extra final
factor $1+2m/(4q+3-2m)$. Its denominator is one modulo four.
Since $R_r=1$, the sum of the two normalized increments is
\[
 (V-1)+Vm/(4q+3-2m)\equiv m\pmod4,
\]
using that $V$ is odd and $1+m$ even. Together the odd indices give
\[
 A\equiv
 \begin{cases}
 1+2q&r=2,\\
 1+m&r=3,\\
 3+m&r\ge4
 \end{cases}
 \pmod4 .
\]

\smallskip\noindent\emph{Step 4. The even indices to one more digit.}
Keep $s,l,t,R$ from Step 2 and $\delta=1$. For the smaller summand
we have
\[
 W(n/2,k/2)/(2^{2l}M)\equiv(-1)^{q+1+e_*}\pmod4 .
\]
Indeed $m^2/t^2\equiv1$, and among the remaining factors only
those with $v_2(j)=r-2$ matter. Their odd-part cutoffs in the second
and last products are $2q+1$ and $4q+2+e_*-2m$, exactly the counts
used in Step 3.

We compute the normalized correction for $J_2(n+k,k)$ first.
If $s\ge2$, apply \eqref{eq:strongrec2} on $t$ successive intervals
of length $2^s$. In Lemma~\ref{lem:jacS} this gives
$P\equiv-k/4\bmod 2^s$, since
$2P\equiv-\sum j^{-2}-k\sum j^{-3}\bmod 2^{s+1}$
and the sum of inverse cubes is even. Thus
\[
 \frac{J_2(n+k,k)-1}{2^R}
 \equiv-mt(t+2^lm)\pmod4 .
\]
Indeed the quadratic error has valuation at least $2(r+s)\ge R+2$.
For $s=1$ the central factor is $1+n/t$ and the remaining
$(t-1)/2$ pairs each contribute two after division by $2^R$
modulo four. The resulting residue is $m/t+t-1$.

For the squared factor,
\[
 J_2(n,k)=(-1)^{k/2}
     \prod_{\substack{0<j<k\\j\ {\rm odd}}}(1-n/j).
\]
The product is obtained by replacing $n$ by $-n$ in the preceding
calculation. Its normalized correction is odd, so squaring contributes
two modulo four. Finally $J_2(2k,n)-1$ contributes zero since
$2k$ and $2k-n$ are divisible by $2^{s+1}$. Products of corrections
disappear since $R\ge2$. The total correction divided by $2^R$ is
therefore $-m$ if $s=1$ or $l=1$, and $m$ otherwise. For $s=1$
use $m/t+t+1\equiv-m\bmod4$ at both odd residues $t\bmod4$.
For $s\ge2$ use
\[
 2-mt(t+2^lm)\equiv2-m-2^l\pmod4,
\]
which reduces to $-m$ for $l=1$ and to $m$ for $l\ge2$.

At $l=1$ the only index has $e_*=0$, contributing $(-1)^q m$.
At $l=2$ the only index has $e_*=1$, contributing $-(-1)^qm$
for $r=3$ and $(-1)^qm$ for $r\ge4$. For $l\ge3$ the two classes
of $e_*$ are equally numerous and cancel. Thus the even part is
$(-1)^qm,0,2$ modulo four for $r=2,3,\ge4$, respectively.
For $r=2$ the combined residue is $1+2q+(-1)^qm$,
equal to $1+m$ for either parity of $q$. For $r=3$ it is $1+m$,
and for $r\ge4$ it is $3+m+2\equiv1+m$. Thus we have the uniform
formula
\[
 \boxed{\ C(q,1)\equiv m+1\pmod4\ } .
\]

\smallskip\noindent\emph{Step 5. Completing the sum.}
For odd $m\ge5$ the only possible surviving terms come from the
two exceptional cells of Step 1. Each weight is four times an odd
integer. Their coefficients are even and equal modulo four, so
their weighted sum is divisible by sixteen.
For $m=1$ only $M(0,1)=1$ occurs and its coefficient is two
modulo four. The endpoint $k=n$ has smaller summand of valuation
two and its Jacobsthal correction has valuation at least $3r-1$,
so after normalization it contributes zero modulo four.
For $m=3$, the three nonzero cell weights
$M(1,1),M(2,0),M(2,1)$ are $16,40,100$. Since $C(q,1)\equiv0\pmod4$ in this case,
only $40$ survives modulo sixteen, multiplied by the odd coefficient $C(2,0)$.
Indeed for $\delta=0$ the odd part has parity $1+[r\ge3]$
as in Step 2, and the even part has parity $[r\ge3]$ since
$s=r-1$ is absent. The multiples of $2^r$ vanish by the same
argument as for odd $m\ge5$. The normalized valuations at $m=1,3$
are therefore one and three, respectively.
\end{proof}

\subsection{A four-digit formula and propagation in height}

The valuation at $m=1$ leaves two digits undetermined at the
precision of \eqref{fourO}. We now retain both. We include $m=3$
in the calculation as an independent way of recovering its residue.
Together with Theorem~\ref{th:binary-strong}, the result determines
the normalized difference for every positive multiplier.

\begin{corollary}\label{cor:ossone}
For every $m\ge1$ and $r\ge2$ we have
\begin{equation}\label{eq:ossone}
 s_7(2^rm)-s_7(2^{r-1}m)
 \equiv2^{3r-2}\big(14\ind_{\{m=1\}}+8\ind_{\{m=3\}}\big)\pmod{2^{3r+2}} .
\end{equation}
In particular, if $D_r(m)=s_7(2^rm)-s_7(2^{r-1}m)$, then
\[
 D_{r+1}(m)\equiv 8D_r(m)\pmod{2^{3r+5}}\qquad(r\ge2).
\]
\end{corollary}
\begin{proof}
For $m\notin\{1,3\}$ apply Theorem~\ref{th:binary-strong}.
The propagation follows by multiplying \eqref{eq:ossone} by eight
and subtracting the formula one height higher. It remains to
verify \eqref{eq:ossone} for $m=1,3$.
At heights two through four the recurrence of Corollary~\ref{cor:s72}
through $a_{48}$ gives, for $m=1,3$ respectively, the residue pairs
$(224,128),(1792,1024),(14336,8192)$.
Put $n=2^r m$ and assume $r\ge5$. All residues in the following
proof are modulo $16$ after division by $2^{3r-2}$.

\smallskip\noindent\emph{Unit indices.}
We index the factors afresh, starting at the coarsest scale.
For $m/2\le x<m$ write $q=\lfloor x\rfloor$ and
$F_0(x)=\binom{m-1}q^2\binom{m+q}q\binom{\lfloor2x\rfloor}m$.
For $x=k/2^r$ with $k$ odd set
\[
 U_a(x)=
 \prod_{\substack{0<j<2^a x\\j\ {\rm odd}}}(1-2^am/j)^2
 \prod_{\substack{0<j\le2^a x\\j\ {\rm odd}}}(1+2^am/j)
 \prod_{\substack{0<j\le2^a(2x-m)\\j\ {\rm odd}}}(1+2^am/j).
\]
Set $F_a=F_0\prod_{i=1}^a U_i$.
Thus the normalized sum of the odd terms is
$m^2 2^{2-r}\sum k^{-2} F_r(x)$ by extracting $(n/k)^2$.
Indeed factors with denominator divisible by $2^r$ give $F_0$.
Those with denominator $2^{r-a}j$ for odd $j$ give $U_a$,
since the first product ends at $k-1$, the second at $k$ and
the last at $2k-n$.
Set $C_a=F_{a-1}(U_a-1)/2^a$. These coefficients are
$2$-adically integral since each new factor is one modulo $2^a$.
The equality $F_r=F_0+\sum_{a=1}^r2^a C_a$ splits the odd sum
into the terms computed below.
For $t\ge2$ and $b\ge0$ one has
\begin{equation}\label{eq:oddpacket}
 2^{1-t}\!\!\sum_{\substack{b2^t<j<(b+1)2^t\\j\ {\rm odd}}}
 j^{-2}\equiv13\pmod{16}.
\end{equation}
For the initial interval $t=2$ this is $(1+1/9)/2\equiv13$.
Translation by $b2^t$ changes the unnormalized sum by a multiple
of $2^{t+4}$ for $t\ge3$. In fact the first correction contains
$2^{t+1}\sum j^{-3}$ with $\sum j^{-3}\equiv0\pmod8$ by reflection.
The quadratic correction contains $2^{2t}\sum j^{-4}$ with an even
sum. Higher terms are divisible by $2^{3t}$. For $t=2$ the same
argument gives $2^{t+3}$ instead. To start the induction at $t=3$
one computes $(1+1/9+1/25+1/49)/4\equiv13$. For $t\ge3$ the two sums on consecutive aligned intervals
agree modulo $2^{t+4}$. Adding them gains the one extra power
necessary to normalize the doubled interval. This proves \eqref{eq:oddpacket}.

Omitting the common $m^2$, the initial summand $F_0$ contributes
$13$ or $12$ respectively, by summing its values on the halves
and multiplying by $13$. The contribution
$2^{a+2-r}\sum k^{-2}C_a(k/2^r)$ is given by the following short
table, with $l=r-a$. Entries for $a+l<5$ are included only for completeness.
\[
\begin{array}{cc|rrrr}
 m&a\backslash l&0&1&2&\ge3\\ \hline
 1&1&4&8&13&1\\
 1&2&12&0&2&2\\
 1&3&4&8&8&8\\
 1&a\ge4&0&0&0&0\\
 3&1&0&0&4&4\\
 3&2&0&0&8&8\\
 3&a\ge3&0&0&0&0
\end{array}
\]
For $l\ge3$ the coefficient is constant on each interval indexed by
$b=\lfloor 2^{a+1}x\rfloor$, of length $2^{l-1}$ in $k$.
Formula \eqref{eq:oddpacket} shows that the result is independent
of $l$. Thus the table through $a=7$ needs only $r=a,a+1,a+2,a+3$.
For those entries one may use the three displayed products modulo
$2^{a+4}$, reduce $C_a$ modulo $16$, and sum only over odd
$m2^{r-1}\le k<m2^r$.

Here is the reason the calculation terminates. For $a\ge8$,
$F_{a-1}\equiv F_3$ and this last factor is constant in the
interior of each interval of length $1/16$ in $x$. Write
$h(i)=\sum_{0<j\le i,\ j\ {\rm odd}}1/j$ modulo $16$.
It has period $16$ by pairing opposite odd classes. For
$l=0$ the coefficient $(U_a-1)/(2^a m)$ reduces to
$h(2k)+h(k)-2h(k-1)$. For $l\ge1$ the corresponding expression
is $h(b)-h(\lfloor b/2\rfloor)$, with $b=\lfloor 2^{a+1}x\rfloor$.
After summing in the $k$ interval when $l\ge2$, the four weights in
the order of the table, apart from the common factor $mF_3$, are
\[
\begin{array}{ll}
 4j^{-2}(h(2j)+h(j)-2h(j-1)),&j=k\ {\rm odd},\\
 2j^{-2}w(j),&j=b\ {\rm odd},\\
 (2j+1)^{-2}w(j),&j=b,\\
 13w(j),&j=b,
\end{array}
 \qquad w(j)=h(j)-h(\lfloor j/2\rfloor).
\]
Each has period $32$ and sum zero modulo $16$ on
$0\le j<32$, as direct substitution verifies. Each interval
of length $1/16$ contains a whole number of such periods.
This proves the table and gives $13+1+2+8\equiv8$ and $9(12+4+8)\equiv8$ modulo $16$
for the normalized odd contribution when $r\ge5$.

\smallskip\noindent\emph{Even indices.}
In Lemma~\ref{lem:jacS} assume
$s=\min(v_2(K),v_2(L))\ge2$, $e=v_2(HKL)$.
Retaining four digits in the paired calculation gives
\[
 J_2(H,K)\equiv1+\big(-13+8\ind_{\{s=2\}}\big)HKL/4
 \pmod{2^{e+2}}.
\]
Indeed take $v_2(K)=s$ and put $S_i=\sum_{0<j<K,\ j\ {\rm odd}}j^{-i}$.
Then $P\equiv-(S_2+KS_3)/2\pmod{2^{s+2}}$
since $S_4$ is even and $3s-1\ge s+2$.
By \eqref{eq:oddpacket}, $S_2\equiv13K/2\pmod{2^{s+3}}$.
Reflection gives $S_3\equiv0\pmod8$ unless $s=2$, in which case
each block of length four contributes four modulo eight and the
number of blocks is odd. This gives the displayed constant.
Quadratic terms have valuation at least $2(e-s)\ge e+2$.

For $k=2^r q$ and $m=3$ the nonzero $W(m,q)$ are $360,400$,
divisible by eight. They retain these valuations at the smaller
scale and the Jacobsthal precision is at least $3r-1$. At $m=1$
the endpoint ratio $J_2(2n,n)^2$ has precision at least $3r$
and the smaller summand is divisible by four.
For $k=2^su$ with $u$ odd and $1\le s<r$, put $d=r-s$ and
$x=u/2^d$. Removing $(2^d m/u)^2$ from the smaller summand leaves
$F_{r-1}(x)\equiv F_3(x)$, also at $x=m/2$ by the indicated
strict and weak inequalities. Applying the last ratio formula
to $J_2(n,k)^2J_2(n+k,k)J_2(2k,n)$ gives the normalized difference
\[
 m^3 F_3(x)u^{-2}
 \left(-13u(2^d m+3u)+8\ind_{\{s=2\}}+2\ind_{\{s=1\}}\right).
\]
Indeed the numerator of the leading correction before
division by four is proportional to
\[
 2nk(n-k)+nk(n+k)+2nk(2k-n)=nk(n+3k).
\]
Dividing by $2^{r+2s}$ leaves $mu(2^d m+3u)$.
The remaining multiplier after removing its scale is $m^2F_3(x)/u^2$. For $s=2$ only the
unsquared second factor has the exceptional digit. For $s=1$ use
the odd product $U_r(x)$ directly. After division of $U_r-1$
by $2^rm$ the residue is $h(4u)-h(2u)\equiv-39u^2+2$,
as checked at $u=1,3,5,7$ using periodicity. Here $2^d$ is
divisible by $16$.

For $d\ge2$, the sum of $F_3(x)$ over odd
$m2^{d-1}\le u<m2^d$ is divisible by $2^{d-2}$.
Indeed $F_0$ has this multiplicity on each half. The term $F_i-F_{i-1}$
is divisible by $2^i$, and constant on intervals of length
$2^{d-i-1}$ for $i\le d-2$, each containing $2^{d-i-2}$
odd indices. For larger $i$ the divisibility holds term by term.
Since $u^{-2}\equiv1\pmod8$, the correction at $s=2$
vanishes after summation for $d\ge3$, and that at $s=1$ vanishes
for $d\ge5$. At the remaining boundary $s=1,d=4$, the list of
$F_3(u/16)$ modulo $16$ is $(15,11,13,9)$ for $m=1$ and
$(0,0,0,0,8,8,8,8,12,12,4,4)$ for $m=3$, in order of increasing
odd $u$. Both lists sum to zero modulo $16$, as needed. The main term vanishes at $d\ge6$
because $2^d\equiv0$ modulo $16$. For $d=1,2,3,4,5$ the
five sums of $-13m^3 F_3(x)(2^d m/u+3)$ are
$(9,9,4,0,0)$ for $m=1$ and $(12,4,0,0,0)$ for $m=3$.
Thus the even contributions are six and zero, respectively.
Adding eight proves \eqref{eq:ossone}. The program
\texttt{exceptional15.py} reproduces the finite calculations.
\end{proof}

At $m=2$ the exponent is attained at \emph{every} height.
Indeed $D_r(2)=D_{r+1}(1)$, so
\[
 v_2(D_r(2))=3(r+1)-1=3r+2\qquad(r\ge1).
\]
For $r=1$, Corollary~\ref{cor:s72} gives the sole exception $m=1$.
From height two onwards, the exact exceptional set is $\{1,3\}$.
The restriction $m\ge4$ in proposal (15) thus suffices uniformly.
Even within that original range, one cannot raise the exponent by
one uniformly. Taking $r=2,m=7$, the recurrence in
Corollary~\ref{cor:s72} gives $s_7(28)-s_7(14)\equiv256\bmod512$.

\subsection{Level eighteen and the loss of a ternary digit}\label{sec:tern18}

Put $D(k)=\binom{2k}k$. The binomial expression of \cite[equation (7) in the preprint]{OSS} is, for $n>0$,
\[
 s_{18}(n)=\sum_{0\le k\le n/3}(-1)^k\binom nk D(k)D(n-k)
 \left(\binom{2n-3k-1}n+\binom{2n-3k}n\right).
\]
Write $U_n(k)=(-1)^kD(k)D(n-k)/\binom nk$. Two useful expressions follow
by separating even and odd factors in $\binom{2n}{2k}$:
\begin{equation}\label{usplit}
 U_n(k)=(-1)^kD(n)\frac{\binom nk}{\binom{2n}{2k}}
       =D(n)\prod_{\substack{1\le j<2k\\j\ {\rm odd}}}(1-2n/j)^{-1}.
\end{equation}
Indeed $\binom{2n}{2k}/\binom nk=\prod_{j<2k,\ j\ {\rm odd}}(2n-j)/j$.
In particular $U_n(k)$ is an integer. To see this directly, at each prime
power $P$ let $x,y$ be the fractional parts of $k/P,(n-k)/P$. Its
contribution in the factorial valuation is
$\lfloor2x\rfloor+\lfloor2y\rfloor-\lfloor x+y\rfloor\ge0$,
since $x+y\ge1$ forces at least one of $x,y$ to be at least $1/2$.
For $p=2$ this also gives
$v_2(U_n(k))=v_2(D(n))=w_2(n)$, the number of ones in the binary
expansion, by \eqref{usplit} and the factorial valuation.

Combining the two terms in parentheses by division by $\binom{2n-3k}n$
gives the summand
\begin{equation}\label{termbin18}
 V(n,k)=\binom nk^2 U_n(k)\binom{2n-3k}n
                  \frac{3(n-2k)}{2n-3k}.
\end{equation}
The binomial times the fraction is always integral. The fraction is
invariant under simultaneous dilation. Consequently for $p\mid n,k$
the ratio of $V(n,k)$ to $V(n/p,k/p)$ is
\begin{equation}\label{jratio18}
 (-1)^{k-k/p}
 J_p(2n,n)\frac{J_p(n,k)^3}{J_p(2n,2k)}J_p(2n-3k,n).
\end{equation}
At $k=0$ or $3k=n$ an endpoint quotient is interpreted as one.

\begin{theorem}\label{th:18three}
Let $E_r(m)=s_{18}(3^rm)-s_{18}(3^{r-1}m)$. For $m\ge1$,
\[
 E_2(m)\equiv162(\ind_{\{m=1\}}+\ind_{\{m=2\}})\pmod{243}.
\]
For $r\ge3$ one has
\[
 E_r(m)\equiv 3^{3r-2}(1+m)\frac{E_2(m)}{3^4}
        \equiv 3^{3r-2}\ind_{\{m=1\}}\pmod{3^{3r-1}}.
\]
Together with Appendix~B\,\cite{P05}, this proves proposal (18) in \cite{OSS}
including the improved modulus $27$ at $r=1$.
\end{theorem}

\begin{proof}
First fix $r\ge2$, $n=3^rm$ and $t=r-1$, so $N=n/3=3^tm$.
For $3\mid k$, put $s=\min(r,v_3(k))$, including $s=r$ at zero.
In \eqref{jratio18} the sign is positive. Each Jacobsthal quotient
has one argument or complementary argument divisible by $3^r$ and
the other two divisible by $3^s$. Its deviation from one has
valuation at least $r+2s-1$. Moreover
$\binom nk=(n/k)\binom{n-1}{k-1}$ if $k>0$, hence $V(n,k)$ has
valuation at least $2(r-s)$ by integrality above. The ratio is a
unit and $2(r-s)+r+2s-1=3r-1$. Thus the terms with $3\mid k$
cancel against the smaller index to the required precision.

For $3\nmid k$ define
\[
 K(k)=\binom{n-1}{k-1}^2 U_n(k),\qquad
 G(k)=\binom{2N-k}{N}=\prod_{j=1}^{N-k}(1+N/j).
\]
The quotient $J_3(2n-3k,n)$ allows us to replace the last binomial
in \eqref{termbin18} by $G(k)$ modulo $3^t$, since it has precision
at least $r+1$. Also
\[
 \frac{3(n-2k)}{2n-3k}=\frac{3N-2k}{2N-k}
      =2-\frac{N}{2N-k}\equiv2\pmod{3^t}.
\]
Consequently
\begin{equation}\label{esum}
 E_r(m)\equiv 2n^2
       \sum_{\substack{0<k<N\\3\nmid k}}k^{-2}K(k)G(k)
       \pmod{3^{3r-1}} .
\end{equation}
We now evaluate the sum modulo $3^t$. The two factors vary on
different scales.

For $1\le a\le t$, write $k=q3^a+u$, $0<u<3^a$, and
$\delta=\lfloor2u/3^a\rfloor$. Let $K_a$ keep only factors
with $3^a\mid j$ in the two products for $K$, retaining $D(n)$.
For the squared binomial use $\prod_{j<k}(1-n/j)^2$.
The result is constant on the half indexed by $(q,\delta)$,
because the two upper cutoffs for retained factors are $q$
and $2q+\delta$, the latter restricted to odd indices after division.
Likewise let $G_a$ keep $3^a\mid j$ in $G$. Its cutoff is
$N/3^a-q-1$, constant on the whole block. Put $K_0=K,G_0=G$.
All these quantities are $3$-integral, since the removed factors
are units. For $1\le a\le t$ we have
\[
 K_{a-1}-K_a\in3^{r-a+1}\Z_3,\qquad
 G_{a-1}-G_a\in3^{t-a+1}\Z_3 .
\]
Expanding $K_{a-1}G_{a-1}-K_aG_a$ first as
$(K_{a-1}-K_a)G_{a-1}+K_a(G_{a-1}-G_a)$, the first part
contributes zero modulo $3^t$ after summation. For $a=1$ each
term suffices. For $a\ge2$ it is constant on each finer half,
where the reciprocal-square sum is divisible by $3^{a-2}$, and
$r-a+1+a-2=t$.

For the second part, write $u=d3^{a-1}+v$ with $d=0,1,2$
and $0<v<3^{a-1}$ when $a\ge2$. Expanding just the new factors gives
\[
 G_{a-1}-G_a\equiv
 3^{t-a+1}mG_a H_{2-d}\pmod{3^{t-a+2}},\qquad
 (H_0,H_1,H_2)\equiv(0,1,0)\pmod3.
\]
Indeed $\lfloor(N-k)/3^{a-1}\rfloor$ has last ternary digit $2-d$,
and the reciprocal sum on complete unit triples vanishes modulo three.
Products of at least two new deviations have valuation at least
$2(t-a+1)\ge t-a+2$. The error is constant on each finer half,
so the reciprocal-square sum raises its valuation to $t$.
For $a=1$ the whole difference is already zero modulo $3^t$.

Only the central third $d=1$ contributes. Its two halves belong to
the two halves of the coarser block. Each gives the factor $3^{a-2}$
modulo $3^{a-1}$ from the reciprocal-square sum. The resulting
contribution per coarser half is therefore $3^{t-1}mK_aG_a$
modulo $3^t$. We can replace $K_aG_a$ by $K_tG_t$ here since
all the omitted factors are one modulo three. For $a<t$ each
half of a length-$3^t$ block contains $3^{t-a}$ such halves.
Indeed the endpoints of a half-block of length $3^t/2$ lie on the
grid with step $3^a/2$, and any integer on a grid boundary is a
multiple of three, hence excluded. The count is divisible by three. Only $a=t\ge2$ survives.
Adding the contribution of the initial product $K_tG_t$ itself
therefore gives
\[
 \sum_{3\nmid k,\ 0<k<N} k^{-2} K(k)G(k)
 \equiv 3^{t-1}\bigl(1+\ind_{\{t\ge2\}}m\bigr)
       \sum_{q=0}^{m-1}\sum_{\delta=0}^1 (K_tG_t)_{q,\delta}
       \pmod{3^t}.
\]
The last sum modulo three is independent of $t$. In the retained
factors $n/3^t=3m$, $N/3^t=m$ and the cutoffs are independent of $t$.
The remaining scalar $D(n)$ has the same residue as $D(9m)$ by
successive Jacobsthal quotients. Comparing with $t=1$ in
\eqref{esum} now gives the asserted transfer, since
$2r+t-1=3r-2$. In both expressions the common factor is $2m^2$.
We compare the two expressions by multiplication, without cancellation
of $m$ in $\F_3$. Thus this argument includes $3\mid m$.

Finally apply (8.2)\,\cite{P05} to $b_{9m}-b_{3m}$ with $h=5$.
The period and the condition on its Newton polytope are checked in
Appendix~B\,\cite{P05}. For $1\le j<27$ the only nonzero
$c_{9j}$ modulo $243$ are $c_9=c_{18}=162$. To reproduce the
short table use the recurrence in that appendix through $9\cdot26$,
and subtract from $b_{9j}-b_{3j}$ the terms
$c_{9(j\bmod3^i)}b_{\lfloor j/3^i\rfloor}$ for
$1\le i<\ell(j)$ with $j\bmod3^i\ge3^{i-1}$ in increasing
order of $j$. Thus the difference is
$162\ind_{\{3\nmid m\}}b_{\lfloor m/3\rfloor}$ modulo $243$.
The digit values $b_1=6$, $b_2=54$ both vanish modulo three,
so every positive index has $3\mid b_j$ by Lucas factorization.
This gives the formula for $E_2$.
The second congruence follows from $2(1+1)\equiv1$ and
$2(1+2)\equiv0\pmod3$.
\end{proof}

\subsection{The binary estimate at level eighteen}

\begin{theorem}\label{th:18two}
For $r\ge2$ and $m\ge1$, put $R=r+v_2(m)$. Then
\[
  v_2\big(s_{18}(2^rm)-s_{18}(2^{r-1}m)\big)\ge 2R+w_2(m)+1 .
\]
In particular proposal (17) in \cite{OSS} holds for $m\ge2$ at every height.
\end{theorem}

\begin{proof}
Absorb $v_2(m)$ into the height. It suffices to take $m$ odd,
$r=R$ and $n=2^rm$. At odd $k$ the
last fraction in \eqref{termbin18} has valuation one.
Thus $v_2(V(n,k))\ge 2r+w_2(m)+1$.
At even $k$ put $s=\min(r,v_2(k))$. In \eqref{jratio18}
only the sign of $J_2(n,k)^3$ can be negative, since $n/2$ is
even and $k$ is even. Its sign is
$(-1)^{(k/2)((n-k)/2)}=(-1)^{k/2}$, cancelling the displayed sign.
Each Jacobsthal precision is at least $r+2s-2$. When $s<r$ we have
$v_2(2n-3k)=s$ and $v_2(n-2k)\ge s+1$, so \eqref{termbin18}
has valuation at least $2(r-s)+w_2(m)+1$. This gives a
difference of valuation at least $3r+w_2(m)-1$. When $s=r$,
every triple in the Jacobsthal estimate consists of multiples
of $2^r$ with at least one multiple of $2^{r+1}$, since one
entry is the sum of the other two. The precision is therefore at
least $3r-1$, and integrality of the binomial times its rational
prefactor gives the same final estimate. Since $3r-1\ge2r+1$
this proves the bound. For $m\ge2$ either $v_2(m)\ge1$ or
$w_2(m)\ge2$. The first height is covered by Appendix~B\,\cite{P05}.
\end{proof}

\section{Convergence of the normalized difference at every prime}
\label{sec:limitAll}

The four-digit calculation raises a general question. When we ask
for any fixed number of digits, can increasing the height keep
changing them? The answer for the whole family $S$ is negative.
The bounds below are chosen for uniformity. For instance, the
preceding section gives a much earlier starting height for four
binary digits at level seven.

\begin{theorem}\label{th:primeLimit}
Let $p$ be a prime, $m\ge1$, $A\ge2$ and $B,C\ge0$ integers.
Write
\[
 D_r(m)=S(p^rm;A,B,C)-S(p^{r-1}m;A,B,C),\qquad
 Z_r(m)=p^{2-3r}D_r(m).
\]
For every $h\ge2$ the numbers $Z_r(m)$ lie in $\Z_p$ and have
the same residue modulo $p^h$ for all $r\ge6h+8$. Thus
$Z_r(m)$ converges in $\Z_p$ as $r$ tends to infinity. In particular
\[
 D_{r+1}(m)\equiv p^3 D_r(m)\pmod{p^{3r+1+h}}
 \qquad (h\ge2,\ r\ge6h+8).
\]
The starting height is independent of the prime, the multiplier
and all three exponents.
\end{theorem}

We use three elementary observations before separating the
summation indices. All congruences of sums of reciprocals are
taken in $\Z_p$, and a sum marked by a star omits multiples of $p$.

\subsection{Reciprocal sums at two scales}

Put $P=p^t$, $t\ge1$, and define
\[
 L_t=p^{1-t}\sum_{0<j<P}^{*} j^{-2}.
\]
For every positive integer $i$ the sum of $j^{-i}$ over a full
block of length $P$ has valuation at least $t-1$. Indeed, split
the block into $p$ blocks of length $p^{t-1}$. Their terms
agree modulo $p^{t-1}$ after translation. Induction starting at
$t=1$ proves the assertion. Translation by $bP$ changes the sum
of inverse squares modulo $p^{2t}$ by
$-2bP\sum^* j^{-3}$, of valuation at least $2t-1$.
Combining $p$ consecutive blocks and dividing by $p^t$ gives
\[
 L_{t+1}\equiv L_t\pmod{p^{t-1}}.
\]
Hence $L_t$ converges to a number $L\in\Z_p$. Every translated
block has normalized sum congruent to $L$ modulo $p^h$ once
$t\ge h+2$.

For integers $b\ge0$ let
\[
 E_t(b)=p^{2-t}\sum_{bP/2\le j<(b+1)P/2}^{*} j^{-2}.
\]
Here $t=0$ is also allowed. These quantities are integral and, for
fixed $b$, are constant modulo $p^h$ for $t\ge h+3$.
For $p=2$ and $t\ge2$ this is the full-block assertion at $t-1$.
For odd $p$ and $t\ge1$ write $b=2v$ or $2v+1$.
The two unnormalized sums are
\[
 \sum_{0<j<P/2}^{*}(vP+j)^{-2},\qquad
 \sum_{0<j<P/2}^{*}((v+1)P-j)^{-2}.
\]
Their normalized sum is congruent to $pL$ in the indicated
range. Their normalized difference is
\[
 -2(2v+1)p^2\sum_{0<j<P/2}^{*}j^{-3}
                  \pmod{p^{t+2}},
\]
by the binomial expansion. It is integral, and the half sum of
inverse cubes is constant modulo $p^h$ for $t\ge h$. In fact
complete blocks of length $p^h$ sum to zero by reflection, and
the incomplete part has length $(p^h-1)/2$. As two is invertible
this proves both assertions. The cases $t=0,1$ are integral directly.

\subsection{A comparison of the binomials to arbitrary precision}

Take $H=K+N$, with $K,N>0$, $s=\min(v_p(K),v_p(N))\ge h+2$,
and $e=v_p(HKN)$. We claim
\begin{equation}\label{eq:jaclimit}
 J_p(H,K)-1\equiv -\frac{pL}{2}\frac{HKN}{p^2}
                      \pmod{p^{e-2+h}} .
\end{equation}
Choose $K$ of valuation $s$ by symmetry. As in
Lemma~\ref{lem:jacS}, the paired factors are $1+HN/(j(K-j))$.
There is no unpaired unit. The terms of degree two and higher
have valuation at least $2(e-s)\ge e-2+h$. Write $P_0$ for the
sum of the reciprocals $1/(j(K-j))$ over one representative
per pair. Expanding the full sum gives
\[
 2P_0\equiv-\sum_{0<j<K}^{*}j^{-2}
             -K\sum_{0<j<K}^{*}j^{-3}\pmod{p^{2s}} .
\]
The second term has valuation at least $2s-1$. The first sum
without its sign, split into $K/p^s$ blocks, is congruent to
$(K/p)L$ modulo $p^{s-1+h}$. Division by two loses at most
one digit. Multiplying by $HN$ proves \eqref{eq:jaclimit}.
The formula has zero correction at the endpoints.

We will also need just the lower bound $e-2$ when $s<h+2$.
For odd $p$, the same pairing has no unpaired unit and the first
sum is divisible by $p^{s-1}$. This even gives $e-1$.
At two the estimate is relative to the sign in
Lemma~\ref{lem:jacS}.

\subsection{Unit factors and the coarsest partition}

\begin{proof}[Proof of Theorem~\ref{th:primeLimit}]
Fix $h\ge2$, $r\ge6h+8$, $n=p^r m$. We may suppose $p\nmid m$,
since $Z_r(p^j m)=p^{3j}Z_{r+j}(m)$. Work on $0\le x<m$ when
$C=0$, and on $m/2\le x<m$ otherwise. For $x$ not an integer,
$q=\lfloor x\rfloor$, put
\[
 F_0(x)=\binom{m-1}{q}^A\binom{m+q}{q}^B
                         \binom{\lfloor 2x\rfloor}{m}^C
\]
and, for $a\ge1$, put
\begin{align*}
 U_a(x)&=\prod_{0<j<p^a x}^{*}(1-p^am/j)^A
 \prod_{0<j\le p^a x}^{*}(1+p^am/j)^B
 \prod_{0<j\le p^a(2x-m)}^{*}(1+p^am/j)^C,\\
 F_a(x)&=F_0(x)\prod_{i=1}^a U_i(x).
\end{align*}
A factor with exponent zero is omitted. For $x=k/p^r$ in this
range with $p^r\nmid k$, separating the divisors of the product
for $\binom nk=(n/k)\binom{n-1}{k-1}$ and the two other binomials
gives
\begin{equation}\label{eq:decomplim}
 W(n,k)=(n/k)^A(-1)^{A(k-1-q)} F_r(x).
\end{equation}
Indeed the $q$ factors divisible in index by $p^r$ in the
first product give $(-1)^q\binom{m-1}q$ before raising to $A$.
The second and third products at that scale have lengths $q$
and $\lfloor2x\rfloor-m$. At the lower indices the valuation
$r-a$ gives exactly $U_a$. In particular
\[
 U_a\equiv1\bmod p^a,\qquad F_j\equiv F_h\bmod p^h\quad(j\ge h).
\]
The function $F_h$ is constant inside every interval of length
$1/(2p^h)$ with endpoints on that grid. We call these the coarse
intervals. When a sampled point is a boundary we keep the strict
and weak cutoffs in the products.

\smallskip\noindent\emph{Integrality at the earlier heights.}
For this paragraph let $r\ge1$ be arbitrary. Absorb any power of
$p$ in $m$ into the height as above. For $k$ divisible by $p$, compare
the corresponding summands by the quotient
\[
 J_p(n,k)^A J_p(n+k,k)^B J_p(2k,n)^C .
\]
Again omit zero powers and pairs of zero summands. With
$s=\min(r,v_p(k))$, each nontrivial cubic product in these
comparisons has valuation at least $r+2s$. The smaller summand
has valuation at least $A(r-s)$ by extracting $n/k$ when $s<r$.
When the total sign is positive, the comparison therefore costs
at least
\[
 A(r-s)+r+2s-2=3r-2+(A-2)(r-s).
\]
A negative sign can occur only at two. If $r=1$, every unit
quotient differs from one by an even number, which suffices.
For $r>1$ the second and third comparisons each have a factor
$n/2$ in the sign exponent. Thus a negative total sign requires
$s=1$ and $A$ odd, and then $A(r-1)+1\ge3r-2$.

For the unit indices the factor $(n/k)^A$ suffices if $A\ge3$.
When $A=2$ use the exact expansion in Step~1 below, at each
scale $0\le a\le r$, with $C_0=F_0$. Put $t=r-a$.
At $t=0,1$ the multiplier $p^{2-t}$ is integral. At $t\ge2$
the endpoints of each interval of length $p^t/2$ in $k$ are
nonintegral or divisible by $p$. The corresponding normalized
sum is an integral multiple in $\Z_p$ of $E_t(b)$ because
$C_a$ is constant in the interior. This proves $Z_r(m)\in\Z_p$
at every height. We return to $r\ge6h+8$ for stabilization.

\smallskip\noindent\emph{Step 1. The unit indices for $A=2$.}
Using \eqref{eq:decomplim}, their contribution to $Z_r$ is
\[
 m^2p^{2-r}\sum_k^* k^{-2}
  \left(F_0(x)+\sum_{a=1}^r p^a C_a(x)\right),
 \quad C_a=F_{a-1}(U_a-1)/p^a .
\]
The $F_0$ part is a finite sum of $E_r(b)$ with fixed coefficients.
For $1\le a<3h+3$ write $t=r-a$. The factor $C_a$ is constant
inside intervals of length $1/(2p^a)$, and a unit index cannot
be an endpoint because $t\ge h+3$. The contribution is a sum of
$E_t(b)$ times fixed integral factors, again stable modulo $p^h$.

For the other $a$ we prove cancellation, with one possible
stable endpoint term. Define
\[
 H(z)=\sum_{0<j\le z}^{*}1/j,\qquad H_<(z)=\sum_{0<j<z}^{*}1/j.
\]
For a real argument, the first function modulo $p^h$ extends
periodically to the whole real line with period $p^h$, since the
complete reciprocal sum vanishes by reflection. At $p=2$ we use
$h\ge2$ so that no unit is its own negative. The same holds for
the second function. For a nonintegral $z$ we have
$\lfloor-z\rfloor=-1-\lfloor z\rfloor$. For nonintegral $z$, reflection gives
$H(-z)\equiv H(z)\bmod p^h$.
Since $a\ge3h+3$, all quadratic terms in $U_a-1$ vanish after
division by $p^a$ modulo $p^h$. Thus $C_a(k/p^r)$ is congruent to
$mF_h(k/p^r)G_t(k)$, where
\[
 G_t(k)=-2H_<(k/p^t)+B H(k/p^t)+C H(2k/p^t).
\]
We used periodicity to remove the shift $p^a m$ in the last term.
Each replacement in this congruence is valid inside the normalized
sum. In fact for $t\ge2$ both sides are constant on the interiors
of the intervals of length $p^t/2$ in $k$, whose weighted sums
after multiplication by $p^{2-t}$ are integral by the formula
for $E_t$. Endpoints are nonunits or nonintegral. For $t=0,1$
the multiplier is itself integral.

On a coarse interval in $x$, its length in $k$ is $p^{r-h}/2$.
The weight $k^{-2}G_t(k)$ on units, extended by zero elsewhere,
is periodic modulo $p^h$ with period $p^{t+h}$. When $t>2$
we use the period after summing over intervals of length $p^t/2$.
To justify this at the required precision, translation by $p^{t+h}$
leaves $G_t$ unchanged modulo $p^h$ and changes $k^{-2}$ by
a multiple of $p^{t+h}$. The first error disappears by the
integrality of $E_t$, and the second disappears termwise even
after multiplication by $p^{2-t}$. Thus the normalized sum of
a full period is integral and the same modulo $p^h$ on consecutive
periods.

For $p=2$ a coarse interval contains $2^{a-2h-1}$ such periods.
Its contribution is zero modulo $2^h$. For odd $p$ and $t\ge1$,
take two consecutive coarse intervals starting at an integral
multiple of $p^{r-h}$ in $k$. Compare the weights without their
possibly different coarse factors. Their union contains $p^{a-2h}$
periods. Reflection about its midpoint sends $k$ to
$(2b+1)p^{r-h}-k$ for some integer $b$. Both $k/p^t$ and
$2k/p^t$ are nonintegral at units, so $G_t$ is unchanged modulo
$p^h$. The preceding error argument applies also to reflection.
The two normalized half sums are therefore equal, and their sum
vanishes modulo $p^h$. Each vanishes separately since $p$ is odd.
This comparison concerns only the periodic weight, so a half
outside the original summation range causes no restriction.

For odd $p$ and $t=0$ there is just one index $a=r$ in the
decomposition. Reflection need not preserve the strict cutoff.
Instead write $p^{r-h}=p^h M$ with $M=p^{r-2h}\equiv0\bmod p^h$.
The left half contains $(M-1)/2$ whole periods followed by
the first half of a single period. The right half has the complementary
description. The whole-period count is fixed modulo $p^h$ since
two is invertible. Hence both sums have stable residues. This
concludes the unit calculation for $A=2$.

\smallskip\noindent\emph{Step 2. The remaining unit indices.}
If $A\ge4$, the factor $p^{2-3r}n^A$ is zero modulo $p^h$. If $A=3$,
the unit sum modulo $p^h$ is
\[
 p^2m^3\sum_k^* (-1)^{k-1-q} k^{-3} F_h(k/p^r).
\]
At two the sign is fixed on a coarse interval, which contains a
multiple of $2^h$ full periods of the reciprocal weight.
At an odd prime set $P=p^{r-h}$. On $[bP,(b+1)P)$ the weight
$(-1)^{k-1}k^{-3}$ has equal sums on its two halves modulo $p^h$.
Indeed reflection reverses both the sign and the inverse cube.
Its sum on the full interval is independent of $r$ modulo $p^h$.
The blocks of length $p^h$ alternate in sign, there are an odd
number of them, and the first sign is determined by $b$.
The extra factor $(-1)^q F_h$ is constant on each half, proving
stability.

\smallskip\noindent\emph{Step 3. Multiples of $p^r$.}
At $k=p^r q$, compare the two summands by the product
\begin{equation}\label{eq:ratioLim}
 J=J_p(n,k)^A J_p(n+k,k)^B J_p(2k,n)^C.
\end{equation}
Omit simultaneous zeros. The factor $W(n/p,k/p)$ is fixed
modulo $p^h$ for sufficiently large $r$ in our range, since each
successive quotient at height $i\ge h+2$ is one modulo
$p^{3i-2}$. By \eqref{eq:jaclimit}, the residue of
$p^{2-3r}(J-1)$ is constant. More explicitly, the three cubic
products after division by $p^{3r}$ are
\[
 mq(m-q),\qquad mq(m+q),\qquad 2mq(2q-m).
\]
Multiply by the respective exponents, add and multiply by
$-pL/2$. Products of two corrections vanish at this precision
because $3r-2\ge h$. This includes the endpoints by the
quotient convention.

\smallskip\noindent\emph{Step 4. Indices of large positive valuation.}
For $s=v_p(k)$ with $h+2\le s<r$, write $d=r-s$, $k=p^s u$.
The possible unit indices $u$ satisfy $0<u<mp^d$ and, when
$C>0$, $2u\ge mp^d$. For each such $u$ the smaller summand
divided by $p^{Ad}$ is, modulo $p^h$,
\[
 (m/u)^A(-1)^{A(p^{s-1}u-1-q)} F_h(u/p^d).
\]
Here $q=\lfloor u/p^d\rfloor$, and the parity of $p^{s-1}u$ is
independent of $s$. The common lower bound for the valuations
of the three cubic products is $r+2s$. Applying \eqref{eq:jaclimit}
in \eqref{eq:ratioLim} gives
\begin{align*}
 p^{2-r-2s}(J-1)&\equiv
 -\frac{pL}{2}mu\big((A+B-2C)p^d m+(-A+B+4C)u\big)
                       \pmod{p^h}.
\end{align*}
The scale left after multiplying the two displayed quantities
is $p^{Ad+r+2s-3r}=p^{(A-2)d}$. Thus each fixed $d$ contributes
a residue independent of $r$. For $d\ge3h+3$ the residue vanishes
if $A\ge3$. If $A=2$ the term with $p^d$ disappears and $u^2$
cancels the inverse square, leaving a constant times $F_h(u/p^d)$.
Each coarse interval has a multiple of $p^h$ unit indices. For
odd $p$ the count is $(p-1)p^{d-h-1}/2$ by reflection. For
$p=2$ it is $2^{d-h-2}$. Thus the entire tail vanishes.
All distances $1\le d<3h+3$ already occur in this step at our
starting height.

\smallskip\noindent\emph{Step 5. Indices of small positive valuation.}
Let $1\le s\le h+1$, $d=r-s$ and $k=p^s u$. If $A\ge3$,
the same valuation bound on $J-1$ suffices to gain
$(A-2)d\ge h$, except when $p=2$, $s=1$ and $A$ is odd.
In this case $v_2(J-1)\ge1$ and the valuation after normalization
is at least $(A-3)d$. For $A=3$ compute the two summands separately
using \eqref{eq:decomplim}. Their normalized difference is
\[
 -(-1)^q (m/u)^3 (F_r(u/2^d)+F_{r-1}(u/2^d))/2
 \equiv -(-1)^q(m/u)^3 F_h(u/2^d)\pmod{2^h}.
\]
Indeed both functions agree with $F_h$ modulo $2^{h+1}$.
The unit sum on each coarse interval vanishes by periodicity.

It remains to handle $A=2$. Comparing the two products directly,
the sign disappears and $J=U_r(u/p^d)$. Put $b=2s+h$. The
linear approximation modulo $p^{r+b}$ is valid because $r\ge b$.
Using reciprocal sums now taken modulo $p^b$, we obtain
\[
 (J-1)/p^r\equiv m\big((B-2)H(p^su)+C H(2p^su)\big)
                                             \pmod{p^b}.
\]
The strict cutoff has disappeared because $p\mid k$. The expression
on the right is divisible by $p^{2s-2}$ by the lower bound for
$J-1$, including the squared sign at two. After this division
and multiplication by $(m/u)^2$, the resulting function of units
is periodic modulo $p^h$ of period $p^b$, extended by zero on
nonunits. For odd $p$ it is even, since reflection of the reciprocal
sum at a multiple of $p$ does not change its value. The remaining
factor is $F_h(u/p^d)$, constant on each coarse interval.
For $p=2$ the number of periods in such an interval is
$2^{d-h-1-b}$, a multiple of $2^h$. For odd $p$ a pair of halves
contains $p^{d-h-b}$ periods, again a multiple of $p^h$, and
reflection gives equal sums before multiplication by $F_h$.
Indeed the smaller of the two exponents satisfies
\[
 d-h-1-b=r-3s-2h-1
 \ge (6h+8)-3(h+1)-2h-1=h+4 .
\]
Here we used $d=r-s$, $b=2s+h$ and $s\le h+1$.
This proves vanishing in the last range.

All contributions are now integral and stable at precision $p^h$.
The compatibility as $h$ increases follows by evaluating both
residues at any common sufficiently large height. Completeness
of $\Z_p$ gives the limit. Finally multiply
$Z_{r+1}-Z_r\in p^h\Z_p$ by $p^{3r+1}$.
\end{proof}

\begin{corollary}\label{cor:limitDecision}
For fixed $p,m,A,B,C,h$ as above, put $R=6h+8$.
The congruences $D_r(m)\equiv0\bmod p^{3r-2+h}$ for all
$r\ge1$ are equivalent to those at $1\le r\le R$.
If the limiting normalized difference is nonzero of valuation
$w$, then $v_p(D_r(m))=3r-2+w$ for
$r\ge6\max(2,w+1)+8$.
\end{corollary}
\begin{proof}
Height $R$ determines the stable residue. If that residue vanishes,
each higher height has the same precision. For the second assertion
choose the precision strictly larger than $w$, so that equality of
residues preserves the valuation.
\end{proof}

\subsection{Eliminating the multiplier and reducing the parameters}

\begin{theorem}\label{th:limitUniform}
Fix a prime $p$ and $h\ge2$. Set $R=6h+8$, $K_r=3r-2+h$
and $K=K_R$. For $A\ge2$ and $B,C\ge0$ the following two
conditions are equivalent.
\begin{enumerate}
\item $p^{K_r}\mid D_r(m)$ for every $r,m\ge1$.
\item $p^{K_r}\mid D_r(m)$ for
$1\le r\le R$ and $1\le m<p^{2r-2+h}$.
\end{enumerate}
Moreover, put $T=(p-1)p^{K-1}$ and define
\[
 \rho(e)=
 \begin{cases}
 e, &e<K,\\
 K+((e-K)\bmod T),&e\ge K.
 \end{cases}
\]
The answer for $(A,B,C)$ is the same as for
$(\rho(A),\rho(B),\rho(C))$.
\end{theorem}
\begin{proof}
The forward implication is immediate. For the converse first fix
a height $r\le R$. The Laurent model in the proof of
Theorem~\ref{th:S3} works at every prime. Apply
(8.2)\,\cite{P05} with precision $K_r$ and with $n=p^{r-1}m$.
All prefixes of length less than $r$ vanish. Setting $i=j-r+1$
in the remaining terms gives
\[
 D_r(m)\equiv\sum_{i=1}^{K_r-r}
 \ind_{\{u_i\ge p^{i-1}\}}\,
 c_{p^r u_i}\,S(\lfloor m/p^i\rfloor)
 \pmod{p^{K_r}},\qquad u_i=m\bmod p^i .
\]
If $1\le m<p^{K_r-r}$ and $m$ has $a$ base-$p$ digits, the
term at $i=a$ is $c_{p^r m}$ since $S(0)=1$. Terms with $i>a$
are absent. All earlier terms that occur have $0<u_i<m$.
Increasing induction on $m$ therefore gives
$c_{p^r m}\equiv0\bmod p^{K_r}$ throughout this range.
For arbitrary $m$ every nonzero prefix appearing on the right
belongs to that same range. Thus all multipliers satisfy the
congruence at height $r$, because $K_r-r=2r-2+h$.
Apply Corollary~\ref{cor:limitDecision} to each multiplier to
obtain every higher height.

Finally each term at the finitely many testing heights is a
product of powers of integer binomials. For any integer $z$ and
$e\ge K$, a nonunit gives zero modulo $p^K$ for both $z^e$ and
$z^{\rho(e)}$. For a unit, Euler's theorem gives $z^T\equiv1$
modulo $p^K$. Lower powers, including the zeroth power, are
unchanged. Therefore reduction preserves all the finite tests,
and the equivalence already proved transfers the conclusion
to the infinite assertion.
\end{proof}

This gives a finite classification procedure for every fixed prime
and extra precision. The sizes in Theorem~\ref{th:limitUniform}
grow rapidly. The ternary table in Section~\ref{sec:oss} is much
smaller at $h=2$, since it uses an exact cancellation already at
the first height. The limit theorem alone gives no assertion that
its limit is nonzero. A calculation of an initial nonzero digit,
as for the exceptional binary multipliers, is separate.

\section{An arithmetic factor of the limiting difference}\label{sec:arithlimit}

We retain the notation of Section~\ref{sec:limitAll}. Our purpose
is to distinguish two possible causes for an exceptional gain in
precision. One is common to an entire prime. The other depends on
the weighted binomial sum. Put
\[
 Z_\infty(m)=\lim_{r\to\infty}Z_r(m),\qquad
 \kappa_p=\frac{pL}{2},\qquad
 L=\lim_{t\to\infty}p^{1-t}\sum_{0<j<p^t}^{*}j^{-2}.
\]
In particular $\kappa_2=L$. We will factor $Z_\infty(m)$ without
ever dividing by $L$. This precaution matters in a question about
vanishing. All formulas below are for $m\ge1$ with $p\nmid m$.
The identity $Z_\infty(p^j m)=p^{3j}Z_\infty(m)$ gives the
general multiplier.

\subsection{Complete, alternating and half sums}

For odd $p$ let $\omega$ be the Teichm\"uller character. We use
the Kubota--Leopoldt normalization in which
$L_p(1-k,\chi)=L(1-k,\chi\omega^{-k})$ with the Euler factor at
$p$ removed \cite[Theorem~1.1]{GuitartKL}. The following calculation
also gives a definition of the common factor by elementary limits.

\begin{lemma}\label{lem:threeL}
For every odd prime,
\begin{align}
 L&=2p L_p(3,\omega^{-2}),\label{eq:KLfactor}\\
 \lim_{t\to\infty}\sum_{0<j<p^t}^{*}(-1)^{j-1}j^{-3}
    &=\frac{3L}{4p},&
 \lim_{t\to\infty}\sum_{0<j<p^t/2}^{*}j^{-3}
    &=-\frac{3L}{p}.\label{eq:twoH}
\end{align}
For $b\ge0$ and every prime put
\[
 w_b=
 \begin{cases}
 1 & p=2,\\
 1+6(-1)^b(2\lfloor b/2\rfloor+1)&p>2 .
 \end{cases}
\]
Then $\lim_t E_t(b)=\kappa_p w_b$.
\end{lemma}

\begin{proof}
Write $B_j(X)$ for the Bernoulli polynomials defined by
$ze^{Xz}/(e^z-1)$ as an exponential generating function, and
$B_j=B_j(0)$. We explain the interchanges of limits. For an
integer exponent $e$ positive or negative put
\[
 M_t(e)=p^{-t}\sum_{0<j<p^t}^{*}j^e.
\]
As with inverse powers in Section~\ref{sec:limitAll}, the unnormalized
sum has valuation at least $t-1$, uniformly in $e$. For the induction
one only uses invariance of unit powers under translation modulo
$p^{t-1}$. Under $j\mapsto j+bp^t$ the linear correction is
$ebp^t j^{e-1}$ and the remainder is divisible by $p^{2t}$,
including for negative exponents by the integral binomial expansion.
The change in the sum has valuation at least $2t-1$. Combining $p$
translates and dividing by $p^{t+1}$ proves
\[
 v_p(M_{t+1}(e)-M_t(e))\ge t-2 .
\]
The convergence is uniform in $e$. At fixed $t$, unit powers with
exponent $k_i=(p-1)p^i-2$ tend to inverse squares by Euler's theorem.
Take $i$ sufficiently large that $k_i$ is positive. For a fixed
positive $k$, summing all $k$th powers and subtracting the multiples
of $p$ gives
\[
 \lim_t M_t(k)=(1-p^{k-1})B_k .
\]
Indeed
$\sum_{j=0}^{P-1} j^k=(B_{k+1}(P)-B_{k+1})/(k+1)$, whose linear
term in $P$ is $B_kP$. The multiples of $p$ contribute
$p^k B_k\cdot (P/p)$ at linear order. Thus
\[
 L/p=\lim_i(1-p^{k_i-1})B_{k_i}
     =\lim_i -k_i L_p(1-k_i,\omega^{-2})=2 L_p(3,\omega^{-2}).
\]
We used $k_i\equiv-2\bmod p-1$ and continuity at $3$. When $p=3$ the character is trivial.
Here meromorphy and the finite limit along $1-k_i$ also rule out a pole at $3$.

Now put $n=k_i-1$, which is odd. No normalization by $p^t$
occurs in the alternating sums, so Euler's theorem permits
replacement of $j^{-3}$ by $j^n$ with an error tending uniformly
to zero in the whole sum. For $P=p^t$ the unrestricted alternating
power sum is
\[
 \sum_{0<j<P} j^n-2^{n+1}\sum_{j=1}^{(P-1)/2}j^n .
\]
As $t$ increases its first term tends to zero. In the second sum
the upper endpoint plus one tends to $1/2$. The identity
$B_{n+1}(1/2)=(2^{-n}-1)B_{n+1}$ follows by separating even and
odd terms in the generating function. Thus the limit of the whole
expression is $(2^{n+2}-2) B_{n+1}/(n+1)$. Excluding multiples
of $p$ multiplies it by $1-p^n$ since $p$ is odd. Finally
$2^{n+2}\to1/2$, $n+1\to-2$ and the preceding Bernoulli limit
gives $3L/(4p)$. Separating the even terms of the alternating
inverse cube sum writes it as the full inverse cube sum minus
one fourth of the half sum. The former tends to zero by reflection.
This proves \eqref{eq:twoH}.

For odd $p$ the sum of $E_t(2v)$ and $E_t(2v+1)$ tends to $pL$.
Their difference tends to $-2(2v+1)p^2(-3L/p)$ by the expansion
in Section~\ref{sec:limitAll}. Adding and subtracting gives the
weights $w_b$. At two each half is a complete block at height
$t-1$ and has limit $L$ after normalization.
\end{proof}

\subsection{Two convergent contributions}

For $y\in[0,m]\cap\Z[1/p]$ put
\[
 W_\infty(m,y)=\lim_{j\to\infty} W(p^jm,p^jy),\qquad
 P_m(y)=my\big((A+B-2C)m+(-A+B+4C)y\big).
\]
Only $j$ for which $p^jy$ is integral are used. If a summand
vanishes identically, use zero. For fixed $y$ the successive
ratios at sufficiently large heights are products of the quotients
in \eqref{eq:jaclimit} and tend to one. Thus the products converge
and a nonzero initial term retains its valuation. Let $\mathcal Y_d$
consist of the $y$ of exact denominator $p^d$, including all
integers in the interval when $d=0$. Define
\[
 \mathcal R=\sum_{d\ge0}\ \sum_{y\in\mathcal Y_d}
                   P_m(y) W_\infty(m,y).
\]
The inner sum is taken first. For $d\ge1$ the valuation of each
term is at least $(A-2)d$ by extraction of $(m/y)^A$.
For $A=2$ we will justify convergence of the grouped sum separately.

Let $I=[0,m)$ if $C=0$ and $I=[m/2,m)$ otherwise. Subdivide $I$
into intervals $[b/(2p^a),(b+1)/(2p^a))$, and write $\mathcal B_a$
for their indices and $x_{a,b}=(2b+1)/(4p^a)$ for their midpoints.
Use the functions $F_a,U_a$ defined in Section~\ref{sec:limitAll},
and put
\[
 C_0=F_0,\qquad C_a=(F_a-F_{a-1})/p^a\quad(a\ge1).
\]
These functions are constant on the open subintervals at the
corresponding scales. For $A=2$ set
\[
 \mathcal D=\sum_{a\ge0}\sum_{b\in\mathcal B_a}
                   w_b C_a(x_{a,b}).
\]
When $p$ is odd use the additional sums
\begin{align*}
 \mathcal V&=\lim_{a\to\infty}
    \sum_{b\in\mathcal B_a}(-1)^b F_a(x_{a,b}),\\
 \mathcal U&=\lim_{a\to\infty}
    \sum_{b\in\mathcal B_a}
   (-1)^{\lfloor b/2\rfloor-\lfloor x_{a,b}\rfloor} F_a(x_{a,b}).
\end{align*}
Both limits exist. Indeed $F_{a+1}-F_a$ is divisible by $p^{a+1}$.
Under subdivision of one interval into $p$ consecutive intervals,
the sums of the signs on the children equal the sign on the parent.
For the first sign this is the alternating sum of an odd number
of terms. For the second it follows from
\[
 \sum_{i=0}^{p-1}(-1)^{\lfloor(pb+i)/2\rfloor}
                 =(-1)^{\lfloor b/2\rfloor}.
\]
For $b=2v$ the signs after extracting $(-1)^v$ run in pairs
$+,+,-,-,\ldots$ with sum one at either odd length. For $b=2v+1$
reflection of the $p$ indices gives the same sum, since
$\lfloor(2p-1-i)/2\rfloor=p-1-\lfloor i/2\rfloor$.
The factor involving $\lfloor x_{a,b}\rfloor$ is constant throughout
the parent.

\begin{theorem}\label{th:limitfactor}
Both grouped series $\mathcal R$ and, when used, $\mathcal D$
converge in $\Z_p$. Put
\[
 \mathcal A=
 \begin{cases}
 m^2\mathcal D,& A=2,\ p=2,\\
 m^2\mathcal D-m^3(6+3B+3C/2)\mathcal V,& A=2,\ p>2,\\
 3m^3\mathcal U/4,& A=3,\ p>2,\\
 0,& A\ge4\ \text{or}\ (A=3,\ p=2).
 \end{cases}
\]
For every prime one has
\begin{equation}\label{eq:factorfinal}
 \boxed{\quad Z_\infty(m)=\kappa_p\,(\mathcal A-\mathcal R).\quad}
\end{equation}
The second factor is integral. For odd $p$ the first is
$p^2L_p(3,\omega^{-2})$.
\end{theorem}

\begin{proof}
\emph{Step 1. Passing from divisible indices to $\mathcal R$.}
Fix $h\ge2$. For a fixed $y$ set $k=p^r y$. For sufficiently
large $r$ it is divisible by $p$. Substituting the three cubic
products in \eqref{eq:jaclimit} into \eqref{eq:ratioLim} gives
\begin{align*}
 p^{2-3r}(J-1)&\longrightarrow
 -\kappa_p\big(Amy(m-y)+Bmy(m+y)+2Cmy(2y-m)\big)\\
 &=-\kappa_p P_m(y).
\end{align*}
For a denominator $p^d$, use the comparison at precision $h+2d$
before passing to the limit. This absorbs the possible loss from
the two factors of $y$. Multiplication by the smaller summand gives
the desired term. To interchange summation and the limit, Steps 4
and 5 in the proof of Theorem~\ref{th:primeLimit} discard the
whole range $d\ge3h+3$ modulo $p^h$. For $A=2$ we also need
convergence before multiplication by $\kappa_p$. At $y=u/p^d$
with $p\nmid u$ the product $P_m(y) W_\infty(m,y)$ reduces modulo
$p^h$, when $d\ge3h+3$, to
\[
 m^3(-2+B+4C) F_h(u/p^d).
\]
Indeed $W_\infty=(m/y)^2\lim_jF_j(y)$ by \eqref{eq:decomplim},
and the term involving $m/y$ vanishes at that precision. The
unit count per coarse interval from Step 4 is a multiple of
$p^h$, proving convergence independently of the value of $L$.

\smallskip\noindent\emph{Step 2. Unit indices for $A\ge3$.}
Only $A=3$ with $p$ odd survives Step 2 of the same proof.
Fix a coarse interval indexed by $b$ at scale $a=h$. On it replace
$F_r$ by $F_h$ modulo $p^h$. The two halves of a complete block of
length $p^{r-h}$ give equal alternating inverse cube sums modulo
$p^h$ by reflection. Its translated full sum differs from the
initial block, modulo $p^h$, only by the factor
$(-1)^{\lfloor b/2\rfloor}$. Consequently the limiting half sum is
$(-1)^{\lfloor b/2\rfloor}3L/(8p)$ at this precision by
\eqref{eq:twoH}. The extracted multiplier is
$p^2m^3(-1)^{\lfloor x_{h,b}\rfloor}$. Summing and then letting $h$
increase gives $\kappa_p\,3m^3\mathcal U/4$.

\smallskip\noindent\emph{Step 3. The series $\mathcal D$ for $A=2$.}
At any fixed scale $a$ the normalized contribution tends to
$\kappa_p m^2\sum_{b\in\mathcal B_a}w_b C_a(x_{a,b})$ by
Lemma~\ref{lem:threeL}. We show the coefficient sums themselves
tend to zero. For $a\ge3h+3$, linearization on the open intervals
gives, modulo $p^h$,
\[
 C_a(x_{a,b})\equiv m F_h(x_{a,b})
   \big((B-2)H(\lfloor b/2\rfloor)+C H(b)\big).
\]
Here $H$ is the reciprocal sum on units from the preceding
section. The equality follows by taking the floors of
$p^a x_{a,b}$ and $2p^a x_{a,b}$ and deleting the shift $p^am$.
The parent interval has $p^{a-h}$ children. Apart from the
constant $mF_h$ the summand, including $w_b$, has period $2p^h$
modulo $p^h$. At two the number of full periods per parent is
$2^{a-2h-1}$. At an odd prime take two adjacent parents beginning
at an even index. The union contains $p^{a-2h}$ full periods.
The weight is invariant under $b\mapsto-1-b$ modulo $2p^h$,
since $H(-1-j)=H(j)$ modulo $p^h$ at integers, and both factors
in $(-1)^b(2\lfloor b/2\rfloor+1)$ change sign.
Hence the two halves have equal sums before restoring the parent
factor. Each sum vanishes modulo $p^h$. As in the proof of
Theorem~\ref{th:primeLimit}, one can use the periodic weight on
the missing half if only one parent belongs to $I$.
This proves convergence with the displayed grouping.

\smallskip\noindent\emph{Step 4. A moving endpoint at odd primes.}
For $A=2$, Step 1 of the preceding theorem on convergence shows
that, modulo $p^h$, the large scales $a\ge3h+3$ vanish, except
possibly $a=r$ for odd $p$. The sum at this last scale is
\[
 p^2m^3\sum_k^* k^{-2} F_h(k/p^r)G_0(k)\pmod{p^h},
 \qquad G_0(k)=-2H_<(k)+BH(k)+C H(2k).
\]
At a unit $k$, reflection gives
$H(-k)=H(k-1)$ and $H_<(-k)=H(k)$ modulo $p^h$,
using the periodic extension. In particular
\[
 G_0(k)-G_0(-k)
 \equiv\frac{2+B+C/2}{k}\pmod{p^h}.
\]
Before multiplication by $F_h$, a pair of adjacent half-blocks
has zero total modulo $p^h$ by periodicity, as the length
$p^{r-h}$ is divisible by $p^{2h}$. Subtracting the reflected
second half from the first therefore gives twice the first.
The remaining first-half inverse cube sum tends to $-3L/p$ by
\eqref{eq:twoH}. It is independent of translation by a multiple of
$p^{r-h}$ at this precision. The two halves have opposite signs.
Their total contribution after restoring the factors and summing
over the coarse intervals is thus congruent to
\[
 \frac{p^2m^3}{2}(2+B+C/2)(-3L/p)
       \sum_{b\in\mathcal B_h}(-1)^b F_h(x_{h,b})
 \equiv -\kappa_p m^3(6+3B+3C/2)\mathcal V\pmod{p^h}.
\]
This accounts for the strict endpoint. The four steps give
\eqref{eq:factorfinal} at every precision.
\end{proof}

\subsection{Nonvanishing tests and an exact exceptional-prime criterion}

\begin{corollary}\label{cor:KLgeneral}
At a fixed odd prime, $Z_\infty(m)$ vanishes for every
$A\ge2,B,C\ge0,m\ge1$ if and only if $L_p(3,\omega^{-2})=0$.
In fact the single triple $(2,0,0)$ at $m=1$ suffices to test
this identity. For that triple every positive multiplier gives
the same vanishing test.
\end{corollary}
\begin{proof}
One direction is Theorem~\ref{th:limitfactor}. For the other use
the coefficient of $X^n$ in $(1+X)^n(1+X)^n$ to obtain
$S(n;2,0,0)=\binom{2n}n$. Put
$B_\infty(m)=\lim_j\binom{2p^jm}{p^jm}$.
Consecutive terms have unit ratios tending to one by
\eqref{eq:jaclimit}. Therefore $v_p(B_\infty(m))=v_p\binom{2m}m$.
With $H=2p^rm$ and $K=N=p^rm$, that same formula gives
\[
 Z_\infty(m)=-2\kappa_p m^3 B_\infty(m).
\]
Neither $m$ nor $B_\infty(m)$ vanishes in $\mathbb Q_p$.
\end{proof}

For $A\ge4$ a second useful test follows by dropping all nonintegral
$y$ modulo $p$ in $\mathcal R$. Each binomial quotient is one modulo $p$, since after removing the multiples of $p$ each remaining factor is one modulo $p$. We obtain
\[
 \mathcal A-\mathcal R\equiv
 -\sum_{q=0}^m P_m(q)W(m,q)\pmod p.
\]
At $m=1$ this is $-2(B+C)2^{B+C}$, since $P_1(0)=0$.
At odd primes with $p\nmid (B+C)$ the second factor is a unit.
Consequently this entire subfamily has exactly the valuation of
$\kappa_p$, whenever that number is nonzero. These statements
reduce a vanishing problem to an arithmetic value and a second
explicit factor. They do not assert nonvanishing of all the
$p$-adic $L$-values, or a motivic interpretation of either factor.

We can keep more than the first digit in two directions.
For $A\ge4,m=1$ the entire integral-denominator contribution
is $2(B+C)B_\infty(1)^{B+C}$. All larger denominators cost
at least $A-2$ digits. Thus for odd $p$ and
$v_p(B+C)<A-2$, the valuation of the second factor is exactly
$v_p(B+C)$. If $B=C=0$ this first contribution is zero. Assume
$A\ge4$ is even and $p$ is odd. For $y=u/p$, $1\le u<p$, we have
\[
 P_1(y)=A u(p-u)/p^2,\qquad
 p^{-A} W_\infty(1,y)\equiv u^{-A}\pmod p .
\]
Indeed $p^{-1}\binom pu=u^{-1}\binom{p-1}{u-1}$
reduces to $(-1)^{u-1}/u$ and subsequent ratios are units
congruent to one. Terms with $d\ge2$ have valuation at least
$2(A-2)$. It follows that
\[
 p^{2-A}(\mathcal A-\mathcal R)
 \equiv A\sum_{u=1}^{p-1}u^{2-A}\pmod p.
\]
If $p-1\mid A-2$ and $p\nmid A$, this is $-A$ modulo $p$,
so the valuation is precisely $A-2$.
\subsection{A finite test for the common arithmetic factor}

We give a way to compute the first digits of $\kappa_p$ without
summing a full interval of length $p^t$. Put
$H_j=\sum_{u=1}^{p-1}u^{-j}$. For every prime,
\begin{equation}\label{eq:shortL}
 L=\sum_{\nu\ge0}(-1)^\nu(\nu+1)p^\nu B_\nu H_{\nu+2}.
\end{equation}
To see this, split $j=u+pb$ in $L_t$, with $1\le u<p$ and
$0\le b<p^{t-1}$. The binomial series gives
\[
 (u+pb)^{-2}=\sum_{\nu\ge0}(-1)^\nu(\nu+1)p^\nu
                       b^\nu u^{-2-\nu}.
\]
For fixed $\nu$, the average
$p^{-a}\sum_{b=0}^{p^a-1}b^\nu$ tends to $B_\nu$ by the power
sum calculation, with $0^0=1$. All these averages have valuation
at least $-1$ by the block induction from
Section~\ref{sec:limitAll}, applied to the full block of
nonnegative integers without omitting multiples of $p$.
Thus the terms indexed by $\nu$ have valuation at least $\nu-1$
uniformly in $t$, justifying the interchange. To compute $L$
modulo $p^h$ it suffices to keep $0\le\nu\le h$.

For $p\ge5$, $H_2$ and $H_3$ vanish modulo $p$ because their
exponents are not multiples of $p-1$. Using $B_1=-1/2$,
$B_2=1/6$ and $B_3=0$ gives
\[
 L\equiv H_2+pH_3+\tfrac12p^2H_4\pmod{p^3}.
\]
For $p\ge7$, $H_4\equiv0\bmod p$. Pairing $u$ with $p-u$
yields $2H_3\equiv-3pH_4\bmod p^2$. Consequently
\[
 L\equiv H_2\pmod{p^2}\quad(p\ge5),\qquad
 L\equiv H_2\pmod{p^3}\quad(p\ge7).
\]
By the paired product in Lemma~\ref{lem:jacS}, now with
$H=2p,K=p$ at an odd prime $p\ge5$, we also have
\[
 \binom{2p-1}{p-1}
 =J_p(2p,p)
 \equiv1-p^2H_2\pmod{p^4}.
\]
Indeed the products of two errors have order at least four and
the additional term $p^3H_3$ vanishes modulo $p^4$.
Thus $v_p(\kappa_p)=2$ for every non-Wolstenholme prime $p\ge5$.
Here a Wolstenholme prime means one at which the binomial in
this display is one modulo $p^4$.

For the two classical examples in \cite{WolstEntry} we obtain
\[
\begin{array}{r|r|r}
 p&H_2\bmod p^3 &(H_2/p^2)\bmod p\\ \hline
 16843 &3835443494480&13520\\
 2124679&2258507276080677505&500305
\end{array}
\]
The finite calculation starts at $s=0$. For $u=1,\ldots,p-1$
find $v$ by extended Euclidean division so that $uv\equiv1$
modulo $p^3$, and replace $s$ by the least residue of $s+v^2$.
Both last entries are nonzero, so $v_p(\kappa_p)=3$ at these
two primes. At two, $L\equiv L_2=(1+1/9)/2\equiv1\bmod2$.
At three, $L\equiv L_2\equiv2\bmod3$ since inversion permutes
the six units modulo nine and their squares sum to $159$.
In particular $v_2(\kappa_2)=0$ and $v_3(\kappa_3)=1$.

\begin{corollary}\label{cor:wolst}
For $p\ge5$ the following are equivalent.
\begin{enumerate}
\item $p$ is a Wolstenholme prime.
\item For every $A\ge2$, $B,C\ge0$, $m\ge1$ and $r\ge1$ one has
$p^{3r+1}\mid D_r(m)$.
\item At any single prescribed height $r\ge1$ one has
$p^{3r+1}\mid D_r(1)$ for the triple $(2,0,0)$.
\end{enumerate}
\end{corollary}
\begin{proof}
The first condition is equivalent to $p^3\mid\kappa_p$.
Theorem~\ref{th:aeall} below gives the second condition directly,
since its coefficient $Q_m$ has denominator dividing four. The
second condition implies the third. Conversely,
$\sum_k\binom nk^2=\binom{2n}n$ by extracting the coefficient
of $x^n$ in $(1+x)^n(1+x)^n$. For this triple, $m=1$ gives
$Q_1=-4$ by \eqref{eq:aeQ}. At the specified height
\[
 D_r(1)\equiv -4p^{3r-2}\kappa_p\pmod{p^{3r+1}}.
\]
Since four is a unit, the third condition gives the first.
The direct proof in Section~\ref{sec:ae} uses the calculation of
$\kappa_p$ above and does not rely on this corollary.
\end{proof}

The stabilization estimate alone gives the uniform threshold
$6\cdot3+8=26$ at this precision. The first-height endpoint
calculation in Theorem~\ref{th:aeall} removes that delay.
For $A\ge4$, $m=1$ and $p\nmid B+C$, the valuation is exactly
$3r$ at every non-Wolstenholme prime $p\ge5$ and every $r\ge1$.
At the two primes in the table it is exactly $3r+1$ from $r=2$
by Theorem~\ref{th:fmrate} and the unit computation after
Corollary~\ref{cor:KLgeneral}.

\subsection{A sharp binary valuation for generalized Franel numbers}

The limiting argument does not generally give the first height
where an exact valuation applies. We illustrate the additional
information available from a single dominant summand. Set
$F_A(n)=\sum_{k=0}^n\binom nk^A$ and
$D_r=F_A(2^r)-F_A(2^{r-1})$ in this subsection.

\begin{theorem}\label{th:binaryFranel}
For $A\ge2$ one has $v_2(D_1)=A$. For $r\ge2$ the exact answer is
\[
 v_2(D_r)=
 \begin{cases}
 3r & A=2,\\
 A+1 & r=2,\ A\ge3 \text{ odd},\\
 9 & r=3,\ A=3,\\
 3r-4+A+v_2(A)&\text{otherwise}.
 \end{cases}
\]
\end{theorem}
\begin{proof}
At the first height the difference is $2^A$. When $A=2$,
Vandermonde's identity gives the central binomial coefficient.
If $s=v_2(K)=v_2(N)\ge2$ and $H=K+N$, then
\[
 v_2(J_2(H,K)-1)=v_2(HKN)-2.
\]
In fact the paired sum in Lemma~\ref{lem:jacS} satisfies
$2P\equiv-K/2\bmod 2^s$, so its valuation is exactly $s-2$.
The higher product terms cannot affect that digit.
Taking $K=N=2^r$ gives $3r-1$ for the quotient, and the
smaller central binomial coefficient has valuation one. This
proves the first line.

For $A\ge3$, put $n=2^r$. The endpoints cancel. For $0<k<n$,
\[
 v_2\binom nk=r-v_2(k)
\]
because $\binom{n-1}{k-1}$ is odd. At height two the middle
contribution is $2^A(3^A-1)$ and the two odd terms sum to
$2^{2A+1}$. If $A$ is odd the first has valuation $A+1$.
If $A$ is even, $v_2(3^A-1)=2+v_2(A)$ by successive squaring,
starting at $3^2-1=8$. Both valuations are strictly below $2A+1$.

Let $r\ge3$. The middle term $k=n/2$ contributes
\[
 \binom{n/2}{n/4}^A\big(J_2(n,n/2)^A-1\big).
\]
The inner quotient is one modulo four and its first correction
has valuation $3r-4$ by the equality above. An odd exponent
preserves the valuation of the correction and each squaring
raises it by one, since $1+x$ has valuation one for
$x\equiv1\bmod4$. The total valuation is
$V=3r-4+A+v_2(A)$.

For any other even index write $s=v_2(k)$, $d=r-s\ge2$.
If $s\ge2$, then the smaller binomial has valuation $d$ and
the quotient is one modulo $2^{r+2s-2}$. The contribution has
valuation at least
\[
 Ad+r+2s-2+v_2(A)=V+(A-2)(d-1)>V .
\]
If $s=1$, the quotient is $-1$ modulo $2^r$ by
Lemma~\ref{lem:jacS}. For even $A$ apply the same argument to
the negative of the quotient. For odd $A$, the valuation is
exactly $A(r-1)+1$, exceeding $V$ by
$(A-3)(r-2)-1$. This is positive for odd $A\ge5$.
For $A=3$ these terms have valuation $V-1$, but there are
$2^{r-3}$ equal pairs under $k\mapsto n-k$. Each pair has
valuation $V$, and their sum vanishes modulo $2^{V+1}$ if
$r\ge4$. For the remaining case direct summation gives
$F_3(8)-F_3(4)=738816=2^9\cdot1443$.

Finally the odd indices have individual valuation $Ar$ and
pair equally. Their sum has valuation at least $Ar+1>V$,
since the excess is $(A-3)(r-1)+2-v_2(A)>0$ for $A\ge3$,
$r\ge3$. This exhausts the terms.
\end{proof}

\section{How frequently can the limiting obstruction survive?}
\label{sec:limdensity}

We give a second reduction of the vanishing question. It concerns
variation in the multiplier, at a fixed prime. The method works
directly with integral block weights. It also applies when the
factor in Section~\ref{sec:arithlimit} has unknown valuation.

For fixed $h\ge2$ use
\[
 R=6h+8,\quad K=3R-2+h,\quad l=K-R=13h+14.
\]
Write $g$ for the number of digits $0\le j<p$ with $p\nmid S(j)$.
Such a digit will be called a unit digit. In particular $g\ge1$
because $S(0)=1$. Set $Z_\infty(0)=0$ and
\[
 N_h(t)=\#\{0\le m<p^t: Z_\infty(m)\not\equiv0\bmod p^h\}.
\]

\begin{theorem}\label{th:limdensity}
Either the residue is identically zero, which is decided by
$0<m<p^l$, or the following assertions hold.
\begin{enumerate}
\item If $g<p$, for $t\ge l+h-1$ we have
\[
 g^{t-l-h+1}\le N_h(t)\le
 p^l\sum_{j=0}^{\min(t-l,\,2h-2)}
 \binom{t-l}{j}(p-g)^j g^{t-l-j}.
\]
Thus $\lim_{t\to\infty} N_h(t)^{1/t}=g$ and the surviving
multipliers have natural density zero.
\item If $g=p$, the value of $Z_\infty(m)/S(m)$ modulo $p^h$
depends only on $m\bmod p^{l+h-1}$. In particular the
multipliers with $Z_\infty(m)\not\equiv0\bmod p^h$ form a
nonempty union of residue classes. Their density is positive
and is computed from one period.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1. Normalize the first block.}
By Theorem~\ref{th:primeLimit}, $p^{3R-2}$ divides $D_R(m)$ for
all $m$. Apply the prefix argument in Theorem~\ref{th:limitUniform}
to show that each $c_{p^R u}$ with $1\le u<p^l$ is also divisible
by $p^{3R-2}$. Indeed for $m=u$ the last contributing term is
this weight and the earlier weights are divisible by induction.
Put $a_u=c_{p^R u}/p^{3R-2}$. Dividing the expansion at precision
$K$ gives
\begin{equation}\label{eq:normprefix}
 Z_\infty(m)\equiv
 \sum_{i=1}^l\ind_{\{u_i\ge p^{i-1}\}}
 a_{u_i} S(\lfloor m/p^i\rfloor)\pmod{p^h},
 \qquad u_i=m\bmod p^i .
\end{equation}
We omit zero-indicator terms. The same triangular induction proves
that vanishing for $m<p^l$ is equivalent to vanishing everywhere.
Suppose that $m_0<p^l$ is a witness to nonvanishing.

\smallskip\noindent\emph{Step 2. A bound using the number of nonunit digits.}
A singleton nonunit digit contributes valuation at least one in
(6.2)\,\cite{P05}. A longer block of length $b$ containing $z$ nonunit
digits contributes valuation at least $b-1\ge z/2$.
Summing the costs over a partition and then using the ultrametric
inequality proves
\[
 v_p(S(n))\ge \lceil z(n)/2\rceil ,
\]
where $z(n)$ counts the nonunit digits of $n$.
Every suffix in \eqref{eq:normprefix} contains the digits above
the first $l$ positions. If at least $2h-1$ of these digits are
nonunits, every summand vanishes. Choosing their positions and
values proves the upper bound. For $g<p$ this is
$O_{p,h}(t^{2h-2}g^t)$. For arbitrary $X$ with
$p^{t-1}\le X<p^t$ the proportion up to $X$ is bounded above by
$N_h(t)/p^{t-1}$, which tends to zero.

\smallskip\noindent\emph{Step 3. Propagate a nonzero example.}
If $0\le x<p^b$ and $y\ge0$, the gap of $h-1$ zero digits gives
\[
 S(x+p^{b+h-1}y)\equiv S(x)\,S(p^{h-1}y)\pmod{p^h}.
\]
For $b=0$ this follows from $S(0)=1$. Otherwise cut immediately
after the first $b$ digits. Any block crossing the cut must
either end with a zero digit, in which case its weight is zero,
or have length at least $h+1$, in which case its weight is
divisible by $p^h$. The remaining terms give the stated product.
Use $m=m_0+p^{l+h-1}y$ in \eqref{eq:normprefix}. The lower
prefixes are unchanged. In the $i$th suffix take $b=l-i$,
$x=\lfloor m_0/p^i\rfloor$. Hence
\[
 Z_\infty(m)\equiv Z_\infty(m_0)\, S(p^{h-1}y)\pmod{p^h}.
\]
If all digits of $y$ are unit digits then the last factor is a
unit by Lucas' congruence. This gives the lower bound, also when
$g=1$. Taking $t$th roots of the two bounds proves the claimed
limit.

\smallskip\noindent\emph{Step 4. The all-unit case.}
All $S(n)$ are units by Lucas' congruence. Define
$Q(n)=S(n)/S(\lfloor n/p\rfloor)$, with $Q(0)=1$.
We show by induction on $h$ that $Q(n)\bmod p^h$ depends only
on the first $h$ digits of $n$. At height one this is Lucas'
congruence. For the inductive step expand $S(n)$ by its first
block, padding the word at the upper end by zero digits if needed.
With $v_i$ the word of the first $i$ digits, we find
\[
 Q(n)\equiv c(v_1)+\sum_{i=2}^h c(v_i)
 \prod_{j=1}^{i-1} Q(\lfloor n/p^j\rfloor)^{-1}
 \pmod{p^h}.
\]
Indeed terms of length greater than $h$ disappear and the
successive ratios telescope. At length $i\ge2$, $c(v_i)$ has
valuation at least $i-1$, so each ratio is needed only modulo
$p^{h-i+1}$. The largest number of digits used is
$(i-1)+(h-i+1)=h$. This completes the induction.
Divide \eqref{eq:normprefix} by $S(m)$. The $i$th ratio becomes
\[
 \frac{S(\lfloor m/p^i\rfloor)}{S(m)}
   =\prod_{j=0}^{i-1}Q(\lfloor m/p^j\rfloor)^{-1}.
\]
It requires at most $i-1+h\le l+h-1$ digits, proving periodicity
of the normalized quotient. Since $S(m)$ is a unit, the same
period suffices for the vanishing test. The witness $m_0$ ensures
positive density.
\end{proof}

For clarity, the density-zero conclusion in the first alternative
holds at each \emph{fixed} precision. It does not imply that the
set of exact zeros of the $p$-adic limit has density one.
For example $S(n;2,0,0)=\binom{2n}n$ has nonunit digits at
every prime, but the formula following Corollary~\ref{cor:KLgeneral}
shows that at $p=2$ the limiting difference is nonzero at every
positive multiplier. Thus arbitrarily high divisibility in density
and exact vanishing at a fixed multiplier are distinct questions.

\subsection{An exact polynomial for every fixed precision}
\label{subsec:exactdensity}

A second statistic of the underlying sequence determines the
polynomial correction to the exponential growth rate in
Theorem~\ref{th:limdensity}. Define
\[
 S_\infty(n)=\lim_{j\to\infty}S(p^jn),\qquad
 \delta=\min_{\substack{n\ge1\\ n\text{ has a nonunit digit}}}
                v_p(S_\infty(n)),\qquad
 e=\min_{m\ge0}v_p(Z_\infty(m)).
\]
An empty minimum is $+\infty$. The first limit exists already
by (6.1)\,\cite{P05} and (6.2)\,\cite{P05}. Indeed in
$S(p^j n)-S(p^{j-1}n)$ the first singleton zero cancels,
and all surviving first blocks have length at least $j+1$.
Consequently
\begin{equation}\label{eq:background-approx}
 S_\infty(n)\equiv S(p^j n)\pmod{p^{j+1}}\qquad(j\ge0).
\end{equation}
Lucas factorization gives $\delta\ge1$.

\begin{theorem}\label{th:survivalpolynomial}
Fix $h\ge2$. If $e\ge h$ then $N_h(t)=0$ for every $t$.
Otherwise set $H=h-e$ and
\[
 q=\left\lfloor\frac{H-1}{\delta}\right\rfloor,
\]
where $q=0$ for $\delta=+\infty$. There is a polynomial
$P_h(X)\in\mathbb Q[X]$ of degree exactly $q$, with positive
leading coefficient, such that
\begin{equation}\label{eq:exactcount}
 N_h(t)=g^tP_h(t)\qquad (t\ge l+4H^2-2).
\end{equation}
In particular $\sum_{t\ge0}N_h(t)X^t$ is rational with reduced
denominator $(1-gX)^{q+1}$. The polynomial and the truncated
quantities $\min(e,h)$ and $\min(\delta,H)$ are effectively
computable when $e<h$.

More generally the counting argument uses only the block axioms
of Lemma~6.1\,\cite{P05} with $S(0)=1$, and an expansion of the
observable of the form \eqref{eq:normprefix} with some fixed
length $l\ge1$ at the precision considered.
\end{theorem}

\begin{proof}
\emph{Step 1. Transfer through a word.}
Work in $\mathcal O_H=\Z/p^H\Z$. Words are read from the least
significant digit upwards. For every nonempty word $u$ of length
at most $H$ put $\gamma(u)=p^{1-\ell(u)}c(u)$, an integer by
(6.1)\,\cite{P05}. Index rows and columns by these words and by the
empty word $\varnothing$. Let $E_u$ denote the coordinate row,
and let $v$ be the column with entries $v_\varnothing=1$ and
$v_u=\gamma(u)$ for $u\ne\varnothing$. For a digit $d$ define
\[
 E_\varnothing M_d=E_{(d)},\qquad
 E_u M_d=\gamma(u)E_{(d)}+
 \begin{cases}
 p E_{u(d)},&\ell(u)<H,\\
 0,&\ell(u)=H
 \end{cases}
 \quad(u\ne\varnothing).
\]
Write $M_w$ for the ordered product of these matrices along $w$,
with the empty product equal to the identity. Then
\begin{equation}\label{eq:weighted-transfer}
 S([w])=E_\varnothing M_w v\quad\text{in }\mathcal O_H .
\end{equation}
Indeed the first digit starts a block. Each extension costs a
factor $p$, and closing the block at $u$ costs $\gamma(u)$,
either on the next transition or at the terminal vector. The
total weight of that block is $p^{\ell(u)-1}\gamma(u)=c(u)$.
This gives exactly (6.2)\,\cite{P05} with blocks longer than $H$
omitted, which is allowed by (6.1)\,\cite{P05}. In particular
$M_0v=v$, since $c(u(0))=0$ for nonempty $u$ and $c((0))=1$.

Modulo $p$ one has $M_d=v E_{(d)}$. Every minor of order two
is thus divisible by $p$. The Cauchy--Binet formula for minors
of a product gives divisibility by $p^{\ell(w)}$ for every
minor of order two of $M_w$. For $\ell(w)\ge H$ all these
minors vanish in $\mathcal O_H$. If every digit of $w$ is a
unit digit, $T_w=E_\varnothing M_wv=S([w])$ is a unit. The
minor identities, multiplied by the entries of $v$ and summed,
give
\[
 M_w=a_w b_w,\qquad a_w=M_wv/T_w,\qquad b_w=E_\varnothing M_w .
\]
Here $E_\varnothing a_w=1$, $b_wv=T_w$ and $a_w\equiv v\bmod p$.
For the last assertion apply the successive rank-one reductions
$M_d\equiv vE_{(d)}$ to $v$ and use $E_{(d)}v=S(d)$.

\smallskip\noindent\emph{Step 2. The cost between two long runs.}
Let $L,R$ be words of $H$ unit digits each. For any intervening
word $V$, multiplication of the two rank-one expressions gives
\begin{equation}\label{eq:two-buffers}
 M_{LVR}=a_L\frac{S([LVR])}{S([R])} b_R .
\end{equation}
Indeed its middle scalar is $b_LM_Va_R$, which is identified
by multiplying on the left by $E_\varnothing$ and on the right
by $v$. If $V$ uses only unit digits then $M_{LVR}$ differs
from $M_{LR}$ by a unit scalar. If $V$ contains a nonunit
digit, \eqref{eq:two-buffers} gives
\[
 S(p^H[LVR])=(E_\varnothing M_0^H a_L)S([LVR])
      \quad\text{in }\mathcal O_H .
\]
The parenthesized factor is a unit since $a_L\equiv v\bmod p$
and $M_0v=v$. By \eqref{eq:background-approx}, all entries of
$M_{LVR}$ are therefore divisible by $p^{\min(\delta,H)}$.

\smallskip\noindent\emph{Step 3. The initial digits and the counting formula.}
The triangular argument after \eqref{eq:normprefix} works at
every precision up to $h$. It shows that $\min(e,h)$ is detected
on $0\le m<p^l$ and all the $a_u$ there are divisible by $p^e$
when $e<h$. Divide \eqref{eq:normprefix} by $p^e$.
For a word $w$ of the first $l$ digits, write $w_{>i}$ for the
part remaining after the first $i$ digits. There is a row
\[
 B_w=\sum_{i=1}^l
  \ind_{\{u_i\ge p^{i-1}\}}\,(a_{u_i}/p^e)
                 E_\varnothing M_{w_{>i}},\qquad u_i=[w]\bmod p^i,
\]
where terms with vanishing indicator are omitted. For every
word $x$, including words padded with zeros,
\begin{equation}\label{eq:observer}
 p^{-e}Z_\infty([wx])=B_w M_x v\quad\text{in }\mathcal O_H .
\end{equation}

A surviving $x$ contains at most $2H-2$ nonunit digits by the
partition bound in Step~2 of Theorem~\ref{th:limdensity}, applied
to each of the suffixes in \eqref{eq:normprefix}. Call a maximal
run of unit digits in $x$ long if its length is at least $2H$.
For each such run keep its first and last $H$ digits and erase
the interior. By \eqref{eq:two-buffers} this changes the value
in \eqref{eq:observer} only by a unit. The resulting word $x'$
has length $k$ at most
\[
 K_0=(2H-2)+2H(2H-1)=4H^2-2.
\]
If there are $d\ge1$ long runs, the last $H$ digits of one and
the first $H$ of the next, together with the intervening digits,
form $d-1$ disjoint subwords of the second kind in Step~2.
Hence survival forces $(d-1)\min(\delta,H)\le H-1$ and
$d\le q+1$.

For $t\ge l+K_0$ there must be at least one long run, since with
none the bound for the length would be
$(2H-2)+(2H-1)^2<K_0$. Enumerate surviving pairs $(w,x')$
with $\ell(w)=l$, $\ell(x')=k\le K_0$, and every run in $x'$
of length at most $2H$. Let $d$ count its runs of length $2H$
and retain only $d\ge1$. To restore the original length, distribute
$t-l-k$ additional digits among the $d$ interiors, with $g$
choices at every added position. This recovers each surviving
word once, since compression is unique. Thus
\begin{equation}\label{eq:count-polynomial}
 P_h(t)=\sum_{(w,x')}g^{-l-k}
               \binom{t-l-k+d-1}{d-1}.
\end{equation}
Every summand has positive leading coefficient.
The same finite compression finds $\min(\delta,H)$. Indeed
$S_\infty(n)$ modulo $p^H$ is obtained from the word
$0^H w_n0^H$. If its value is nonzero and $w_n$ contains a
nonunit digit, the partition bound and compression apply to the
entire word, retaining at least $H$ initial zeros and at least
one nonunit digit. Removing the first $H$ zeros gives another
witness of the same truncated valuation by
\eqref{eq:background-approx}.

\smallskip\noindent\emph{Step 4. Attaining the degree.}
For $L=0^H$, the factorization of Step~1 gives $M_L=v b_L$
and $b_Lv=1$. Therefore \eqref{eq:observer} splits across every
gap of $H$ zeros after the initial $l$ positions. More explicitly,
if $\ell(w_0)\ge l$, then
\begin{equation}\label{eq:exact-gap}
 Z_\infty([w_0 L w_1 L\cdots L w_j])
 \equiv Z_\infty([w_0])\prod_{i=1}^j S_\infty([w_i])
                          \pmod{p^h}.
\end{equation}
This follows because $b_LM_{w_i}v=S(p^H[w_i])$ modulo $p^H$,
and multiplying back by $p^e$ raises the precision to $h$.

Choose a length-$l$ word $w_0$ realizing the minimum $e$.
If $q=0$ append $2H$ zeros. Otherwise choose a word $w_*$ with
a nonunit digit and $v_p(S_\infty([w_*]))=\delta$. Append $2H$
zeros, then $q$ copies of $w_*0^{2H}$. By \eqref{eq:exact-gap}
the result has valuation $e+q\delta<h$. Its suffix contains at
least $q+1$ long runs. The upper bound makes this an equality.
Thus \eqref{eq:count-polynomial} has degree exactly $q$.
Finally a polynomial of degree $q$ in $t$ times $g^t$ has
generating series with a pole of order $q+1$ at $1/g$, as
follows by iterating $X\,d/dX$ on $(1-gX)^{-1}$. A finite
number of initial coefficients does not change this pole.
\end{proof}

\subsection{All precisions at level seven in base two}
\label{subsec:exactsevendensity}

\begin{corollary}\label{cor:sevenallh}
For $S=s_7$ at $p=2$ let $h=2+3q+\epsilon$ with $q\ge0$ and
$0\le\epsilon\le2$. Then $N_h(t)$ agrees, for
$t\ge l+4(h-1)^2-2$, with a polynomial of degree $q$.
Its leading coefficient is
\[
 \frac{1}{q!}
 \begin{cases}
 1,&\epsilon=0,\\
 1+2q,&\epsilon=1,\\
 2q^2+3q+2,&\epsilon=2.
 \end{cases}
\]
\end{corollary}
\begin{proof}
Here $g=1$ since $s_7(0)=1$ and $s_7(1)=4$.
By \eqref{eq:ossone}, for all $m\ge0$,
\[
 Z_\infty(m)\equiv
 14\ind_{\{m=1\}}+8\ind_{\{m=3\}}\pmod{16}.
\]
Thus $e=1$. To determine $\delta$ and the leading coefficient,
we need the first three possible valuations of $S_\infty$ on
odd arguments. We supply the finite arithmetic explicitly.

Use (6.6)\,\cite{P05} through $63$ with $s_7$ in place of $T$.
For clarity, one can start with $s_7(0)=1$ and use
\[
 s_7(n)=\sum_{k=\lceil n/2\rceil}^n
            \binom nk^2\binom{n+k}k\binom{2k}n .
\]
For $1\le n<64$, let $b$ be its binary length and compute in
ascending order
\[
 c_n=s_7(n)-\ind_{\{2\mid n\}}s_7(n/2)
 -\sum_{i=1}^{b-1}\ind_{\{u_i\ge 2^{i-1}\}}\,
           c_{u_i}s_7(\lfloor n/2^i\rfloor),\qquad
 u_i=n\bmod 2^i .
\]
Here the first subtraction is omitted at odd $n$.
The full nonzero table modulo $64$ is
\[
 \begin{array}{c|rrrrrrrrr}
 n&1&2&3&4&5&6&7&13&14\\ \hline
 c_n&4&44&40&32&32&16&48&32&32
 \end{array}
 \qquad c_{15}=32.
\]
For example $c_2=48-4=44$ and
$c_3=760-4\cdot4\equiv40$. Larger indices $n\ge64$ vanish
at this precision by (6.1)\,\cite{P05}.

Let $u$ be odd. In the word for $2^6u$, all blocks before
the one containing the first one are singleton zeros. If the
latter block uses an odd prefix $a$ of $u$ and $j$ preceding
zeros, its weight is $c_{2^j a}$. Every choice with possibly
nonzero weight occurs since the six initial zeros suffice for
all block lengths up to six. Put $\beta_a=\sum_{j\ge0}c_{2^j a}$.
By the table,
\[
 \begin{array}{c|rrrrrr}
 a&1&3&5&7&13&15\\ \hline
 \beta_a\bmod64&16&56&32&16&32&32.
 \end{array}
\]
All other odd $a$ have zero weight. Thus
\[
 S_\infty(u)\equiv
 \sum_{i=1}^{4}\ind_{\{a_i\ge2^{i-1}\}}\,
       \beta_{a_i}s_7(\lfloor u/2^i\rfloor)\pmod{64},
 \qquad a_i=u\bmod2^i .
\]
This uses \eqref{eq:background-approx} at $j=6$. For a positive
suffix the last factor is divisible by four, and it is divisible
by eight except at the suffix $1$, by the argument in
Appendix~B\,\cite{P05}. Hence the only additional term beyond
$\beta_u$ comes from $a_i=3$ and suffix $1$, giving
$56\cdot4\equiv32$ at $u=7$. We have proved
\[
 \begin{array}{c|rrrrrr}
 u&1&3&5&7&13&15\\ \hline
 S_\infty(u)\bmod64&16&56&32&48&32&32.
 \end{array}
\]
The other odd arguments give zero modulo $64$. As
$S_\infty(2u)=S_\infty(u)$, the minimum on positive integers
is $\delta=3$. The degree assertion follows.

It remains to count the compressed pairs in
\eqref{eq:count-polynomial} with $d=q+1$. Every long run is a
string of zeros. Cut at those runs in the suffix, using
\eqref{eq:exact-gap} and $S_\infty(2u)=S_\infty(u)$. There
are $q$ nonempty intervening words, each starting and ending
in one. Each costs at least three, so the part after the last
run must be empty, since a further three would give
$1+3(q+1)\ge h$. The portion before the first run has cost at
most $1+\epsilon$. The first display of the proof forces this
portion to represent $1$, or additionally $3$ if $\epsilon=2$.
Either fits inside the first $l$ digits. Consequently the first
long run starts at the very beginning of the suffix.

Each intervening word must represent an odd argument of valuation
at most $3+\epsilon$ under $S_\infty$. Relative to the minimum
three, the table gives one choice with excess zero, two choices
with excess one, and three with excess two. For $q\ge1$ the
listed words have length at most four, smaller than $2H$,
so no additional long run can occur inside them. The low portion
has one choice of excess zero and one of excess two.
Thus the number of admissible compressed pairs is the sum through
degree $\epsilon$ of the coefficients of
\[
 (1+X^2)(1+2X+3X^2)^q.
\]
Through degrees zero, one and two the respective sums are
$1$, $1+2q$ and $2+5q+4\binom q2=2q^2+3q+2$. Since $g=1$,
each pair with $d=q+1$ contributes $1/q!$ to the leading
coefficient in \eqref{eq:count-polynomial}.
\end{proof}

\subsection{Precision growing with the number of digits}
\label{subsec:growing-precision}

The preceding counting formulas fix the precision before taking the
word length to infinity. We now let the precision increase linearly.
The crucial point is to use a single set of prefix weights at all
precisions.

\begin{theorem}\label{th:precision-slope}
Suppose $\beta=(p-g)/p>0$. Put
\[
 L_*=\begin{cases}13,& A=2,3,\\3,& A=4,\\2,& A\ge5.\end{cases}
\]
For every $0<c<\min\{1/L_*,\beta/(1+\beta)\}$ there is a
constant $\xi>0$ such that
\[
 p^{-t}\#\{0\le m<p^t:v_p(Z_\infty(m))<ct\}=O(e^{-\xi t}).
\]
The same conclusion holds for $Z_r$ uniformly in
$r\ge6\lceil ct\rceil+8$. In particular almost all positive
integers $m$ in natural density satisfy
$v_p(Z_\infty(m))\ge c\log_p m$.
\end{theorem}

\begin{proof}
Define $\alpha_m\in\Z_p$ inductively for positive $m$ by the
exact equality
\[
 Z_\infty(m)=\sum_{i=1}^{t}
   \ind_{\{u_i\ge p^{i-1}\}}\,\alpha_{u_i}S(\lfloor m/p^i\rfloor),
 \qquad u_i=m\bmod p^i,\qquad 0<m<p^t .
\]
At the base-$p$ length of $m$ the coefficient of
$\alpha_m$ is one and the shorter contributing prefixes are
strictly smaller. Padding does not change this formula.
Thus \eqref{eq:normprefix} and uniqueness by the same induction
modulo $p^h$ imply that $\alpha_u$ vanishes modulo $p^h$ for
all words of length greater than $13h+14$.

For $A\ge4$, the same argument applies at any height $R$ such
that $Z_R\equiv Z_\infty\bmod p^h$ for all multipliers.
Indeed the expansion at precision $3R-2+h$ has length
$2R-2+h$ after removing the initial zeros, and the triangular
division giving \eqref{eq:normprefix} is unchanged.
By Theorem~\ref{th:fmrate}, for $A=4$ take $R=h+2$, and for
$A\ge5$ take $R=\lceil(h+2)/2\rceil$. The normalized error has
valuation at least $R-2$ and $2R-2$, respectively, even at two.
The new lengths are at most $3h+2$ and $2h+1$. Hence in all cases
an $i$-digit positive integer $u$ satisfies
\[
 v_p(\alpha_u)\ge i/L_*-O(1)
\]
by taking $h=\lfloor(i-15)/L_*\rfloor$ when this is at least two.

For a digit word $x$ let $M(x)$ be the largest number of pairwise
nonadjacent nonunit positions. A block of length $b\ge2$
contains at most $\lceil b/2\rceil\le b-1$ chosen positions.
For singleton blocks the assertion follows directly from their
digit values. Thus (6.2)\,\cite{P05} gives
$v_p(S([x]))\ge M(x)$. The greedy choice of the first available
nonunit position followed by skipping its neighbor is optimal,
as one can move the first choice of any maximum set to that
position without decreasing the remaining choices.

In a uniform word of length $N$, digits are independent. With
$r_0=0$, the probability that position $j$ is chosen is
$r_j=\beta(1-r_{j-1})$. Writing $\mu=\beta/(1+\beta)$ gives
$r_j=\mu(1-(-\beta)^j)$, so $\mathbf E M\ge\mu N$.
Changing one digit changes $M$ by at most one. To see the
concentration estimate directly, expose the digits in order
and let $X_j$ be the successive differences of the conditional
expectations of $M$. Each has conditional mean zero and
$|X_j|\le1$. By convexity on $[-1,1]$ the conditional mean of
$\exp(-sX_j)$ is at most $\cosh s\le\exp(s^2/2)$. Multiplication
by successive conditioning and Markov's inequality at $s=a/N$
give
\[
 \Pr(M<\mu N-a)\le\exp(-a^2/(2N))\qquad(a>0,\ N\ge1).
\]
Apply this bound to every nonempty suffix of a uniform $t$-digit
word, with $a=\varepsilon t$. Outside a fraction at most
$t\exp(-\varepsilon^2t/2)$, each term of the exact prefix
expansion has valuation at least
\[
 i/L_*+\mu(t-i)-\varepsilon t-O(1)
 \ge t\big(\min(1/L_*,\mu)-\varepsilon\big)-O(1).
\]
This includes the empty suffix. Choose $\varepsilon$ smaller
than the gap between the minimum and $c$. The ultrametric
inequality proves the assertion. For $Z_r$ use stabilization at
$h=\lceil ct\rceil$ for large $t$. For natural density bound the
exceptions below $X$ using $p^{t-1}\le X<p^t$ and divide by
$p^{t-1}$.
\end{proof}

For comparison, using just the original length $13h+14$ and
the bound by half the number of nonunit digits would require
$\beta(t-13h-14)>2h$ with a linear margin. This gives only
$c<\beta/(2+13\beta)$. Neither argument decides exact vanishing
at a fixed multiplier.

\section{A rational leading coefficient for the defect}\label{sec:ae}
We now isolate a rational number independent of the odd prime.
Its sign will rule out cancellation in the second factor of
Theorem~\ref{th:limitfactor} outside an explicit finite set of primes,
for each fixed choice of parameters and multiplier, with one
family of exceptions. We first compute the residue without making
any assumption on $\kappa_p$.

For $0\le j<m$ and $\delta=0,1$ write
\[
 f_{2j+\delta}=\binom{m-1}j^A\binom{m+j}j^B
                    \binom{2j+\delta}m^C .
\]
As before a factor with exponent zero is omitted. Thus $f_b$ is the
value of $F_0$ inside the corresponding half interval, extended by
zero outside $I$. Throughout this section $w_b=1+6(-1)^b(2\lfloor b/2\rfloor+1)$.
Set
\[
 X=B-2+4C,\qquad G=6+3B+3C/2,
\]
and define
\begin{align}
 \lambda_b(m)&=
 \begin{cases}
 m^2 w_b+m^3(3X/2-(-1)^bG),& A=2,\\
 3m^3/4,& A=3,\\
 0,& A\ge4,
 \end{cases}\label{eq:aeweights}\\
 Q_m&=\sum_{b=0}^{2m-1}\lambda_b(m) f_b
             -\sum_{k=0}^m P_m(k) W(m,k).\label{eq:aeQ}
\end{align}
In particular $4Q_m$ is an integer.

\begin{theorem}\label{th:aedigit}
For every odd prime $p\nmid m$,
\[
 \mathcal A-\mathcal R\equiv Q_m\pmod p.
\]
This comparison still applies when the common factor $\kappa_p$ vanishes.
\end{theorem}
\begin{proof}
In $\mathcal R$ the integral arguments contribute
$\sum_k P_m(k)W(m,k)$ modulo $p$, since successive binomial
quotients are one modulo $p$. When $A\ge3$ the nonintegral
arguments contribute zero by the bound $(A-2)d$.
In $\mathcal U$ only the initial scale is needed modulo $p$.
At that scale $\lfloor x_{0,b}\rfloor=\lfloor b/2\rfloor$, so
every sign is positive. This proves the assertion for $A\ge3$.

Consider $A=2$. At $y=u/p^d$ of exact denominator $p^d$,
$d\ge1$, the identity \eqref{eq:decomplim} gives
\[
 P_m(y)W_\infty(m,y)
 = m^3\big((2+B-2C)m/y+X\big)\lim_j F_j(y)
 \equiv m^3 X f_{\lfloor 2y\rfloor}\pmod p .
\]
Indeed $p\mid m/y$ in $\Z_p$, and $y$ is strictly inside one
of the half intervals. The number of such points in each half
is $p^{d-1}(p-1)/2$ by reflection in a full block. Only $d=1$
survives. The nonintegral part contributes
$-m^3X\sum_b f_b/2$ to $\mathcal R$ modulo $p$.

For the other contribution, $\mathcal V\equiv\sum_b(-1)^b f_b$
by the subdivision identity. To compute $\mathcal D$, set
$H(j)=\sum_{1\le i\le j}^{*}i^{-1}$ for integers $j\ge0$.
Reducing a complete block modulo $p$ shows that $H$ has
period $p$ and $H(p-1-j)\equiv H(j)$ for $0\le j<p$.
For every $a\ge1$, expansion of $U_a$ to first order gives
\[
 C_a(x_{a,b})\equiv
 m f_{\lfloor b/p^a\rfloor}
 \big((B-2)H(\lfloor b/2\rfloor)+C H(b)\big)\pmod p .
\]
In fact the shift $p^am$ can be suppressed by periodicity and
the midpoint lies away from both cutoffs. When the parent
factor is zero the term is taken as zero.

After multiplication by $w_b$ the expression in parentheses
has period $2p$ modulo $p$ and is invariant under
$b\mapsto 2p-1-b$. In this reflection $\lfloor b/2\rfloor$
changes to $p-1-\lfloor b/2\rfloor$. Thus the weighted sum on
any aligned block of $p$ consecutive indices equals that on the
first block. The children of each initial interval make up
$p^{a-1}$ such blocks. This kills $a\ge2$.

Write $l=(p-1)/2$. Since $w_{2j}+w_{2j+1}=2$ and
$w_{p-1}\equiv1$,
\begin{align*}
 \sum_{b=0}^{p-1}w_b H(\lfloor b/2\rfloor)
 &\equiv 2\sum_{j=0}^{l-1}H(j)+H(l)\\
 &=(2l+1)H(l)-2l\equiv1\pmod p .
\end{align*}
Here $\sum_{j<l}H(j)=\sum_{i=1}^l(l-i)/i=lH(l)-l$.
For the other cutoff $\sum_{b=0}^{p-1}H(b)=pH(p-1)-(p-1)$.
The signed terms in $w_b$ therefore give
\begin{align*}
 \sum_{b=0}^{p-1}w_bH(b)
 &\equiv1+6\sum_{j=0}^{l-1}(2j+1)(H(2j)-H(2j+1))\\
 &=1-6l\equiv4\pmod p .
\end{align*}
Consequently $\mathcal D\equiv\sum_b(w_b+mX)f_b$.
Combining the term $m^3X\sum_bf_b$ from $\mathcal A$ with
$m^3X\sum_bf_b/2$ from $-\mathcal R$ gives \eqref{eq:aeweights}.
\end{proof}

\subsection{Archimedean sign and the exceptional primes}

\begin{theorem}\label{th:aesign}
The rational number $Q_m$ is strictly negative with precisely the
following exceptions.
\begin{enumerate}
\item For $m=1$ and $(A,B,C)=(2,0,1)$ or $(3,0,0)$ it equals $3/2$.
\item For $m=1$, $A\ge4$, $B=C=0$ it equals zero.
\end{enumerate}
Thus for fixed $A,B,C,m$ outside the zero case and every odd
prime $p\nmid m$, the second factor is a unit exactly when
$p\nmid4Q_m$.
\end{theorem}

\begin{proof}
\emph{Step 1. The first multiplier.}
At $m=1$ only $k=1$ contributes to the second sum in \eqref{eq:aeQ}.
We have $f_1=1$, and $f_0$ is one for $C=0$ and zero otherwise.
Writing $t=B+C$ gives
\[
 Q_1=-2t\,2^t+
 \begin{cases}
 3B-4,& A=2,\ C=0,\\
 -2+(9B+15C)/2,& A=2,\ C>0,\\
 3/2,& A=3,\ C=0,\\
 3/4,& A=3,\ C>0,\\
 0,& A\ge4 .
 \end{cases}
\]
For $C>0$, $t\ge2$, use $2\cdot2^t\ge8>15/2$.
For $C=0$, $B\ge1$, use $2\cdot2^B\ge4>3$.
The remaining choices $t=0$ and $(B,C)=(0,1)$ give the claimed signs.

\emph{Step 2. Shifting the initial intervals.}
From now on $m\ge2$. For $A\ge4$ every term of the second sum
is nonnegative because
\[
 P_m(k)=A mk(m-k)+Bmk(m+k)+2Cmk(2k-m)
\]
on the support of $W$. At $k=m$ the term is positive when
$B+C>0$, and otherwise $k=1$ suffices. This proves strict negativity.

For the two lower exponents write $x=k/m$ and $W_k=W(m,k)$,
$1\le k\le m$. The identities
\[
 \binom{m-1}{k-1}=x\binom mk,\qquad
 \binom{m+k-1}{k-1}=\frac{x}{1+x}\binom{m+k}k
\]
shift each pair of intervals to the next integer. When $C>0$
only $2k\ge m$ is relevant. Put
\[
 z=1-\frac{m}{2k},\qquad
 z'=\max\left(0,1-\frac{m}{2k-1}\right).
\]
Then $0\le z'\le z\le1/2$ and
\begin{align}
 f_{2k-1}&=x^A\left(\frac{x}{1+x}\right)^B z^C W_k,\nonumber\\
 f_{2k-2}&=x^A\left(\frac{x}{1+x}\right)^B (zz')^C W_k .
 \label{eq:aeshift}
\end{align}
These last factors are the consecutive ratios for upper entries
$2k-1$ and $2k-2$ relative to $2k$. At $2k=m$ both shifted
terms vanish. For $C=0$ the factors involving $z,z'$ are always
omitted. We also have
\begin{equation}\label{eq:aeratio}
 \frac{P_m(k)}{m^3 x^2}
 =A(1/x-1)+B(1+1/x)+2C(2-1/x).
\end{equation}

\emph{Step 3. The exponent three.}
If $B+C>0$, the right side of \eqref{eq:aeratio} is at least two.
For $B>0$ use $1+1/x\ge2$. For $B=0$, $C\ge1$, it is
$3(1-2z)+4Cz\ge2$. The first sum in \eqref{eq:aeQ}, after
pairing as in \eqref{eq:aeshift}, is bounded above by
$\sum_k(3/2)m^3 x^3 W_k$. Since $(3/2)x<2$ this proves the claim.

For $B=C=0$ put $\mathbf E_j$ for the expectation on $0\le k\le m$
with weights proportional to $\binom mk^j$. By symmetry,
\[
 2\mathbf E_3[x^3]=1-3\mathbf E_3[x(1-x)] .
\]
Hence
\[
 \frac{Q_m}{m^3\sum_k W_k}
 =\frac32\mathbf E_3[x^3]-3\mathbf E_3[x(1-x)]
 =\frac34\big(1-7\mathbf E_3[x(1-x)]\big).
\]
Both $x(1-x)$ and $\binom mk$ increase towards the middle and
are symmetric. Their covariance under $\mathbf E_2$ is nonnegative,
as is seen by averaging half the product of their differences
at two independent indices. Tilting the weights by $\binom mk$
therefore gives $\mathbf E_3[x(1-x)]\ge\mathbf E_2[x(1-x)]$.
By Vandermonde's identity the last expectation is
\[
 \frac{\sum_k\binom{m-1}{k-1}\binom{m-1}k}{\binom{2m}m}
 =\frac{\binom{2m-2}{m-2}}{\binom{2m}m}
 =\frac{m-1}{2(2m-1)}\ge\frac16>\frac17.
\]

\emph{Step 4. The exponent two without the last factor.}
For $C=0$ the two interval values in \eqref{eq:aeshift} agree.
Their combined contribution divided by $m^3 x^2 W_k$ is
\[
 (2/m+3B-6)\left(\frac{x}{1+x}\right)^B .
\]
For $B=0,1$ this is negative. For $B\ge2$ it is at most
$3B/2^B<2B$, while \eqref{eq:aeratio} is at least $2B$.

\emph{Step 5. The exponent two with a moving lower endpoint.}
Suppose $C\ge1$. On the support of $W_k$ we have
$1/x=2-2z$. Write $T_B$ for the two shifted contributions
divided by $m^3x^2W_k$ and $R_B$ for \eqref{eq:aeratio}. Substitution
of $w_{2k-1}=7-12k$ and $w_{2k-2}=12k-5$ gives
\begin{align*}
 T_B&=\frac{z^C}{(3-2z)^B}
 \left(O+\frac{9B}{2}+(z')^C\left(E-\frac{3B}{2}\right)\right),\\
 O&=\frac7m-12x+3+\frac{15C}{2},\qquad
 E=12x-\frac5m-9+\frac{9C}{2},\\
 R_B&=2+4(C-1)z+B(3-2z).
\end{align*}
For $z=0$ the inequality $T_B<R_B$ is immediate. If $z>0$
then $2k\ge m+1$, so
$E\ge6+6/m-5/m-9+9/2>0$. First take $B=0$.
Replacing $(z')^C$ by $z$ gives an upper bound. Since
$12x(1-z)=6$, we obtain
\begin{equation}\label{eq:aeupper}
 T_0\le z^C\left(\frac{7-5z}m+\frac{15C}2-3
                           +z\left(\frac{9C}2-9\right)\right).
\end{equation}
For $C=1$, $m\ge3$, the upper bound is at most
$z((7-5z)/3+9(1-z)/2)$. Its derivative is
$(41-74z)/6>0$ on $[0,1/2]$. At $1/2$ the value is $15/8<2$.
When $C=1$, $m=2$, $z>0$ forces $k=2$, hence
$z=1/2$, $z'=1/3$ and $T_0=(2+5/3)/2=11/6<2$.

For $C=2$ the bound \eqref{eq:aeupper} is at most $31z^2/2$.
Since $z^2/(2+4z)$ is increasing, $T_0/R_0\le31/32<1$.
For $C\ge3$ the bound is at most $(39C/4-4)z^C$.
Now $z^{C-1}\le1/4$ and $R_0\ge4Cz$, again giving $T_0<R_0$.
Finally, for $B\ge1$ we have
\[
 T_B\le\frac{T_0+(9B/2)z^C}{(3-2z)^B}
 < R_0+\frac{9B}{8}< R_0+2B\le R_B .
\]
This proves the strict inequality term by term. At least the
term $k=m$ is present. The unit criterion follows from
Theorem~\ref{th:aedigit}.
\end{proof}

\subsection{The same coefficient at every positive height}

A limit calculation alone would leave a range of small heights.
We show directly that the first digit already agrees at height one.
Set $\sigma=1$ at $p=3$ and $\sigma=2$ at $p\ge5$.
The calculation of $L$ in Section~\ref{sec:arithlimit} gives
$\kappa_p\in p^\sigma\Z_p$. An additional factor of $p$ in
$\kappa_p$ is allowed throughout.

\begin{lemma}\label{lem:aefinite}
Let $p$ be odd. For all $t\ge1$ and all $b\ge0$,
\[
 L_t\equiv L\pmod{p^\sigma},\qquad
 E_t(b)\equiv\kappa_p w_b\pmod{p^{\sigma+1}} .
\]
For $H=K+N$ with positive $K,N$ divisible by $p$, set
$e=v_p(HKN)$. Then
\begin{equation}\label{eq:aejac}
 J_p(H,K)-1\equiv-\kappa_p HKN/p^2
                          \pmod {p^{e+\sigma-1}} .
\end{equation}
\end{lemma}
\begin{proof}
In a full block of length $P=p^t$, the inverse cubes on units
sum to zero modulo $P$ by reflection. Consequently a translation
by a multiple of $P$ changes the inverse square sum by a multiple
of $P^2$, using the linear term and the quadratic remainder.
This gives $L_{t+1}\equiv L_t\bmod p^t$. For $t\ge\sigma$
successive approximation proves the claim. At $p\ge5$, $t=1$,
the congruence $L\equiv H_2\bmod p^2$ after \eqref{eq:shortL}
gives the remaining case.

For the two halves of the block indexed by $v\ge0$ the translated
full sum gives
\[
 E_t(2v)+E_t(2v+1)\equiv pL=2\kappa_p\pmod {p^{\sigma+1}},
\]
since $2t+2-t\ge3$. Reflection of the right half gives
\[
 E_t(2v)-E_t(2v+1)
 \equiv-2(2v+1)p^2\sum_{0<j<P/2}^{*}j^{-3}
 \pmod {p^{\sigma+1}}.
\]
At three the right hand side and $12(2v+1)\kappa_p$ vanish at
this precision. At $p\ge5$ the half sum is already equal to its
limit modulo $p$. Indeed there are $(p^{t-1}-1)/2$ complete
blocks of length $p$ followed by $(p-1)/2$ units. By
\eqref{eq:twoH} the limit is $-3L/p$. The difference is therefore
$12(2v+1)\kappa_p$ in both cases. Adding and subtracting proves
the assertion for $E_t$.

For the quotient choose $K$ with $s=v_p(K)=\min(v_p(K),v_p(N))$.
The paired product has factors $1+HN/(j(K-j))$ as in
\eqref{eq:jaclimit}. Products of two corrections have valuation
at least $2(e-s)\ge e+1$ since $e\ge3s$. Twice the sum of the
reciprocals over representatives is
\[
 -\sum_{0<j<K}^{*}j^{-2}-K\sum_{0<j<K}^{*}j^{-3}
 \equiv-(K/p)L\pmod {p^{s+\sigma-1}} .
\]
Here the omitted terms have valuation at least $2s$, and the
second sum after multiplication by $K$ has the same bound.
The first sum is evaluated on $K/p^s$ translated complete blocks
using $L_s\equiv L\bmod p^\sigma$. Multiplying by $HN/2$ now
gives \eqref{eq:aejac}.
\end{proof}

\begin{theorem}\label{th:aeall}
For every odd prime $p$, every $m,r\ge1$ and the full range of
exponents $A\ge2$, $B,C\ge0$, we have
\begin{equation}\label{eq:aeheight}
 D_r(m)\equiv p^{3r-2}\kappa_p Q_m\pmod {p^{3r-1+\sigma}} .
\end{equation}
In particular $D_{r+1}(m)\equiv p^3D_r(m)\bmod p^{3r+2+\sigma}$
for every $r\ge1$.
\end{theorem}
\begin{proof}
Write $m=p^j m_0$ with $p\nmid m_0$. For $j\ge1$ the formula
for $m_0$ at height $r+j$ gives the required vanishing, since
$D_r(m)=D_{r+j}(m_0)$ and $p\mid Q_m$ by \eqref{eq:aeQ}.
Thus take $p\nmid m$, set $n=p^rm$ and multiply the difference
by $p^{2-3r}$. All subsequent congruences involving normalized
contributions are modulo $p^{\sigma+1}$.

\emph{Step 1. The divisible indices.}
For $p\mid k$, set $s=\min(r,v_p(k))$, interpreting $s=r$ at
zero. The three cubic products in \eqref{eq:ratioLim} have
valuation at least $r+2s$. Endpoint quotients are one.
Applying \eqref{eq:aejac} and expanding the product gives
\[
 J-1\equiv-\kappa_p\,p^{3r-2}P_m(k/p^r)
                 \pmod {p^{r+2s+\sigma-1}} .
\]
Indeed each correction has valuation at least $r+2s+\sigma-2$,
whose double is at least $r+2s+\sigma-1$.
The smaller weight has valuation at least $A(r-s)$ by extracting
$n/k$ in the first binomial for $s<r$. Thus the normalized
error has valuation at least
\[
 2-3r+r+2s+\sigma-1+A(r-s)
 =\sigma+1+(A-2)(r-s).
\]
For $s=r$ the result is $-\kappa_p\sum_k P_m(k) W(m,k)$,
where the index in the sum now runs from zero to $m$.
For $s<r$ all contributions vanish if $A\ge3$.
If $A=2$, put $d=r-s$. The calculation in
Theorem~\ref{th:aedigit} applies to the finite smaller weight:
$F_{r-1}(u/p^d)\equiv f_{\lfloor 2u/p^d\rfloor}\bmod p$.
Only $d=1$ survives and this distance occurs precisely when
$r\ge2$. It adds
$\kappa_p m^3 X\sum_b f_b/2$ at those heights.

\emph{Step 2. The unit indices for $A\ge3$.}
For $A\ge4$ the factor $p^{2-3r}n^A$ has valuation at least
three. For $A=3$ the factor $p^2$ suffices at three. At
$p\ge5$ it remains to sum
\[
 p^2m^3\sum_k^* (-1)^{k-1-\lfloor k/p^r\rfloor}k^{-3}
                     f_{\lfloor 2k/p^r\rfloor}.
\]
On each full block reflection makes the two unweighted alternating
half sums equal modulo $p$, since it changes both the sign and
the inverse cube. Translation by $v p^r$ contributes a sign
$(-1)^v$ canceled by the floor sign. The full alternating sum
modulo $p$ equals its limit, as $p^{r-1}$ blocks of length $p$
alternate and their number is odd. By \eqref{eq:twoH}, each
half therefore contributes $p^2m^3(3L/(8p))$ times its $f_b$.
This is $\kappa_p (3m^3/4)f_b$, also zero to our precision at
three.

\emph{Step 3. The interior scales for $A=2$.}
Use the expansion $F_r=\sum_{a=0}^r p^a C_a$.
For $0\le a<r$ the points indexed by units lie strictly inside
the corresponding intervals, as $p$ is odd. The contribution is
\[
 m^2\sum_{a=0}^{r-1}\sum_{b\in\mathcal B_a}
 E_{r-a}(b) C_a(x_{a,b}).
\]
By Lemma~\ref{lem:aefinite} this may be evaluated by replacing
$E_{r-a}(b)$ by $\kappa_p w_b$. The computation of $\mathcal D$
in Theorem~\ref{th:aedigit} gives the result
\[
 \kappa_p m^2\sum_b w_b f_b+
       \ind_{\{r\ge2\}}\kappa_p m^3 X\sum_b f_b .
\]
There remains the last scale $a=r$, where the strict cutoff
matters even at the first height.

\emph{Step 4. The endpoint and the first height.}
This scale contributes
\[
 p^2m^3\sum_k^*k^{-2} f_{\lfloor2k/p^r\rfloor}\,g(k),
 \qquad g(k)=-2H(k-1)+BH(k)+C H(2k)
\]
by first-order expansion of $U_r$ modulo $p^{r+1}$.
At $p=3$ this is already zero. Moreover $G$ and $3X/2$
are zero modulo three, so the result at this prime follows from
the previous steps. Assume henceforth that $p\ge5$.

Before restoring the factors $f_b$, take the left and right
half sums on a block of length $p^r$, including the factor $p^2$
but omitting $m^3$. Since $H$ has period $p$ modulo $p$,
reflection of the right half gives
\[
 g(k)-g(-k)\equiv (2+B+C/2)/k\pmod p
\]
by $H(-k)\equiv H(k-1)$ and $H(-k-1)\equiv H(k)$.
The difference of half sums is
\[
 p^2(2+B+C/2)(-3L/p)=-2\kappa_p G
 \pmod {p^3}.
\]
The sum of both halves vanishes for $r\ge2$ because the block
contains $p^{r-1}$ complete periods. At $r=1$ there is only one
period and its contribution must be evaluated.

Let $H_i=\sum_{j=1}^{p-1}j^{-i}$ as in \eqref{eq:shortL} and
$Y=\sum_{j=1}^{p-1}H(j)/j^2$. For any $N\ge1$ one has
\[
 \sum_{j=1}^N(-1)^{j-1}\binom Nj j^{-2}
 =\frac12\left(\left(\sum_{j=1}^N j^{-1}\right)^2+
                           \sum_{j=1}^N j^{-2}\right).
\]
Indeed in $\prod_{i=1}^N(1-z/i)^{-1}$ the coefficient of
$(1-z/j)^{-1}$ in partial fractions is
$\prod_{i\ne j} i/(i-j)=(-1)^{j-1}\binom Nj$.
Compare coefficients of $z^2$.
Setting $N=p-1$ and using
$(-1)^j\binom{p-1}j\equiv1-pH(j)\bmod p^2$ gives
\[
 -H_2+pY\equiv (H_1^2+H_2)/2\equiv H_2/2\pmod {p^2},
\]
since $H_1\equiv0\bmod p$. Therefore $p^2 Y\equiv3\kappa_p
\bmod p^3$, using $H_2\equiv L\bmod p^2$.
As $H_3\equiv0\bmod p$, replacing $H(j)$ by $H(j-1)$
does not change $Y$ modulo $p$. Replacing it by $H(2j)$
multiplies $Y$ by four, by the permutation $j\mapsto2j\bmod p$.
Thus the full period contributes $3\kappa_p X$ at $r=1$.

Adding and subtracting the two half sums and restoring the weights
now gives the endpoint contribution
\[
 \kappa_p m^3\sum_b f_b
       \left(\ind_{\{r=1\}}\frac{3X}{2}-(-1)^b G\right).
\]
At $r\ge2$ the terms $X/2$ and $X$ from Steps 1 and 3 give
the same coefficient $3X/2$ as the first-height endpoint.
This proves \eqref{eq:aeheight}. The transfer between heights
follows by subtracting the two congruences after multiplying the
lower one by $p^3$.
\end{proof}

\begin{corollary}\label{cor:aesharp}
For $p\ge5$ not a Wolstenholme prime, $v_p(D_r(m))=3r$
at every height if $p\nmid4Q_m$. At three the corresponding
valuation is $3r-1$ when $3\nmid4Q_m$. In each case divisibility
of $4Q_m$ by the prime gives at least one additional digit at
every height. For any fixed $A,B,C,m$ outside the zero case of
Theorem~\ref{th:aesign}, the odd primes at which the second factor
can contribute to the first extra digit form an effectively
computable finite set.
\end{corollary}
\begin{proof}
Use the valuation of $\kappa_p$ from Section~\ref{sec:arithlimit}
in Theorem~\ref{th:aeall}, then the sign theorem.
\end{proof}

\subsection{Simultaneous sharpness for growing parameters}

\begin{corollary}\label{cor:growsharp}
Let $H=A+2B+2C$, $A\ge2$, $B,C\ge0$, $m\ge1$. At every
non-Wolstenholme prime $p\ge5$ the equality
\[
             v_p(D_r(m))=3r\qquad(r\ge1)
\]
holds simultaneously for all these data satisfying
\[
            256(H+1)m^4\,2^{Hm}<p
\]
apart from $m=1$, $A\ge4$, $B=C=0$. In that case the
valuation is at least $3r+1$ for every $p\ge5$.
In particular, for every fixed $0<\epsilon<1$, all sufficiently
large non-Wolstenholme primes work simultaneously for
$Hm\le(1-\epsilon)\log_2 p$ with the stated exception.
There are infinitely many such primes by Bachmann's Main
Theorem~\cite{BachmannNW}.
\end{corollary}
\begin{proof}
For $0\le j\le n$ we have $\binom nj\le 2^n$ by summing the
binomial expansion. The three upper indices contributing to
$W(m,k)$ or $f_b$ are at most $m,2m,2m$, respectively. Both
products thus lie between zero and $2^{Hm}$. Moreover
\[
 |P_m(k)|\le Hm^3,\quad |w_b|\le 12m+1,\quad
 |X|\le2+2H,\quad G\le6+3H.
\]
For the first inequality use $0\le k\le m$ and
$|2k-m|\le m$ in the three summands of $P_m(k)$.
Substitution in \eqref{eq:aeweights} gives
$|\lambda_b(m)|\le 24(H+1)m^3$ in every case.
There are $2m$ intervals and $m+1\le2m$ integral arguments, so
\[
 |4Q_m|\le4(48(H+1)+2H)m^4 2^{Hm}
          \le256(H+1)m^4 2^{Hm}.
\]
By Theorem~\ref{th:aesign}, $4Q_m$ is a nonzero integer outside
the stated exception. It then has absolute value less than $p$
and is a unit at $p$. Corollary~\ref{cor:aesharp} proves equality.
When $Q_m=0$, Theorem~\ref{th:aeall} gives the extra divisibility.
Finally the polynomial factor is $O((1+\log p)^5)$ in the indicated
range, whereas $2^{Hm}\le p^{1-\epsilon}$. This proves the last
uniform assertion.
\end{proof}

\begin{remark}
The zero-target case of Theorem~16.1\,\cite{P07}
gives a lower relative density greater than $0.29463231208360215$
for non-Wolstenholme primes. Applying Corollary~\ref{cor:growsharp}
gives the same bound for simultaneous sharpness there at each fixed
$\epsilon$. For weights $1/p$ the corresponding lower bound is
$0.4185982828$ by \cite[Theorem~6 and its application to the zero target]{OgarkoW}.
Removing the finitely many primes below the threshold changes the
numerators by bounded amounts while both denominators diverge.
\end{remark}

\subsection{A one-digit criterion and an exact counting formula}

\begin{theorem}\label{th:aerows}
Set $Q_0=0$. For every odd prime $p$, $0\le u<p$ and $M\ge0$,
\begin{equation}\label{eq:aelucas}
 Q_{u+pM}\equiv Q_u S(M)\pmod p.
\end{equation}
In particular $p\mid 4Q_m$ for all positive $m$ if and only if
it holds for $1\le m<p$. Put
\[
 a=\#\{1\le u<p:p\nmid 4Q_u\},\qquad
 g=\#\{0\le u<p:p\nmid S(u)\}.
\]
For every $t\ge1$ the number of $0\le m<p^t$ with $p\nmid4Q_m$
is exactly $a g^{t-1}$.
\end{theorem}
\begin{proof}
For $u=0$ the claim follows from \eqref{eq:aeQ}. Assume $u>0$
and write $m=u+pM$, $k=j+pK$ with $0\le j<p$. In the integral
sum of \eqref{eq:aeQ}, Lucas' theorem allows only $j\le u$.
If $B>0$ a carry in $u+j$ kills the term, since $u+j-p<j$.
If $C>0$ a carry in $2j$ also kills the term, since
$2j-p<j\le u$. With no such carry the three upper binomials
on the higher digits produce $W(M,K)$. When an exponent is
zero the corresponding restriction is omitted. In the carry
cases the low weight $W(u,j)$ vanishes modulo $p$ by the same
argument. Thus $W(m,k)\equiv W(u,j)W(M,K)$, and
$P_m(k)\equiv P_u(j)$.

For the first sum replace $k$ by the index of each pair
$f_{2k+\delta}$, $\delta=0,1$. Since $m-1=(u-1)+pM$,
now $j\le u-1$ is necessary. In particular
$2j+\delta-p\le j<u$ in every carry case for the last factor.
The same argument gives
\[
 f_{2k+\delta}(m)\equiv f_{2j+\delta}(u)W(M,K)\pmod p,
\]
where the argument records the multiplier. Moreover
$\lambda_{2k+\delta}(m)\equiv\lambda_{2j+\delta}(u)$ by
\eqref{eq:aeweights}. The ranges can be summed independently,
since any extra terminal indices are killed by the first
binomial. Factoring out $\sum_{K=0}^M W(M,K)=S(M)$ proves
\eqref{eq:aelucas}. Finally the same calculation for $W$ gives
the Lucas product for $S$. Hence the first digit of a surviving
multiplier has $a$ choices and each of the remaining $t-1$ digits
has $g$ choices, proving the formula.
\end{proof}

For odd $p$ with $v_p(\kappa_p)=\sigma$ the same $p-1$ tests
decide whether $p^{3r-1+\sigma}\mid D_r(m)$ for every height
and multiplier. In this case $N_{\sigma+1}(t)=a g^{t-1}$ for
every $t\ge1$, since the limiting residue already agrees with
the normalized difference at every height. When
$v_p(\kappa_p)>\sigma$ the divisibility is automatic at this
precision and $N_{\sigma+1}(t)=0$. The tests still decide the
residue of the second factor at all unit multipliers. In neither
case does vanishing of the residue by itself give exact vanishing
in $\Z_p$.

\subsection{Uniform extra divisibility on the two coordinate axes}
\label{subsec:aeaxes}

For $A=2,3$ the initial tests can be solved simultaneously in
the prime and in the remaining exponent along either coordinate
axis. Call a choice \emph{uniform} here if $p\mid4Q_m$ for
every $m\ge1$. This concerns the second factor. The common
prime-dependent factor may supply an extra digit independently.

\begin{theorem}\label{th:aeaxes}
For $A=2,3$, $BC=0$ and odd $p$, the following list of uniform
choices is exhaustive.
\[
\begin{array}{ccl}
 A&p&\text{condition}\\ \hline
 2&3&B=0,\quad C\equiv1,2\pmod6\\
 2&5&C=0,\quad B\equiv1\pmod {20}\\
 3&3&3\mid B+C\\
 3&7&B=0,\quad C\equiv3\pmod {42}
\end{array}
\]
For $B,C>0$ the complete test at $p=3$ is
$B+C\equiv1,2\bmod6$ for $A=2$ and $3\mid B+C$ for $A=3$.
For $p\ge5$ there is no uniform choice with $A=3$, $B,C>0$.
For $p\ge5$, $p\equiv2\bmod3$, $A=2$, $B,C>0$, uniformity requires
$3B+5C\equiv4$ and $(B+C)2^{B+C}\equiv2\bmod p$.
\end{theorem}

\begin{proof}
All computations below are in $\F_p$. In a test $1\le m<p$,
the index $j$ of $W$ or $f_{2j+\delta}$ must satisfy
$j\le p-1-m$ when $B>0$, since otherwise the middle binomial
vanishes. When $C>0$ we also require $m\le 2j+\delta\le p-1$,
with $\delta=0$ for $W$. The upper cutoff follows from the
carry argument in Theorem~\ref{th:aerows}.

\emph{The tests at three.}
For $B,C>0$ these restrictions kill every term at $m=2$.
At $A=2$, $C>0$ the first test in Theorem~\ref{th:aesign}
is $Q_1\equiv1+(B+C)(-1)^{B+C}$, giving precisely the two
classes stated. At $A=3$ it is $(B+C)(-1)^{B+C}$.
For $A=3$ on either axis this also suffices at three, since
if $3\mid B+C$ all three exponents are divisible by three.
The remaining axis tests at three are included below.

\emph{The axis $C=0$.}
Assume $B>0$. At $m=p-1$ only $j=0$ occurs and
$Q_{p-1}=8-3B$ for $A=2$, while $Q_{p-1}=-3/2$ for $A=3$.
Thus for $A=2$ the prime is at least five and $3B=8$.
The test $Q_1=0$ then gives $2^B=3/4$.
At $m=p-2$ only $j=0,1$ occur. Put $s=(-1)^B$.
The sum of the even interval values is $1+9s$, while
$W(m,1)=4s$ and $P_m(1)=2B+12$. The combined multiplier of
each pair of equal interval values is
$2m^2+3m^3(B-2)=-8$. Hence
\[
 Q_{p-2}=-8(1+9s)-4s(2B+12)=-8(1+(15+B)s).
\]
It follows that $3+53s=0$, so $p=5$ or $7$. At seven
$3/4=-1$ is not a power of two. At five the two equations
$3B=8$ and $2^B=3/4$ give $B\equiv1\bmod20$.
Conversely all positive exponents in this class give the same
digit tests as $B=1$, by Fermat's theorem on units and vanishing
on nonunits. Substitution of $B=1$ into \eqref{eq:aeQ} gives
$4Q_m\equiv0$ for $m=1,2,3,4$.
The origin $B=C=0$ is covered by the displayed formula for $Q_1$
in the proof of Theorem~\ref{th:aesign}.

\emph{The axis $B=0$, $C>0$.}
At $m=p-1$ only $j=l=(p-1)/2$ occurs and only the even
interval contributes. Here $x=j/m=1/2$, $w_{2l}=1$ in
$\F_p$, $f_{2l}=2^{-A}W(m,l)$ and $W(m,l)=(-1)^{Al}$.
Using $P_m(l)=-A/4$ gives
\[
 Q_{p-1}=
 \begin{cases}
 3-9C/8,&A=2,\\
 (21/32)(-1)^l,&A=3 .
 \end{cases}
\]
This completes the $A=2$ test at three. For $A=3$ the only
remaining prime is seven. Positive exponents can be reduced
to $1\le C\le42$ by Fermat's theorem and the linear dependence
of the weights on $C$ modulo seven. For reproducibility, start
with those $42$ integers and discard $C$ at row $m$ when
\[
 3m^3\sum_{j=0}^{m-1}\binom{m-1}j^3
 \left(\binom{2j}m^C+\binom{2j+1}m^C\right)
 -4\sum_{j=0}^m P_m(j)\binom mj^3\binom{2j}m^C
\]
is nonzero modulo seven. The surviving sets after rows
$1,2$ are both $\{3,19,20,24,40,41\}$, after row $3$
they are $\{3,24\}$, and after each of rows $4,5,6$ only
$3$ survives.

Now take $A=2$, $p\ge5$. We require $3C=8$, so the first
test gives $2^C=27/8$. Write $s=(-1)^C$. At $m=p-2$
only $W(m,l)$, $f_{2l}$ and $f_{2l-1}$ survive the cutoffs.
Using $l=-1/2$ in $\F_p$ gives
\[
 W(m,l)=s/4,\quad f_{2l}=9s/64,\quad f_{2l-1}=1/64 .
\]
Indeed the squared first binomials reduce to $(l+1)^2$,
$((l+2)(l+1)/2)^2$ and $((l+1)l/2)^2$, respectively.
The corresponding weights are $P_m(l)=7/3$,
$\lambda_{2l}(m)=-20$ and $\lambda_{2l-1}(m)=-132$.
Consequently $Q_{p-2}=-(163s+99)/48$. Its vanishing forces
$s=1$ and $p=131$, since $163-99=64$ and $163+99=262$.
But $2^C$ is then a square while $(27/8)^{65}\equiv-1\bmod131$.
This rules out the last candidate.

\emph{Both exponents positive.}
For $p=3l+2\ge5$ take $m=2l+1$. The restrictions at the
beginning of the proof reduce the entire expression to
$\lambda_{2l+1}(m) f_{2l+1}$ with $f_{2l+1}$ a unit.
The coefficient is nonzero for $A=3$. For $A=2$ it is
$m^2(1+m(-3+(9B+15C)/2))$. As $m=-1/3$ in $\F_p$ its
vanishing gives $3B+5C=4$. Substituting into $Q_1$ proves
the remaining necessary condition.

\emph{The mixed case at $A=3$ for $p\equiv1\bmod3$.}
Let $p=3l+1\ge7$, $B,C>0$ and put $D=3+3B$, $E=B+C$.
The first two tests already force a specific residue for $D$.
Indeed the only surviving interval at $m=1$ has $f_1=1$,
and at $m=2$ the two surviving values of $f_b$ are
$3^B$ and $3^{B+C}$. The interior binomial weight at $m=2$
is $8\cdot3^B$ and the endpoint has weight $6^E$.
Equation~\eqref{eq:aeQ} gives
\begin{align*}
 Q_1&=3/4-2E\,2^E,\\
 Q_2&=6\cdot3^B(1+3^C)-16D\,3^B-16E\,6^E .
\end{align*}
Under $Q_1=0$, the last term in $Q_2$ cancels the contribution
$6\cdot3^{B+C}$. Thus $Q_2=0$ implies $8D=3$.

Now set $m=2l$. The bounds $m\le2j+\delta$ and
$j\le p-1-m=l$ leave exactly $j=l$ for both values of $\delta$.
Write $W=W(m,l)$, a unit since $m+l=p-1$ and $2l=m$.
As $\binom{m-1}l=\binom ml/2$ and $m+1=1/3$ in $\F_p$,
\[
 f_{2l}=W/8,\qquad f_{2l+1}=3^{-C}W/8,\qquad
 P_m(l)=m^3D/4.
\]
Consequently $Q_m=0$ forces
$3(1+3^{-C})=8D=3$, which is impossible. Together with
the test for primes congruent to two modulo three, this eliminates
every mixed case for $A=3$ at $p\ge5$.
\end{proof}

\subsection{The exact uniform gain on both axes}\label{subsec:aedepth}

Write $\Xi_p(m)=\mathcal A-\mathcal R$ for $p\nmid m$.
We can evaluate this factor without division by $\kappa_p$.
We first sharpen the convergence bounds for this purpose.

\begin{lemma}\label{lem:aecut}
Fix an odd prime $p$, $p\nmid m$ and $h\ge1$. To compute
$\Xi_p(m)$ modulo $p^h$ one may truncate $\mathcal R$ at
$d<2h$ if $A=2$, and at $d<h$ if $A\ge3$.
In $\mathcal D$ one may truncate at $a<2h$. In $\mathcal V$
and $\mathcal U$ one may take $a=h-1$.
With $A$ fixed, each of $B,C$ can be left unchanged below $h$
and reduced above or at $h$ to the interval
$[h,h+(p-1)p^h)$ modulo $(p-1)p^h$.
\end{lemma}
\begin{proof}
In $\mathcal U,\mathcal V$ use the sign subdivision identities
and $F_j\equiv F_{h-1}\bmod p^h$ for $j\ge h-1$.
In $\mathcal R$ with $A\ge3$ use the bound $(A-2)d$.
For $A=2$ and $d\ge2h$ the expression at the start of the proof
of Theorem~\ref{th:aedigit} reduces to $m^3 X F_{h-1}(y)$
modulo $p^h$. Each half interval at scale $h-1$ contains
$(p-1)p^{d-h}/2$ points of exact denominator $p^d$, proving
vanishing of the whole contribution.

For $\mathcal D$, if $a\ge2h$ the same first-order expansion
as in Theorem~\ref{th:aedigit}, now modulo $p^h$, gives the
constant factor $mF_{h-1}$ on each interval at scale $h-1$,
times the weight
\[
 T(b)=w_b\big((B-2)H(\lfloor b/2\rfloor)+C H(b)\big).
\]
For every $i\ge1$ this weight has period $2p^i$ modulo $p^i$
and is invariant under $b\mapsto 2p^i-1-b$ modulo $p^i$.
Indeed a full unit reciprocal sum vanishes by reflection,
and $H(p^i-1-j)\equiv H(j)\bmod p^i$ for $0\le j<p^i$.
Hence all aligned blocks of $p^i$ indices have the same sum
modulo $p^i$. This sum is divisible by $p^{i-1}$:
the claim at $i=1$ is immediate, and at the next step add
$p$ blocks of equal residue at the preceding precision.
Each parent interval contains $p^{a-h+1}$ children and thus
$p^{a-2h+1}$ aligned blocks of length $p^h$. Their total
vanishes modulo $p^h$.

To justify the reduction of $B,C$, nonunit bases raised to
exponents at least $h$ vanish modulo $p^h$, and units are handled
by Euler's theorem. In $\mathcal R$ at a nonintegral argument,
the two possible powers of the denominator in $P_m(y)$ are
already absorbed by the first binomial to exponent $A$. This
argument applies at every finite stage and hence in the limit.
It also applies to $F_a$, whose factors in $U_i$ are units.
For $C_a$ with $a\ge1$ use
$C_a=F_{a-1}(U_a-1)/p^a$. A change in either exponent by
a multiple of $(p-1)p^h$ leaves $U_a$ unchanged modulo $p^{a+h}$,
because each varying base lies in $1+p^a\Z_p$ and raising to $p$
increases the precision by at least one by the binomial expansion.
This absorbs the division by $p^a$. The explicit coefficients
in $\Xi_p$ are also unchanged modulo $p^h$.
\end{proof}

\begin{theorem}\label{th:aedepth}
Suppose $A=2$ or $3$, $BC=0$ and $p$ is odd. Then
\[
 \min_{\substack{m\ge1\\p\nmid m}}v_p(\Xi_p(m))
 =\begin{cases}
 1,&\text{in the four rows of Theorem~\ref{th:aeaxes}},\\
 0,&\text{otherwise}.
 \end{cases}
\]
In the first case a minimizing multiplier can always be chosen
from $\{1,2\}$. Consequently the minimum of $v_p(Z_\infty(m))$
over all positive multipliers equals $v_p(\kappa_p)$ plus the
displayed quantity, with $v_p(0)=+\infty$.
\end{theorem}
\begin{proof}
Theorems~\ref{th:aedigit} and \ref{th:aeaxes} settle the second
case and give a lower bound of one in the first. Here are the
remaining finite computations, with all truncations specified.
Take $h=2$ in Lemma~\ref{lem:aecut}. For $s=p^d$ the contribution
to $\mathcal R$ at denominator $s$ can be computed modulo $p^2$
as the sum of
\[
 \frac{mu((A+B-2C)ms+(-A+B+4C)u)}{s^2} W(ms,u)
\]
for $0\le u\le ms$, excluding $p\mid u$ when $d>0$.
Indeed the first binomial absorbs $s^2$ in the denominator.
All subsequent nontrivial binomial ratios agree with one
modulo $p^2$ by Lemma~\ref{lem:aefinite} since $e\ge3$.
Use $d=0,1,2,3$ for $A=2$ and $d=0,1$ for $A=3$.

At scale $a$ put $n=p^am$, $j=\lfloor b/2\rfloor$ and compute
\[
 T_{a,b}=\binom{n-1}{j}^A\binom{n+j}{j}^B\binom bn^C
 \quad (0\le b<2n).
\]
Separating the powers of $p$ in the three products as in
\eqref{eq:decomplim} gives
\[T_{a,b}=(-1)^{A(j-\lfloor x_{a,b}\rfloor)} F_a(x_{a,b}).\]
Indeed at the midpoint the two relevant floors are $j,b$,
and the first product has sign $(-1)^j$ before removing
the $\lfloor x_{a,b}\rfloor$ factors with index divisible by
$p^a$. For $A=2$ sum
\[w_b(T_{a,b}-T_{a-1,\lfloor b/p\rfloor})/p^a\]
for
$a=0,1,2,3$, taking the previous array to be zero at $a=0$.
This gives $\mathcal D$. Sum $(-1)^b T_{1,b}$ for $\mathcal V$.
For $A=3$ the two signs cancel, so $\mathcal U$ is the sum of
$T_{1,b}$. The subtractions before division can be made over
the integers.

In the table below the exponent pair starts at $(B_0,C_0)$.
Increase its positive entry by $j p(p-1)$, starting at $j=0$,
one step per listed pair. The origin occurs only once.
For initial exponent one include the extra representative at
$j=p$, since reduction in Lemma~\ref{lem:aecut} starts at two.
Each pair records $(\Xi_p(1)/p,\Xi_p(2)/p)$ modulo $p$.
\[
\begin{array}{cccl}
 p&A&(B_0,C_0)&\text{successive pairs}\\ \hline
 5&2&(1,0)&(4,4),(0,1),(1,3),(2,0),(3,2),(4,4)\\
 7&3&(0,3)&(2,6),(4,4),(6,2),(1,0),(3,5),(5,3),(0,1)\\
 3&2&(0,1)&(2,1),(0,2),(1,2),(2,2)\\
 3&2&(0,2)&(1,1),(0,1),(2,1)\\
 3&3&(0,0)&(2,1)\\
 3&3&(0,3)&(0,1),(1,1),(2,1)\\
 3&3&(0,6)&(0,1),(2,1),(1,1)\\
 3&3&(3,0)&(1,1),(2,1),(0,1)\\
 3&3&(6,0)&(1,1),(0,1),(2,1)
\end{array}
\]
The file \texttt{second\_digit.py} reproduces the table.
Every pair has a nonzero component. This proves the upper bound
of one. The assertion about $Z_\infty$ follows from
Theorem~\ref{th:limitfactor} and
$Z_\infty(p^jm)=p^{3j}Z_\infty(m)$.
\end{proof}

\section{Quantitative convergence and the least defect over all multipliers}
\label{sec:fm}

The factorization in Theorem~\ref{th:limitfactor} allows us to
compute the ideal generated by the limiting differences when the
exponents are fixed and the multiplier varies. We first sharpen
the error term for $A\ge4$. The exponent $A$ matters because an
index prime to $p$ then contributes at least $Ar$ digits before
normalization. For $A=2,3$ the additional terms in
Theorem~\ref{th:limitfactor} require separate treatment.

\subsection{A remainder after the cubic term}

Use the conventions
\[
 \delta_p=\begin{cases}4&p=2,\\1&p=3,5,\\0&p\ge7,\end{cases}
 \qquad
 \eta_p=\begin{cases}2&p=2,\\1&p=3,\\0&p\ge5.\end{cases}
\]
Thus $v_p(\kappa_p)\ge2-\eta_p$. We write $O(p^a)$ for a
quantity in $p^a\Z_p$.

\begin{lemma}\label{lem:fmjac}
Let $H=K+N$ with $K,N>0$, put $s=\min(v_p(K),v_p(N))$ and
$e=v_p(HKN)$. Suppose $s\ge1$ for odd primes and $s\ge2$ at two.
Then
\[
 J_p(H,K)=1-\kappa_p HKN/p^2+O(p^{e+2s-\delta_p}).
\]
\end{lemma}

\begin{proof}
By symmetry let $v_p(K)=s$. Write
$T_i(M)=\sum_{0<j<M}^{*}j^{-i}$ and $P=p^s$.
Set $\epsilon=\ind_{\{p\le 5\}}$ and $\tau=\ind_{\{p=2\}}$.
If $P\mid M$, then
\[
 v_p(T_4(M))\ge s-\epsilon,\qquad
 v_p(T_3(M))\ge 2s-\epsilon-\tau .
\]
For the first bound the full-block estimate gives $s-1$. When
$p\ge7$ there is a unit $u$ with $u^4\not\equiv1\bmod p$, since
a polynomial of degree four cannot have $p-1$ roots. Multiplying
the unit classes modulo $P$ by $u$ permutes them. The sum over
one block is therefore zero modulo $P$, and so is the sum over
every whole number of blocks. For the second bound reflect
$j$ to $M-j$ and use
\[
 2T_3(M)=-3M T_4(M)+O(p^{2s}).
\]

For each block translated by $bP$, expand the inverse square to
obtain
\begin{align*}
 \sum_{0<j<P}^{*}(j+bP)^{-2}-T_2(P)
 &=-2bP T_3(P)+3b^2P^2T_4(P)\\
 &\quad-4b^3P^3T_5(P)+O(p^{4s}).
\end{align*}
The right side has valuation at least $3s-\epsilon$, since
the factor two restores the digit lost in reflection at two.
On summing over $0\le b<p$ we gain one further digit for odd
primes. Indeed $\sum b$ and $\sum b^3$ are divisible by $p$, and
$3\sum b^2=p(p-1)(2p-1)/2$ is divisible by $p$ there. Thus
\[
 v_p(L_{s+1}-L_s)\ge 2s+1-\epsilon-\tau,
 \qquad
 T_2(K)=(K/p)L+O(p^{3s-\epsilon-\tau}).
\]
For the second formula, summing the translated blocks first gives
$(K/P)T_2(P)$ with error $O(p^{3s-\epsilon})$. Substitute
$T_2(P)=p^{s-1}L_s$ and telescope the first bound.

Put $z_j=(j(K-j))^{-1}$, taking one unit representative for each
pair $j,K-j$ in $0<j<K$. There is no unit fixed by reflection
under the hypotheses of the lemma. Write $Q=\sum z_j$. Extending
the sum to both representatives and expanding gives
\begin{align*}
 2Q&=-T_2(K)-K T_3(K)-K^2 T_4(K)+O(p^{3s}),\\
 Q&=-KL/(2p)+O(p^{3s-\epsilon-2\tau}).
\end{align*}
In particular $v_p(Q)\ge s-\eta_p$. To bound the quadratic
coefficient in $\prod_j(1+HN z_j)$, use
\[
 2\sum_j z_j^2\equiv T_4(K)\pmod{p^s},\qquad
 \sum_{i<j}z_i z_j=\tfrac12\left(Q^2-\sum_j z_j^2\right).
\]
For odd primes $2(s-\eta_p)\ge s-\epsilon$. At two
$2(s-2)\ge s-2$ since $s\ge2$. It follows that the quadratic
coefficient has valuation at least $s-\epsilon-2\tau$.
Since $v_p(HN)=e-s$ and $e\ge3s$, the linear error and the
quadratic term have respective valuations at least
\[
 e+2s-\epsilon-2\tau,\qquad
 2(e-s)+s-\epsilon-2\tau\ge e+2s-\epsilon-2\tau .
\]
Higher terms have valuation at least $3(e-s)\ge e+2s$.
The linear main term is $-HNKL/(2p)=-\kappa_p HKN/p^2$.
As $\delta_p\ge\epsilon+2\tau$, this proves the lemma.
\end{proof}

\begin{theorem}\label{th:fmrate}
For $A\ge4$, $B,C\ge0$, and all $r,m\ge1$ one has
\[
 D_r(m)=p^{3r-2}Z_\infty(m)+O(p^{M_p(r)}),\qquad
 M_p(r)=
 \begin{cases}
  \min(Ar,5r-\delta_p),&p>2,\\
  \min(Ar,5r)-4,&p=2.
 \end{cases}
\]
In particular the error after normalization has valuation at least
$M_p(r)-3r+2$. This bound increases with $r$ for every fixed $A$.
\end{theorem}

\begin{proof}
Suppose first $p\nmid m$. Write $n=p^rm$. Indices $k$ prime to
$p$ contribute $O(p^{Ar})$ by
$\binom nk=(n/k)\binom{n-1}{k-1}$. At the remaining indices put
$y=k/p^r$, let $p^d$ be its exact denominator and put $s=r-d$.
The valuation of the lower weight
$W_-=W(p^{r-1}m,p^{r-1}y)$ is at least $Ad$. Omit identically
zero terms, and omit a binomial quotient if its exponent is zero
or an argument is at an endpoint.

Assume $s\ge1$ at an odd prime or $s\ge2$ at two. The three
triples $(H,K,N)$ used for the Jacobsthal quotients are
\[
 (n,k,n-k),\qquad(n+k,k,n),\qquad(2k,n,2k-n).
\]
Each has minimum valuation at least $s$ and product valuation at
least $r+2s$. By Lemma~\ref{lem:fmjac} the quotient of the two
weights therefore satisfies
\[
 J-1=-\kappa_p p^{3r-2}P_m(y)+O(p^{r+4s-\delta_p}).
\]
Indeed every individual difference from one has valuation at
least $r+2s-\eta_p$ because $2s+\eta_p\ge\delta_p$.
Products of at least two such differences have valuation at least
$2r+4s-2\eta_p\ge r+4s-\delta_p$. The sum of the three linear
terms uses the two coefficients of $P_m$ from
Section~\ref{sec:arithlimit}. On multiplying by $W_-$, the error
has valuation at least
\[
 Ad+r+4s-\delta_p=5r+(A-4)d-\delta_p.
\]

At successive higher heights the same quotient estimates improve,
so $W_\infty(m,y)-W_-=O(p^{Ad+r+2s-\eta_p})$.
The linear main term before multiplication has valuation at least
$r+2s-\eta_p$. Replacing $W_-$ by $W_\infty$ therefore costs at
least $Ad+2r+4s-2\eta_p$ digits, also sufficient.

At two with $s=1$ we use only the divisibility of the two weights
by $2^{A(r-1)}$. The full quotients are odd, including when the
sign in the small-scale Jacobsthal formula is negative. Hence the
difference has valuation at least $A(r-1)+1$. The corresponding
limiting term has valuation at least
$3r-2+(A-2)(r-1)=A(r-1)+r$. Both are at least $M_2(r)$.

Finally the omitted denominators $d\ge r$ in the limiting formula
contribute terms of valuation at least
\[
 3r-\eta_p+(A-2)d\ge (A+1)r-\eta_p\ge M_p(r).
\]
This estimate uses $v_p(P_m(y))\ge-2d$ and the bound $Ad$ on
the limiting weight. Since $\mathcal A=0$ for these exponents,
summing proves the formula for unit multipliers. Replacing $m$
by $p^j m$ replaces $D_r(m)$ by $D_{r+j}(m)$ and multiplies the
limit by $p^{3j}$. The bound follows from monotonicity of $M_p$.
\end{proof}

\subsection{Two test multipliers in residue characteristic at least five}

Put
\[
 D=A+3B,\qquad E=B+C,\qquad
 \Theta(m)=\mathcal A-\mathcal R\quad(p\nmid m).
\]
Here $D$ without a subscript is a linear combination of exponents.
Write $v=v_p$, with $v(0)=+\infty$, and let
\[
 \nu_p=\min_{m\ge1,\,p\nmid m} v(\Theta(m)).
\]
The relevant change of basis for the cubic is
\begin{align}
 P_m(y)&=D\,my(m-y)+2E\,my(2y-m).
 \label{eq:fmbasis}
\end{align}
Indeed the coefficients of $m^2y$ and $my^2$ are $D-2E=A+B-2C$
and $-D+4E=-A+B+4C$, respectively.

\begin{theorem}\label{th:fmminimum}
Let $A\ge4$. For every $p\ge5$, and also for $p=3$ when $B=0$,
\[
 \nu_p=\min\{v_p(\Theta(1)),v_p(\Theta(2))\}
       =\min\{v_p(A+3B),v_p(B+C)\}.
\]
Consequently, with $w=v_p(\kappa_p)$,
\[
 \min_{m\ge1} v_p(Z_\infty(m))=w+\nu_p .
\]
For fixed $p$ in this range and any $h\ge0$, the limiting
differences for all multipliers vanish modulo $p^h$ if and only
if those at multipliers one and two do.
\end{theorem}

\begin{proof}
Set $a=\min(v(D),v(E))$. By \eqref{eq:fmbasis} every term of
$\mathcal R$ with denominator $p^d$ has valuation at least
$a+(A-2)d$. We may therefore divide the second factor by
$p^a$ and discard every nonintegral argument modulo $p$.
No division by $\kappa_p$ is needed. Since
$W_\infty(m,q)\equiv W(m,q)\bmod p$ for integral $q$, we obtain
\[
 p^{-a}\Theta(m)\equiv-\sum_{q=0}^m
   m q\left(D'(m-q)+2E'(2q-m)\right)W(m,q)\pmod p,
\]
where $(D',E')=p^{-a}(D,E)$. At the endpoint $q=m$, $W(m,m)=\binom{2m}{m}^E$. For $m=2$
the interior weight is $W(2,1)=2^A3^B$ and the coefficient of
$E'$ vanishes there. Thus
\begin{align*}
 p^{-a}\Theta(1)&\equiv-2E'2^E\pmod p,\\
 p^{-a}\Theta(2)&\equiv-2D'2^A3^B-16E'6^E\pmod p.
\end{align*}
If $E'$ is a unit the first test succeeds. Otherwise $D'$ is a
unit and $3^B$ is a unit by hypothesis, so the second test succeeds.
This proves the minimum. For a general multiplier $p^j m$ with
$p\nmid m$, the limiting difference is $p^{3j}\kappa_p\Theta(m)$.
The minimum and the assertion at finite precision follow,
including the case $\kappa_p=0$.
\end{proof}

\begin{corollary}\label{cor:fmheight}
Under the hypotheses of Theorem~\ref{th:fmminimum}, suppose
$w<\infty$. Whenever
\[
 \min\{(A-3)r,2r-\delta_p\}>w+\nu_p-2 ,
\]
the least valuation of $D_r(m)$ over all $m\ge1$ equals
$3r-2+w+\nu_p$ and is attained at $m=1$ or $2$.
For $p\ge5$ the following statements are equivalent, without
any finiteness hypothesis on $w$.
\begin{enumerate}
\item For all $r,m\ge1$, $p^{3r+1}\mid D_r(m)$.
\item At height one, $p^4$ divides both $D_1(1)$ and $D_1(2)$.
\item Either $p$ is a Wolstenholme prime, or
$p\mid A+3B$ and $p\mid B+C$.
\end{enumerate}
\end{corollary}
\begin{proof}
The strict inequality says that $M_p(r)>3r-2+w+\nu_p$.
Apply Theorem~\ref{th:fmrate} and choose a minimizing multiplier
from Theorem~\ref{th:fmminimum}. For the equivalence observe that
$M_p(r)\ge3r+1$ for every $p\ge5$, $A\ge4$ and $r\ge1$.
Consequently the first two statements are both equivalent to
$w+\nu_p\ge3$. The characterization by the central binomial
coefficient in Section~\ref{sec:arithlimit} gives the last statement.
\end{proof}

Thus, within this range of exponents, the extra digit at every
height has two sources. It can arise from the common prime factor,
or from two simultaneous linear congruences on the exponents.
For example at $p=5$ the triple $(7,1,4)$ has $D=10$, $E=5$.
It gains one digit for every multiplier and height, although $5$
is not a Wolstenholme prime. The minimum equals $3r+1$ for
$r\ge2$ by the displayed strict inequality.

\begin{corollary}\label{cor:fmmultidigit}
Let $p\ge5$, $A\ge4$ and $h\ge1$. Put
\[
 R=\max\left\{\left\lceil\frac{h}{A-3}\right\rceil,
               \left\lceil\frac{h+\delta_p}{2}\right\rceil\right\}.
\]
The following conditions are equivalent.
\begin{enumerate}
\item For every $m\ge1$ and $r\ge R$, one has
$p^{3r+h}\mid D_r(m)$.
\item At the single height $R$ one has
$p^{3R+h}\mid D_R(1)$ and $p^{3R+h}\mid D_R(2)$.
\item $v_p(\kappa_p)+\min(v_p(A+3B),v_p(B+C))\ge h+2$.
\end{enumerate}
To require the same precision at \emph{all} heights, it suffices
to adjoin to the second condition the finite tests
\[
 1\le r<R,\qquad 1\le m<p^{2r+h},\qquad
 p^{3r+h}\mid D_r(m).
\]
In particular, if $p\ge7$ and $A\ge5$, then two extra digits at
every height and multiplier are equivalent to the two congruences
$D_1(1)\equiv D_1(2)\equiv0\bmod p^5$.
\end{corollary}
\begin{proof}
By construction $(A-3)R\ge h$ and $2R-\delta_p\ge h$.
Thus $M_p(r)\ge3r+h$ for $r\ge R$. Theorem~\ref{th:fmrate}
changes each condition at these heights into divisibility of
$Z_\infty(m)$ by $p^{h+2}$. Theorem~\ref{th:fmminimum} gives
the equivalence, including when $\kappa_p$ vanishes. At each
smaller height, the prefix argument of
Theorem~\ref{th:limitUniform} with precision $K_r=3r+h$
only uses multipliers $m<p^{K_r-r}=p^{2r+h}$. Finally $R=1$
for $h=2$, $A\ge5$ and $p\ge7$.
\end{proof}

\subsection{The first obstruction at three}

The factor $3^B$ in the second test explains why prime three
needs a separate argument for $B>0$. We give a sharp lower bound
and specify the only possible cancellation at its first digit.

\begin{proposition}\label{prop:fmthree}
Suppose $p=3$, $A\ge4$ and $B>0$. Put
\[
 t=\min(B,C+1,A-2),\qquad a=v_3(D),\qquad b=v_3(E),\qquad
 u=\min(b,a+t).
\]
Then $\nu_3\ge u$. Equality holds, witnessed by one of
$m=1,2,4$, except precisely when
\begin{equation}\label{eq:fmres}
 A-2<\min(B,C+1),\qquad b=a+A-2,\qquad
 2(E/3^b)(-1)^E+2(D/3^a)\equiv0\pmod3 .
\end{equation}
In that case $\nu_3\ge u+1$.
\end{proposition}

\begin{proof}
For unit $m$ write
\[
 Y(m)=\sum_y my(m-y)W_\infty(m,y),\qquad
 J(m)=2\sum_y my(2y-m)W_\infty(m,y),
\]
so $\Theta(m)=-D Y(m)-E J(m)$. Both sums range over the same arguments as $\mathcal R$. Every
nonintegral term in either sum has valuation at least $A-2$.

We claim $v_3(Y(m))\ge t$. Consider a nonzero integral summand
at $0<q<m$. If $\binom mq$ or $\binom{m+q}q$ is divisible by
three, the weight already supplies $A$ or $B$ digits. Otherwise
each ternary digit $q_i$ satisfies $q_i\le m_i$ and $m_i+q_i\le2$
by Lucas' theorem. Thus $q_i\le1$, so doubling $q$ has no carries.
At the first digit with $q_i<m_i$, necessarily $q_i=0$.
It follows that $\binom{2q}m$ is zero modulo three. Moreover
the units digit of $q$ is either zero or that of $m$, so
$3\mid q(m-q)$. The combined cost is at least $C+1$,
also valid if $C=0$. This proves the claim and the lower bound
for $\nu_3$.

If $b<a+t$, use $J(1)\equiv2\cdot2^E\bmod3$. In the remaining
cases $b\ge a+t$. At $m=2$, the only integral interior term
of $Y$ is $2\cdot2^A3^B$ up to a unit congruent to one modulo
three, and $J(2)\equiv0\bmod3$ because $E>0$. There is no
contribution of valuation $A-2$ from denominator three at $m=2$
when $C>0$. Indeed for $y=k/3$ in $[1,2)$ the two candidates
$k=4,5$ both give $3\mid\binom{6+k}k$. If $C=0$, then
$t\le1<A-2$. Hence $t=B$ gives equality, including ties with
the other two costs.

Suppose next $t=C+1<B$ and $C+1\le A-2$. At $m=4$ the term
$q=3$ contributes
\[
 4\cdot3\cdot 4^A35^B15^C
\]
to $Y$ up to a unit congruent to one modulo three. Its valuation
is $C+1$. The term $q=2$ costs at least $A$. The term $q=1$
vanishes if $C>0$, and if $C=0$ it gives the same residue after
division by three as $q=3$, since $5\equiv35\bmod3$. Therefore
the integral interior contribution is nonzero at the required
precision. We must separate it from the endpoint in $J$ and
the possible denominator-three term of $Y$.

For this purpose assume $C>0$ and compute the first digit of
the denominator-three contribution for all unit $m$. Write
$k=3j+v$, $v=1,2$. For $y=k/3$ to attain valuation $A-2$ in
$Y$, the following three binomials must be units:
\[
 \binom{m-1}j,\quad\binom{m+j}j,\quad
 \binom{2j+\lfloor2v/3\rfloor}m .
\]
Indeed the first arises by dividing $\binom{3m}k$ by three
and applying Lucas to $(m/k)\binom{3m-1}{k-1}$, while the
other two follow directly from Lucas. If $m_0=2$, then
$j_0=0$ by the middle condition, contradicting the last one.
If $m_0=1$, then $j_0=0$ by the first condition and $v=2$ by
the last. Above the units digit we have $j_i\le m_i$ and
$j_i+m_i\le2$. No carries are possible in $2j+1$.
The last condition forces $m_i=j_i\in\{0,1\}$ there.
Thus the only possibility is that every digit of $m$ is zero
or one and $k=3m-1$. Conversely these conditions suffice.
Denote the number of ones by $z$.

At this index $\binom{3m}{3m-1}/3=m\equiv1\bmod3$. The two
other binomials reduce to $2^{z-1}$ each, because their higher
digits are those of $2m-1$ over $m-1$ or $m$. The polynomial
$9my(m-y)=mk(3m-k)$ reduces to $2$. For such $m$ the only
unit integral weight is the endpoint $q=m$, by the preceding
digit argument and $C>0$. Thus, writing $Y_{\mathrm{frac}}$
for the nonintegral part of $Y$, we have
\[
 3^{2-A}Y_{\mathrm{frac}}(m)\equiv2(-1)^{(z-1)E},
 \qquad J(m)\equiv 2(-1)^{zE}\pmod3 .
\]
At every other unit $m$, both displayed residues vanish.
Indeed the endpoint weight there has a carry in $m+m$.

It follows that the endpoint of $J$ and the first possible
fractional digit of $Y$ at $m=4$ are the corresponding residues
at $m=1$ multiplied by $(-1)^E$. If the test at one has already
succeeded there is nothing to prove. Otherwise these contributions
still cancel at four, leaving the nonzero integral interior digit.
For $C=0$ in this step the fractional digit lies above the
required precision. Also $Y(1)$ has no integral interior term,
so failure at one forces $b>u$. This completes the case
$t=C+1<B$.

Finally if $t=A-2<\min(B,C+1)$, then $C>0$ and all integral
interior terms of $Y$ cost strictly more than $t$. The two
displayed residues therefore give all possible contributions
at valuation $u$. They cancel at one exactly under
\eqref{eq:fmres}, and then cancel simultaneously for every
unit multiplier. This proves the proposition.
\end{proof}

\subsection{Binary bounds and the exact minimum for Franel numbers}

For $p=2$ retain the notation $Y,J$ from the proof of
Proposition~\ref{prop:fmthree}. We can use it for $A\ge3$,
because $\mathcal A=0$ also for the binary case $A=3$.

\begin{proposition}\label{prop:fmbinary}
Let $A\ge3$ and $E=B+C>0$. Put
\[
 y_0=\min(A-2,1+B+2C),\qquad j_0=\min(1+E,J_*),\qquad
 J_*=\begin{cases} A+1&C=0,\\2A-2&C>0.\end{cases}
\]
For odd $m$, $v_2(Y(m))\ge y_0$ and $v_2(J(m))\ge j_0$.
The minimum for $Y$ is attained at $1$ or $3$. The minimum
for $J$ is attained at $1$ if $1+E<J_*$ or if
$1+E>J_*$ and $C>0$. Consequently
\[
 \nu_2\ge\min\{v_2(D)+y_0,\ v_2(E)+j_0\}.
\]
There is equality if the first entry is strictly smaller, or if
the second is strictly smaller and the stated test for $J$ applies.
\end{proposition}

\begin{proof}
First take an integer $0<q<m$. A carry in adding $q$ to $m-q$
costs at least $A$ digits through the weight. If there is no carry,
the one bits of $q$ are a proper subset of those of $m$.
At least one carry occurs in $m+q$ since $q>0$. If $C>0$
we may restrict to $2q\ge m$. Then $q$ contains the highest bit
of $m$, since the sum of all lower bits of $m$ is less than
$m/2$. When subtracting $m$ from $2q$, a borrow occurs at bit
zero. Choose a missing bit $i$ of $q$ among the one bits of $m$,
and let $j>i$ be the next one bit of $m$. Then bit $j-1$ of
$q$ is zero, so bit $j$ of $2q$ is zero and a second borrow
occurs there. Thus the weight has valuation at least $B+2C$
in the carry-free case, also when $C=0$. The factor $mq(m-q)$
is even. This proves the asserted bound on the integral part of
$Y$. The endpoint makes no contribution to $Y$.

For $J$ the integer $q=m$ contributes
$2m^3\binom{2m}m^E$ times an odd unit, of valuation at least
$1+E$. At any $0<q<m$, if $q$ is odd then $m+q$ has a carry
and the subtraction of $m$ from $2q$ has a borrow whenever that
binomial is used. If $q$ is even, a carry in $m+q$ yields the same
bound. Otherwise $q$ and $m$ have disjoint one bits. Each one
bit of $q$ causes a borrow in subtracting $q$ from $m$, so the
first binomial costs at least $A$ digits. For $C>0$ it costs
at least $2A$, since a single one bit of $q$ strictly below
the leading bit of the odd integer $m$ would give $2q<m$.
Together with the even factor in $J$, this proves the asserted
bound on its integral part.

Now take a nonintegral $y=u/2^d$ in lowest terms. The cost in
$Y$ is at least $(A-2)d$. In $J$ it is at least $(A-2)d+2$
for $d\ge2$, while for $d=1$ the coefficient is $mu(u-m)$,
of valuation at least one. For $d=1$ and $C>0$, a nonzero term
of $J$ in fact costs at least $A+1+\min(A,E)$ digits.
To see this, write $u=2j+1$. If $\binom{2m}u$ has valuation
at least two the bound follows. Otherwise $j$ is a bitwise
subset of $m-1$ by applying Lucas' theorem to
$\binom{2m-1}{u-1}$. As $m$ is odd, $j$ is even and its one
bits occur in $m$. The case $j=0$ implies $m=1$ because
$u\ge m$, and then the coefficient vanishes. For $j>0$,
$2m+u$ has a carry. Also $\binom um$ is even, since at the
lowest positive bit position occupied by $m$ the preceding bit
of $j$ is zero. These two binomials cost at least $B+C$ digits.
This completes the lower bounds.

For attainment, $Y(1)$ has valuation exactly $A-2$ from the
sole half-integer $y=1/2$ with weight $2^A3^B$ times an odd
unit. If $1+B+2C<A-2$, use $m=3$. The interior argument $q=2$
has weight $3^A10^B4^C$ times an odd unit. The other interior
argument $q=1$ vanishes if $C>0$ and costs $1+2B$ digits in
$Y$ if $C=0$, strictly more than $1+B$ because $E>0$.
For $J(1)$, the endpoint has valuation $1+E$ and the
half-integer term vanishes. If $C>0$ the unique nonzero
quarter-denominator term is $y=3/4$, of valuation
$2A-2$ since the first weight at this argument is
$4^A35^B15^C$. All higher denominators cost more.
This proves the specified tests. The consequences for $\nu_2$
follow from $\Theta=-DY-EJ$.
\end{proof}

\begin{corollary}\label{cor:fmfranel}
For generalized Franel numbers, $B=C=0$, $A\ge3$, the exact
minimum is
\[
 \nu_p=\begin{cases}
 v_p(A),&p>2,\\
 v_2(A)+\min(2,A-2),&p=2 .
 \end{cases}
\]
For every fixed $A\ge3$ and odd prime the vanishing of all
limiting differences, as $m$ varies, is equivalent to
$L_p(3,\omega^{-2})=0$. For $A=3$ one may use the single
multiplier $m=1$, and for $A\ge4$ one may use $m=2$.
\end{corollary}
\begin{proof}
For odd $p$ and $A\ge4$ use Theorem~\ref{th:fmminimum}. For
$A=3$ at an odd prime, $P_m(y)=3my(m-y)$ so that all the
terms of $\mathcal R$ are divisible by $3$ in $\Z_p$.
At $m=1$ the two integral arguments give zero, and every
other term has valuation at least $v_p(3)+1$. The two half
intervals at scale zero have $F_0=1$ and both signs in
$\mathcal U$ equal to one. Subdivision preserves their signs
in the sum and $F_a\equiv F_0\bmod p$. Thus
$\mathcal U\equiv2\bmod p$ at $m=1$, and
$\mathcal A=3\mathcal U/4$ realizes the required valuation.
The vanishing assertions follow by the factorization.

At two we have $\Theta=-A Y$. The nonintegral terms of $Y$
cost at least $A-2$ digits, with equality at $m=1$ because
of $y=1/2$. The integral arguments $q$ and $m-q$ for odd $m$
have equal weights and equal polynomial factors. Each factor
$mq(m-q)$ is even, so every pair costs at least two digits.
For $A\ge5$ take $m=3$. The two interior arguments give
$12$ times the same odd limiting weight, hence exactly two
digits. This proves the binary minimum as well.
\end{proof}

\section{Higher orders for factorial sums on rational polytopes}
\label{sec:factorialcone}
For context on periods and supercongruences see
Rosen~\cite{RosenFinite}. Furusho and Jarossay~\cite{FJHarm}
give formulas for $p$-adic multiple zeta values using binomial
multiple harmonic sums. Our calculation below uses the logarithm of
a factorial quotient and tracks the resulting elementary symmetric
combinations of odd orders. We now allow any finite number of
summation indices. An extra
divisibility hypothesis on the terms of exact denominator $p^d$
will make the expansion uniform as the number of points grows.
It holds for a large class of sums containing high powers of
binomials. It deliberately leaves the delicate endpoints of powers
two and three to Sections~\ref{sec:limitAll} and \ref{sec:arithlimit}.

Let $\Pi$ be a bounded closed rational polytope in $\mathbb R^b$.
Use integral linear forms $l_i(n,\boldsymbol k)$, nonnegative
on the cone $\boldsymbol k\in n\Pi$, $n\ge0$, and integers $c_i$.
Assume the balance condition $\sum_i c_i l_i=0$ and set
\begin{align*}
 W(n,\boldsymbol k)&=\prod_i l_i(n,\boldsymbol k)!^{c_i},&
 S(n)&=\sum_{\boldsymbol k\in n\Pi\cap\Z^b}W(n,\boldsymbol k),\\
 T_j(m,\boldsymbol y)&=\sum_i c_i l_i(m,\boldsymbol y)^j .
\end{align*}
Throughout this section $W$ and $S$ refer to these more general
weights. Fix a prime $p$ and an integer $m\ge1$. Partition
$m\Pi\cap\Z[1/p]^b$ into sets $Y_d$ by the least nonnegative $d$
such that $p^d\boldsymbol y$ is integral. Our hypothesis, for an
integer $a\ge4$, is
\begin{equation}\label{eq:conemargin}
 v_p\big(W(p^d m,p^d\boldsymbol y)\big)\ \ge\ ad
 \qquad(d\ge0,\ \boldsymbol y\in Y_d).
\end{equation}
For example, take any product of integral factorial ratios times
$\prod_{i=1}^b\binom n{k_i}^{a}$ on a polytope in the unit cube.
An index of exact denominator $p^d$, $d>0$, has at least one
component $k_i$ prime to $p$. The identity
$\binom{p^dm}{k_i}=(p^dm/k_i)\binom{p^dm-1}{k_i-1}$ proves the
bound. One may likewise use the $a$th power of a multinomial on
the standard simplex, by first choosing such a component.

\subsection{Logarithm of a balanced quotient}
We use a normalized logarithm of Morita's $p$-adic gamma
function~\cite{MoritaIV}. For the log gamma expansion compare
Diamond~\cite[Theorem~10]{DiamondLog}. We derive the coefficients
to track the powers of $p$ and the sign at two. For odd $j\ge3$ put
\[
 \ell_{p,j}=\frac{1}{j-1}\lim_{t\to\infty}
        p^{-t}\sum_{0<u<p^t}^{*} u^{1-j}.
\]
The proof of Lemma~\ref{lem:threeL} establishes existence and gives
$v_p(\ell_{p,j})\ge-1-v_p(j-1)$. For odd $p$ it also yields
\begin{equation}\label{eq:allL}
 \ell_{p,j}=L_p(j,\omega^{1-j}).
\end{equation}
Indeed replace $-2$ there by $1-j$ and use
$k_i=(p-1)p^i+1-j$ tending to $1-j$. The unit moments of
exponent $k_i$ tend, after taking the block limit, to the limit
of $-k_iL_p(1-k_i,\omega^{1-j})$. Uniform convergence in the
exponent allows the two limits to commute. This proves
\eqref{eq:allL}, also for the trivial character, since $j\ne1$.

For a positive multiple $H$ of $p$, define
\[
 g(H)=\log_p\left(
 \prod_{0<u<H}^{*}u\,\big/\,((p-1)!)^{H/p}\right),\qquad g(0)=0 .
\]
The ratio lies in $1+p\Z_p$ since each complete block of
units has product $(p-1)!$ modulo $p$. Extend the logarithm to
units by killing roots of unity. With Morita's convention
$\Gamma_p(H)=(-1)^H\prod_{0<u<H}^{*}u$ this gives
\[
 g(H)=\log_p\Gamma_p(H)-\frac Hp\log_p((p-1)!).
\]
In particular the sign at two disappears under the logarithm
and must be restored when one exponentiates.
Splitting into blocks of length $p$ gives the convergent series
\[
 g(X)=\sum_{v=1}^{p-1}\sum_{i\ge1}
       \frac{(-1)^{i-1}p^i}{i v^i}\,P_i(X/p),
 \qquad P_i(N)=\sum_{j=0}^{N-1} j^i .
\]
To justify this as a restricted series in $X/p$, expand the
power $j^i$ in falling factorials with integral Stirling coefficients.
The sum of the falling factorial of order $k$ is the falling
factorial of order $k+1$ evaluated at $N$, divided by $k+1$.
Consequently the coefficient valuations of the $i$th contribution
are at least $i-\lfloor\log_p i\rfloor-\lfloor\log_p(i+1)\rfloor$,
which tends to infinity.

For positive integral $X$ divisible by $p$, translation of a full
block gives
\[
 g(X+p^t)-g(X)-g(p^t)
   =\sum_{0<u<p^t}^{*}\log_p(1+X/u).
\]
Both sides have restricted expansions on $p\Z_p$ and coincide
there by continuity. Divide by $p^t$ and pass coefficientwise to
the limit. On the left this gives $g'(X)-g'(0)$, by the convergent
Taylor expansion in $X/p$. On the right the coefficient of $X^i$
is $(-1)^{i-1}\lim_t M_t(-i)/i$ in the notation of
Lemma~\ref{lem:threeL}. For odd $i$, reflection $u\mapsto p^t-u$
makes this limit zero. In detail, adding the two expansions for
the unnormalized sum gives a multiple of
$p^t\sum^*u^{-i-1}$ modulo $p^{2t}$, of valuation at least $2t-1$.
Division by $2p^t$ still gives a quantity tending to zero.
For even $i$ integrate the coefficient of $X^i$ and put $j=i+1$.
We have proved
\[
 g(X)=g'(0)X-\sum_{\substack{j\ge3\\j\ {\rm odd}}}
                   \frac{\ell_{p,j}}j X^j .
\]

For $\boldsymbol y\in Y_d$ abbreviate
$W_s=W(p^s m,p^s\boldsymbol y)$ for $s\ge d$.
Removing multiples of $p$ from each factorial in $W_s$ cancels
all powers of $p$ by balance. For $s>d$, the quotient $W_s/W_{s-1}$
is a unit. The powers of $(p-1)!$ and the linear term in $g$
cancel for the same reason. Hence
\begin{equation}\label{eq:logcone}
 \log_p(W_s/W_{s-1})=-\sum_{\substack{j\ge3\\j\ {\rm odd}}}
       \frac{\ell_{p,j}}j p^{sj}T_j(m,\boldsymbol y).
\end{equation}
For odd $p$ the quotient is one modulo $p$ by the complete blocks.
At two it is one modulo four already for $s-d\ge2$.
The two odd residues in every block of four have product $-1$
modulo four, and the combined sign is
$(-1)^{\sum_i c_i p^s l_i(m,\boldsymbol y)/4}=1$ by balance.
In those ranges the logarithm uniquely determines the quotient.
The right side tends to zero as $s\to\infty$, since
$v_p(T_j)\ge-jd$ and $v_p(\ell_{p,j}/j)\ge-1-v_p(j(j-1))$.
Thus $W_\infty(m,\boldsymbol y)=\lim_s W_s$ exists and retains
the valuation of $W_d$.

\subsection{Uniform expansion after summation}
Define polynomials in the forms $l_i$ by the formal identity
\begin{equation}\label{eq:conecoeff}
 \sum_{n\ge0}E_n(m,\boldsymbol y)X^n
  =\exp\left(\sum_{\substack{j\ge3\\j\ {\rm odd}}}
       t_{p,j} T_j(m,\boldsymbol y)X^j\right),
 \qquad t_{p,j}=\frac{p^j\ell_{p,j}}{j(1-p^j)} .
\end{equation}
The index set of possible nonzero terms is
$\mathcal I=\{0,3,5,6,7,8,\ldots\}$, the additive semigroup
generated by the odd integers at least three. We include $0$.
For every odd $j\ge3$,
\[
 v_p(t_{p,j})\ge j-1-v_p(j(j-1))\ge1 .
\]
For the last inequality only one of $j,j-1$ can be divisible
by $p$ and $\lfloor\log_2 j\rfloor\le j-2$. The factorial in
each exponential coefficient therefore costs at most the valuation
already supplied by the powers of $t_{p,j}$. Homogeneity gives
\begin{equation}\label{eq:conebound}
 v_p(E_n(m,\boldsymbol y))\ge-nd \qquad(\boldsymbol y\in Y_d).
\end{equation}

\begin{theorem}\label{th:cone}
Under \eqref{eq:conemargin} the following coefficients exist in $\Z_p$
for $0\le n<a$.
\[
 C_n(m)=\sum_{d\ge0}\ \sum_{\boldsymbol y\in Y_d}
             W_\infty(m,\boldsymbol y)\,E_n(m,\boldsymbol y).
\]
For $r\ge1$,
\begin{equation}\label{eq:coneexp}
 S(p^rm)\equiv
 \sum_{\substack{n\in\mathcal I\\ n<a}} p^{rn} C_n(m)
                         \pmod {p^{ar}} .
\end{equation}
In particular the error bound is independent of the number of
summation indices, the polytope and the number of factorials.
\end{theorem}
\begin{proof}
Equations~\eqref{eq:conemargin} and \eqref{eq:conebound} bound each
term of $C_n$ by valuation $(a-n)d$. This tends to infinity and
each level is finite. No factor for the cardinality of $Y_d$ is needed
in the non-Archimedean triangle inequality.

For $d\le r-1$ invert the product of the successive
quotients \eqref{eq:logcone} for $s=r+1,r+2,\ldots$.
The first quotient then has $s-d\ge2$, so no undetected
sign occurs. For each $j$ the geometric sum of $p^{sj}$ is
$p^{rj}p^j/(1-p^j)$. The bound on $\ell_{p,j}/j$ gives uniform
convergence of the double sum in this range. Exponentiating gives
\[
 W_r=W_\infty(m,\boldsymbol y)\sum_{n\ge0}
                 E_n(m,\boldsymbol y)p^{rn}.
\]
Each term of degree $n\ge a$ has valuation at least
$ad+n(r-d)\ge ar$. The omitted level $d=r$ in the original sum has valuation at least $ar$. In the coefficient sums, all levels
$d\ge r$ and $n<a$ have valuation after scaling at least
\[
 rn+(a-n)d\ge ar .
\]
Removing these terms on both sides proves \eqref{eq:coneexp}.
\end{proof}

\subsection{Extracting one order from finitely many heights}
Let $\mathsf E$ act on a sequence by $(\mathsf E f)_r=f_{r+1}$.
For $j\in\mathcal I$, $0<j<a$, set
\[
 I_j=\{i\in\mathcal I:i<j\},\quad
 \nu_j=\sum_{i\in I_j}i,\quad
 V_{p,j}=\prod_{i\in I_j}(p^{j-i}-1),\quad f_r=S(p^r m).
\]
The product $V_{p,j}$ is a unit. Define
\[
 \mathcal D_{j,r}=
 \frac{\bigl(\prod_{i\in I_j}(\mathsf E-p^i)\bigr) f_r}
      {p^{jr+\nu_j}V_{p,j}} .
\]
\begin{corollary}\label{cor:filter}
For all $r\ge1$ one has
\[
 v_p\big(\mathcal D_{j,r}-C_j(m)\big)
            \ge r.
\]
In particular, at any prime, precision $p^h$ requires at most
the heights $h,h+1,\ldots,h+|I_j|$.
\end{corollary}
\begin{proof}
Each factor on a monomial $p^{nr}$ multiplies it by $p^n-p^i$.
Terms below $j$ vanish. At order $j$ the multiplier is exactly
$p^{\nu_j}V_{p,j}$. For $j<n<a$ it has valuation $\nu_j$, leaving
at least $(n-j)r\ge r$ digits after division. In the error term
of \eqref{eq:coneexp}, choosing the shifts indexed by $J\subset I_j$
gives valuation at least
\[
 a(r+|J|)+\sum_{i\notin J,\ i\in I_j}i
 =ar+\nu_j+\sum_{i\in J}(a-i).
\]
All terms in the final sum are positive. Division gives the claim.
\end{proof}

For $j=3,5,7$ the order has a single decomposition using odd
integers at least three. Thus
\begin{equation}\label{eq:threesingle}
 C_j(m)=\frac{p^j\ell_{p,j}}{j(1-p^j)}\,\mathcal M_j(m),
 \qquad
 \mathcal M_j(m)=\sum_{d,\boldsymbol y\in Y_d}
 T_j(m,\boldsymbol y)W_\infty(m,\boldsymbol y),
\end{equation}
where the notation denotes a sum over $d\ge0$ and then over $Y_d$.
For the original family and $A\ge4$, $T_3=3P_m$ by expanding each
binomial. Therefore $p^2(1-p^{-3})C_3=-\kappa_p\mathcal R$ for $p\nmid m$ at every prime, exactly the formula in Theorem~\ref{th:limitfactor}.
At order nine one must retain a mixed contribution.
\[
 E_9=t_{p,9}T_9+\frac{t_{p,3}^3}{6}T_3^3.
\]
The shift operator alone isolates the whole coefficient of order
nine. The displayed subtraction is needed to isolate the linear
term in $\ell_{p,9}$.

\subsection{Positivity of the rational obstruction}
Suppose the data of the cone are fixed independently of the prime
and \eqref{eq:conemargin} holds at every prime in question.
For an integral $\boldsymbol k\in m\Pi$ set
\[
 \Delta_{\boldsymbol k}(x)=\sum_i c_i
                   \lfloor x\,l_i(m,\boldsymbol k)\rfloor,\qquad
 M_j^{\mathrm{rat}}(m)=
 \sum_{\boldsymbol k\in m\Pi\cap\Z^b}
     T_j(m,\boldsymbol k)W(m,\boldsymbol k).
\]
The nonnegativity of this step function is the classical condition
of Landau along the ray, as reviewed in~\cite{BoberRatio}.
For a product of binomials it follows from
$\lfloor u+v\rfloor\ge\lfloor u\rfloor+\lfloor v\rfloor$.

\begin{proposition}\label{prop:positivemom}
Assume all these step functions are nonnegative on $x>0$ and one
is not identically zero. Then $M_j^{\mathrm{rat}}(m)$ is a positive
integer for every integer $j>1$. For odd $p$ and $j<a$,
$\mathcal M_j(m)\equiv M_j^{\mathrm{rat}}(m)\bmod p$, defining
$\mathcal M_j$ by its sum also for the other orders $j>1$.
For $j=3,5,7$ below $a$, whenever $p\nmid j M_j^{\mathrm{rat}}(m)$,
\[
 v_p(C_j(m))=j+v_p(L_p(j,\omega^{1-j})).
\]
\end{proposition}
\begin{proof}
Write $\lfloor Lx\rfloor=\sum_{k\ge1}\mathbf 1_{x\ge k/L}$ for
$L>0$. Integrating the individual summands for $j>1$ yields
\[
 \int_0^\infty\lfloor Lx\rfloor\,x^{-j-1}\,dx
     =\sum_{k\ge1}\frac{(L/k)^j}j=\frac{\zeta(j)}j L^j.
\]
For $L=0$ both sides are zero. Taking the finite signed combination
gives $\zeta(j)T_j(m,\boldsymbol k)/j$ on the right. The left hand
side is nonnegative and is positive if a step lasts on a nonempty
interval. Right continuity ensures this whenever the function
is not identically zero. Every $W(m,\boldsymbol k)$ is positive
and integral, the latter by summing $\Delta_{\boldsymbol k}(1/q^i)$
over $i\ge1$ at each prime $q$ using Legendre's formula. This proves
the strict positivity claim. For $d>0$ the weighted moment is zero
modulo $p$ term by term, since $(a-j)d\ge1$. On $Y_0$ the block
quotients are one modulo $p$, so $W_\infty\equiv W$ there.
The valuation formula follows from \eqref{eq:threesingle}.
\end{proof}

\subsection{A first-digit test without a starting-height restriction}
The preceding limit can already be tested from height zero at
sufficiently large primes. The elementary bound on the coefficients
in \eqref{eq:conecoeff} can be sharpened at a fixed order.

\begin{theorem}\label{th:conedigit}
Fix an odd $J$ with $3\le J<a$ and a prime $p>J+2$.
Define the polynomial coefficient
\[
 B_J(m,\boldsymbol k)=[X^J]\exp\left(
   \sum_{\substack{3\le j\le J\\j\ {\rm odd}}}
       \frac{\ell_{p,j}}j T_j(m,\boldsymbol k)X^j\right).
\]
For every $r\ge0$ the following quotient is integral and satisfies
\begin{equation}\label{eq:onedigitfilter}
 \frac{\bigl(\prod_{i\in I_J}(\mathsf E-p^i)\bigr) f_r}
      {p^{J(r+1)+\nu_J}V_{p,J}}
 \equiv\sum_{\boldsymbol k\in m\Pi\cap\Z^b}
     W(m,\boldsymbol k) B_J(m,\boldsymbol k)\pmod p.
\end{equation}
For $J=3,5,7$ the right side is
$M_J^{\mathrm{rat}}(m)L_p(J,\omega^{1-J})/J$.
\end{theorem}
\begin{proof}
For $3\le j\le J$ odd, multiplying the units modulo $p^t$
by a unit whose $(j-1)$st power is not one modulo $p$ proves
that their sum of $(1-j)$th powers is divisible by $p^t$.
Such a unit exists because $j-1<p-1$. Thus $\ell_{p,j}$ is integral
and $v_p(t_{p,j})\ge j$. For odd $j>J$ we have
$j-1-v_p(j(j-1))\ge J+1$. Indeed for $j<p$ use $j\ge J+2$,
and for $j\ge p$ use $j-1-\lfloor\log_p j\rfloor\ge p-2$.
It follows for integral arguments $\boldsymbol k$ that
\[
 v_p(E_n(m,\boldsymbol k))\ge\min(n,J+1).
\]
To see the factorial loss explicitly, an exponential term using
one index $j$ with multiplicity $q<p$ loses nothing. For $q\ge p$
the valuation is at least $3q-q/(p-1)>J+1$.
These valuations also tend to infinity with $n$. For example
$j-1-\lfloor\log_p j\rfloor\ge j/2$ for $p\ge7$ and $j\ge3$,
and the total factorial loss is at most $n/(3(p-1))$.

At odd primes the logarithm of the quotient in \eqref{eq:logcone}
is invertible under exponentiation already when $s-d=1$.
Here the improved coefficient estimates allow the expansion of
$W_r$ even on $d=r$, including $r=0$. By homogeneity the terms
of order $n\ge J+1$ on $d\le r$ have valuation at least
\[
 ad+n(r-d)+J+1\ge (J+1)(r+1).
\]
For the retained terms $n\le J$, the extra levels $d\ge r+1$
used in completing $C_n$ cost at least
$rn+(a-n)d+n\ge a(r+1)$. We have therefore proved
\[
 f_r\equiv\sum_{n=0}^J p^{rn} C_n(m)
                   \pmod{p^{(J+1)(r+1)}}.
\]
The shift calculation of Corollary~\ref{cor:filter} now gives
$C_J(m)/p^J$ modulo $p$ on the left of \eqref{eq:onedigitfilter},
since the shifted remainder after division has valuation at least
$r+1$. In $C_J/p^J$ the nonintegral points cost at least
$(a-J)d\ge1$. At integral points we may replace $W_\infty$ by $W$
and every $(1-p^j)^{-1}$ by one modulo $p$. The remaining coefficient
is exactly $B_J$, proving the theorem.
\end{proof}

\begin{example}[Three independent orders of a Franel sum]
Take $F_8(n)=\sum_k\binom nk^8$, $m=2$. Here $a=8$.
At $k=0,2$ the moment vanishes. At $k=1$ the weight is $2^8$
and the moment is $8(2^J-2)$. Therefore
\[
 M_J^{\mathrm{rat}}(2)=2^{11}(2^J-2).
\]
For $J=3,5,7$ this integer is prime to every $p\ge11$.
At those primes the divisibility by an additional power of $p$
of the following integer expressions is equivalent to
$L_p(J,\omega^{1-J})\equiv0\bmod p$, respectively.
In the table $f_r=F_8(2p^r)$, and the last column gives the
power always dividing the expression.
\[
\begin{array}{cclc}
 \toprule
 J & I_J &\text{Expression} &\text{Divisor}\\
 \midrule
 3 & \{0\} & f_1-f_0 & p^3\\
 5 & \{0,3\} & f_2-(1+p^3)f_1+p^3f_0 &p^8\\
 7 & \{0,3,5,6\} &
 [(\mathsf E-1)(\mathsf E-p^3)(\mathsf E-p^5)(\mathsf E-p^6)f]_0
      &p^{21}\\
 \bottomrule
\end{array}
\]
Indeed $\nu_7=0+3+5+6=14$. Omitting the shift at order six
would retain the square of the order-three term. The examples
are tests for divisibility of values at one prime. They do not
prove nonvanishing of the $p$-adic values themselves.
\end{example}

\subsection{Removing all mixed terms by varying one exponent}

For related recovery of cyclotomic weights, Pineda
Montoya~\cite{PMCW19} uses an analytic intertwiner and, in three
balanced Cooper rows, the logarithm of a determinant. Here the
input consists of a finite list of ordinary binomial coefficients
at consecutive heights. The desired precision determines the
starting height.

The order-nine correction can be avoided at every odd order by
a second finite operation. We vary an exponent after applying
the height filter. This also recovers the individual $L$-value
to arbitrary precision without a nonvanishing assumption.

\begin{theorem}\label{th:fmrecover}
Let $J\ge3$ be odd and $p>J+2$ be prime. Put $H=\lfloor J/3\rfloor$
and choose $1\le t\le J-1$ such that
\[
 \sigma_J(t)=(t+1)^J-t^J-1\not\equiv0\pmod p .
\]
Such an integer always exists. For $r\ge0$ define
\[
 U_r=\binom{(t+1)p^r}{p^r},\qquad
 R_q(r)=\frac{\bigl[\prod_{i\in I_J}(\mathsf E-p^i)\,U^q\bigr]_r}
                 {U_r^q\,p^{J(r+1)+\nu_J} V_{p,J}},
 \qquad 1\le q\le H,
\]
where $U^q$ denotes the sequence with entries $U_s^q$.
Then each $R_q(r)$ is $p$-integral and
\begin{equation}\label{eq:fmrecover}
 L_p(J,\omega^{1-J})\equiv
  \frac{J(1-p^J)}{\sigma_J(t)}
  \sum_{q=1}^H \frac{(-1)^{q-1}}{q}\binom Hq R_q(r)
                \pmod{p^{r+1}}.
\end{equation}
Thus one sequence of $|I_J|+1$ binomial values, at heights
$r,\ldots,r+|I_J|$, suffices for $r+1$ digits of the value.
\end{theorem}

\begin{proof}
The polynomial $\sigma_J(T)$ has degree $J-1$ with leading
coefficient $J$, a unit modulo $p$. It vanishes at zero, so it
cannot also vanish at all of $1,\ldots,J-1$ modulo $p$.
For the indicated choice of $t$ use the singleton polytope
$\Pi=\{1\}$, $m=1$, and the balanced quotient
$\binom{(t+1)n}{n}^q$. The only point has denominator one.
The weight at height zero is $(t+1)^q$, a unit since $t+1<p$,
and the successive quotients are units. Every choice of margin
$a$ satisfies \eqref{eq:conemargin}. The power sums of the
linear forms are $q\sigma_j(t)$, and the limiting weight is
$U_\infty^q$, where $U_\infty=\lim_s U_s$.

By the remainder estimate in the proof of
Theorem~\ref{th:conedigit}, applied at every shifted height, the
filter before division by $U_r^q$ equals $C_J/p^J$ modulo
$p^{r+1}$. Indeed the error at height $r+b$ is divisible by
$p^{(J+1)(r+b+1)}$. Choosing the shift terms of a subset
$B\subset I_J$ gives $b=|B|$ and adds $\nu_J-\sum_{i\in B}i$
to the exponent. After dividing, the remaining valuation is at least
\[
 r+1+\sum_{i\in B}(J+1-i)\ \ge\ r+1 .
\]
For $q=1$ the same expansion before filtering, using
$v_p(E_n)\ge n$ through degree $J$ and $E_1=E_2=0$, gives
$U_r\equiv U_\infty\bmod p^{3(r+1)}$. Both are units. We may
therefore cancel the limiting weight to obtain
\[
 R_q(r)\equiv P_J(q)\pmod{p^{r+1}},\qquad
 P_J(Q)=[X^J]\exp\left(
   Q\sum_{\substack{3\le j\le J\\j\ {\rm odd}}}
    \frac{\ell_{p,j}\sigma_j(t)}{j(1-p^j)}X^j\right).
\]
Here division by $p^J$ removes the $p^j$ in each occurrence of
$t_{p,j}$ because the indices add up to $J$. Every power of
$Q$ costs at least three degrees in $X$. Hence $P_J$ has
degree at most $H$, $P_J(0)=0$, and all coefficients are
$p$-integral since $H<p$.

The linear coefficient of $P_J$ equals
$\ell_{p,J}\sigma_J(t)/(J(1-p^J))$. For clarity, the Lagrange
basis polynomial at the node $q\ne0$ for the nodes $0,\ldots,H$
has linear coefficient
\[
 \frac{1}{q}
 \prod_{\substack{1\le i\le H\\ i\ne q}}
       \frac{-i}{q-i}
 =\frac{(-1)^{q-1}}q\binom Hq .
\]
The omitted node has value zero. Applying this formula and
\eqref{eq:allL} proves \eqref{eq:fmrecover}. All interpolation
denominators are units, so this last step loses no digits.
\end{proof}

\subsection{A multiplicative formula at every prime}

There is a shorter filter when a single balanced quotient is
available. Taking logarithms first removes all products of lower
orders. We give a formula using rational numbers alone, including
the small primes. A congruence modulo $p^e$ between elements of
$\mathbb Q_p$ means that the difference has valuation at least
$e$, even when the terms themselves are nonintegral.

Let $J\ge3$ be odd and take any integer $t\ge1$. Put
$\sigma_j=(t+1)^j-t^j-1$, $U_r=\binom{(t+1)p^r}{p^r}$ and
\begin{align*}
 I&=\{0\}\cup\{3,5,\ldots,J-2\},&
 \prod_{i\in I}(X-p^i)&=\sum_{b=0}^{|I|} c_b X^b,\\
 N&=J(r+1)+\sum_{i\in I}i,&
 V&=\prod_{i\in I}(p^{J-i}-1),\\
 Q&=\prod_{b=0}^{|I|}U_{r+b}^{\,c_b},&
 b_j&=1+\lfloor\log_p j\rfloor-\ind_{\{p=2,3\}} .
\end{align*}
All $U_s$ have the same valuation, and $\sum_b c_b=0$, so $Q$
is a unit. For odd primes take $Q^*=Q$. At two take the unique
choice $Q^*\in\{Q,-Q\}$ congruent to one modulo four.

\begin{theorem}\label{th:fmlog}
At every prime and every height $r\ge0$,
\[
 \ell_{p,J}\equiv
 \frac{J(1-p^J)}{\sigma_J V}\frac{Q^*-1}{p^N}
 \pmod{p^{\,2(r+1)-b_{J+2}+v_p(J)-v_p(\sigma_J)}} .
\]
If $p>J+2$ and $p\nmid\sigma_J$, the precision exponent may
be replaced by $2(r+1)$. In particular $(J+1)/2$ binomial
values suffice at arbitrary precision by increasing $r$.
\end{theorem}

\begin{proof}
The individual ratios $U_{s+1}/U_s$ are units by balance.
For odd primes they are one modulo $p$, so $Q$ is also one
modulo $p$. To avoid taking a logarithm of a nonunit, use
$U_s/U_\infty$, where $U_\infty=\lim_i U_i$. Summing
\eqref{eq:logcone} with the inverse sign gives
\[
 \log_p(U_s/U_\infty)
  =\sum_{j\ge3,\ j\ {\rm odd}}\lambda_j p^{j(s+1)},\qquad
 \lambda_j=\frac{\ell_{p,j}\sigma_j}{j(1-p^j)} .
\]
This identity also holds at two since the logarithm kills signs.
As $\sigma_j$ is divisible by both two and three for odd $j$,
the bound on $\ell_{p,j}$ gives $v_p(\lambda_j)\ge-b_j$.
Here we use that $p$ divides at most one of $j,j-1$.
Combining the series with coefficients $c_b$ cancels the
constant factor $U_\infty$ and all lower odd orders. We obtain
\[
 p^{-N}\log_p Q^*
   =V\lambda_J+
    \sum_{\substack{j\ge J+2\\j\ {\rm odd}}}
        p^{(j-J)(r+1)}\lambda_j
                \prod_{i\in I}(p^{j-i}-1).
\]
The remainder has valuation at least $T=2(r+1)-b_{J+2}$,
since $b_{j+1}\le b_j+1$. Also $T\ge-b_J$.
Hence $v_p(\log_p Q^*)\ge N-b_J\ge2$. Exponentiation
shows that replacing $\log_p Q^*$ by $Q^*-1$ costs an error
of valuation at least $2(N-b_J)-\ind_{\{p=2\}}$ before division.
Indeed the quadratic term has this valuation or higher, and
$v_p(n!)\le(n-1)/(p-1)$ bounds every later term.
The error is at least $N+T$ in valuation because
\[
 (J-2)(r+1)+\sum_{i\in I}i
       \ge 2b_J-b_{J+2}+\ind_{\{p=2\}} .
\]
For $J=3$ the right side is at most one, including at two where
$b_3=1$, $b_5=2$. For $J\ge5$ use $\sum i\ge3$ and $b_J\le J-1$.
Dividing by $V$ and multiplying by $J(1-p^J)/\sigma_J$ proves
the first congruence.

If $p>J+2$, then $\lambda_J$ and $\lambda_{J+2}$ are integral
by the unit permutation argument of Theorem~\ref{th:conedigit}.
For $j\ge J+4$ we have $j-J-b_j\ge2$ by checking $j=J+4$
and using the same bound on increments. Thus we may take
$T=2(r+1)$ and $v_p(\log_p Q^*)\ge N$ throughout. Since
$N\ge 2(r+1)$ and $p\nmid\sigma_J$, the claimed stronger
precision follows.
\end{proof}

For an explicit choice at all primes, $t=1$ always gives
$\sigma_J=2^J-2\ne0$. If $p$ is odd, $t=p$ gives
$v_p(\sigma_J)=1+v_p(J)$ by the usual lifting formula for
$(1+p)^J-1$, since $1+v_p(J)<J$. In the range $p>J+2$ the
choice in Theorem~\ref{th:fmrecover} gives unit $\sigma_J$.

\appendix
\section{Checks for the local and limiting formulas}
\begingroup\raggedright
The directory \texttt{new\_checks} contains the calculations.
The parameter tests in
\texttt{verify\_towers.py} exhaust the $8379$ possible triples
after reduction and compute the finite block tables. Its other
prime-power comparisons, and the example calculations in
\texttt{translate.py} and \texttt{reciprocal.py}, provide additional
checks on the arguments for unbounded heights and primes.

The script \texttt{binary15.py} computes the full initial block
tables at the precision $2^{3r+2}$ through height four.
The independent \texttt{check\_binary\_blocks.py} tests the
valuations and cancellations in Theorem~\ref{th:binary-strong}
by direct binomial sums. A second check, in
\texttt{check\_oss15\_cells.py}, computes the odd and even
parts of each cell separately modulo four. The finite calculations for
Corollary~\ref{cor:ossone} are in \texttt{exceptional15.py}.

The program \texttt{heightlimit.py} compares full blocks, both
halves and normalized differences at four primes. These examples
sample early heights. As a separate check at the threshold for
$h=2$, \texttt{height20.py} computes the differences at heights
twenty and twenty-one for $p=2,m=1$. In the order
$(2,0,1),(2,1,1),(2,1,0),(2,0,2),(3,1,2),(4,0,0)$ the normalized
residues modulo four are $(2,2,1,1,0,0)$ at both heights.
The proof of the uniform bound uses no finite enumeration.
\par\endgroup

The program \texttt{archcheck\_all.py} compares finite truncations
of \eqref{eq:factorfinal} with direct binomial sums at two heights.
The file \texttt{factor\_tests.py} verifies the two finite sums
of inverse squares, the initial Franel valuations and sample
instances of the block estimates.

\subsection{Replaying the calculations for the higher defects}
The script \texttt{replay\_r12.py} in \texttt{new\_checks} runs
eighteen programs with Python 3.10 or later in a fresh temporary directory.
It compares the output with the supplied reference files.
The relevant checks cover the prime digit, the axes, the next digit,
the least defect, counts of surviving words, orders on polytopes
and the two binomial recovery formulas. Finite arithmetic checks
are separate from the proofs of limits and the uniform error bounds.

\section*{Code and reproducibility}

The version-specific computational supplement, including all twelve
English manuscripts (PDF and LaTeX source), executable scripts, input
data and recorded outputs, is archived on Zenodo at
\doi{10.5281/zenodo.25705791}. The complete source-to-file correspondence for this
article is listed under \texttt{P06} in
\texttt{ScriptMap.csv}. Extract the earlier computational programs from
\path{Archive/Five_Papers_R14_Programs_EN.zip} and enter
\path{IV_Frobenius_Defects_EN}.
Selected files in that directory are
\path{new_checks/heightlimit.py},
\path{new_checks/height20.py},
\path{new_checks/verify_towers.py}.
Run with assertions enabled, following the corresponding README files.
The recorded computations have the ranges and roles specified in the
text. They do not certify every proof or settle unrestricted conjectures.

The appendix lists the local tables, block calculations and tests of
the higher-order formulas. The comparison at heights twenty and
twenty-one checks six examples at $p=2$. The height bound for
arbitrary primes follows from the estimates in the proof of
Theorem~\ref{th:primeLimit}.

For the earlier scripts, unpack the R14 archive and start in
\texttt{IV\_Frobenius\_Defects\_EN}. See \texttt{new\_checks}.

\section*{Provenance}
This manuscript is part of a series on periods, congruences and
arithmetic obstructions. OpenAI ChatGPT and Codex assisted with
mathematical drafting, literature comparisons, computational
checks and the reorganization of the proofs. The accompanying
review records which checks were performed. No formal verification
or independent review of every proof is claimed.

\end{document}